\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{xcolor}
\usepackage{tikz,fvextra}
\DefineVerbatimEnvironment{Program}{Verbatim}{%
  numbers=left,stepnumber=5,numbersep=8pt,xleftmargin=2em,
  breaklines=true,breakanywhere=true,breakautoindent=true,
  breaksymbolleft={\scriptsize\ensuremath{\hookrightarrow}}}
\definecolor{ink}{RGB}{15,70,103}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={A three-group formula for the universal asymptotic rank exponent of tensors},pdfauthor={Ruiqing Yan, Ting Gan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arank}{\widetilde{\mathrm R}}
\newcommand{\vmin}{\nu}
\newcommand{\eps}{\varepsilon}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\clip}{\operatorname{clip}}

\newcommand{\T}{\mathcal T}
\newcommand{\tR}{\arank}

\newcommand{\Z}{\mathbb Z}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\dvec}{\mathbf d}
\newcommand{\comp}{\preceq}
\newcommand{\wire}{\mathrm E}
\newcommand{\wvec}{\mathbf w}

\allowdisplaybreaks
\newcommand{\tocgroup}[1]{\addtocontents{toc}{%
  \protect\par\protect\addvspace{.6em}\protect\noindent
  \protect\textit{#1}\protect\par}}
\title{\bfseries A three-group formula for the universal\\asymptotic rank exponent of tensors}
\author{Ruiqing Yan \qquad Ting Gan\\[3pt]
\small School of Computer Science, Wuhan University}
\date{}
\begin{document}
\maketitle

\begin{abstract}
\normalsize
How large can asymptotic tensor rank be when the dimensions
are prescribed? We determine the sharp exponent for tensors
of every order and every choice of dimension growth rates.
It suffices to group the factors into three possibly empty blocks. Sum the
logarithms of the dimensions in each block and use the three
sums as the sides of a triangle, shortening the longest side
to the sum of the other two if necessary. For each partition take the diameter
of the smallest disk containing the triangle. The largest
of these diameters is the exponent. For three factors over
fields, Alman, Conner, Micha{\l}ek and Vassilevska Williams
obtained the same formula independently and concurrently.

For equal dimensions this gives $m$ in order $2m$ and
$2m^2/\sqrt{4m^2-1}$ in order $2m+1$. In every fixed format
the formula bounds the logarithm of asymptotic rank over every
nonzero commutative ring with identity. As the product of the
dimensions grows, one binary tensor per format attains the
bound up to vanishing relative error, uniformly in the order,
dimension ratios and ring.

The key geometric result is that a weighted median cost at
unit shared-label price is maximized on at most three sites
in a spectral Euclidean plane. We prove the three-site bound
using polynomial multiplication and a variance inequality.
For more sites we vary the weights at an extremum and compare
the savings from deleting sites with the cost of extending
rays. The last step uses certified interval calculations.
\end{abstract}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.82cm,y=1.82cm]
 \coordinate (A) at (-.5,0);
 \coordinate (B) at (.5,0);
 \coordinate (C) at (0,{sqrt(15)/2});
 \coordinate (O) at (0,{3.5/sqrt(15)});
 \fill[ink!5] (O) circle[radius={4/sqrt(15)}];
 \draw[ink,thick] (O) circle[radius={4/sqrt(15)}];
 \draw[semithick] (A) -- node[below=9pt] {$1$} (B)
    -- node[pos=.7,right=2pt] {$2$} (C)
    -- node[pos=.3,left=2pt] {$2$} cycle;
 \draw[ink,<->] (-1.032796,.903696) -- (1.032796,.903696);
 \fill[ink] (O) circle[radius=1.45pt];
 \foreach \p in {A,B,C} \fill (\p) circle[radius=1.55pt];
\end{tikzpicture}\hspace{1cm}%
\begin{tikzpicture}[x=9.2cm,y=9cm]
 \draw[->] (1.62,1.965) -- (2.395,1.965) node[right] {$t$};
 \draw[->] (1.62,1.965) -- (1.62,2.38);
 \foreach \v/\lbl in {1.732051/{\sqrt3},2/2,2.236068/{\sqrt5}} {
   \draw (\v,1.965) -- (\v,1.953) node[below] {$\lbl$};
 }
 \draw[black!45,densely dotted] (2,1.965) -- (2,2.065591) -- (1.62,2.065591);
 \draw[black!45,densely dotted] (1.732051,1.965) -- (1.732051,2)
    (2.236068,1.965) -- (2.236068,2.236068);
 \node[left] at (1.62,2) {$2$};
 \node[left,ink] at (1.62,2.065591) {$8/\sqrt{15}$};
 \draw[ink,very thick] (1.62,2) -- (1.732051,2);
 \draw[ink,very thick] plot[domain=1.732051:2.236068,samples=74]
       (\x,{4*\x/sqrt((9-\x*\x)*(\x*\x-1))});
 \draw[ink,very thick] (2.236068,2.236068) -- (2.35,2.35);
 \draw[black,dashed,thick] (1.62,2) -- (2,2) -- (2.35,2.35);
 \fill[ink] (2,2.065591) circle[radius=1.75pt];
 \draw[ink] (1.97,2.165) node[above] {$\mathcal T(t,1,1,1)$} -- (2.026,2.08);
 \draw (2.267,2.072) node[below] {best cut} -- (2.145,2.145);
\end{tikzpicture}
\caption{Four factors of widths $(t,1,1,1)$. At $t=2$, combining
two unit widths gives the triangle on the left. Its enclosing
diameter is $8/\sqrt{15}$. The best flattening gives $2$.
For $1\le t\le3$ the bounds differ precisely for
$\sqrt3<t<\sqrt5$.}
\label{fig:fourwidths}
\end{figure}

\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{.29em plus .05em}%
  \@dottedtocline{1}{0em}{2.15em}{\bfseries #1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\tocgroup{The result and the tensor constructions}
\section{The three-group formula}\label{sec:statement}

A cut of the factors turns a tensor into a matrix. Over a
field, matrix rank is multiplicative under tensor powers,
so this flattening gives a lower bound on asymptotic rank.
The largest rank visible across a cut is the smaller of the
two products of dimensions. Does the best cut predict the
largest asymptotic rank in a given format?

Consider dimensions $(N^2,N,N,N)$. Every cut gives at most
$N^2$. Grouping two of the small factors together gives
dimensions $(N^2,N^2,N)$, for which the sharp exponent in
base $N$ is $8/\sqrt{15}>2$ (Figure~\ref{fig:fourwidths}).
Any three-tensor in this format can be read as a four-tensor
by splitting the grouped index. Grouping takes simple tensors
to simple tensors and commutes with powers, so the four-tensor
has at least the same asymptotic rank.

Our main result is that the best such lower bound always
gives the exact exponent. Whatever the order or the relative
sizes of the factors, some partition into three groups
captures the worst case. The difficulty is the upper bound.
A decomposition after grouping may use arbitrary vectors
within each block, and splitting those vectors can be costly.
We bound all the original factors simultaneously by a
geometric inequality. At a fixed cost for sharing one index,
we show that the largest weighted sum of distances to a median can
be realized with at most three distinct sites in a plane. The factors at each site form one group.

\subsection{A formula in terms of three sums}

Throughout, tensor products group corresponding factors.
Write $\mathrm R_A(T)$ for the least number of simple tensors
in a sum equal to $T$ over $A$. The factors are finite free
modules with specified bases. The asymptotic rank
\[
       \tR_A(T)=\lim_{n\to\infty}
                  \mathrm R_A(T^{\otimes n})^{1/n}
\]
exists by submultiplicativity, with value zero if a power
vanishes. There are two limits in the problem. The one in
this definition concerns powers of a \emph{fixed} tensor.
The universal exponent asks how the largest asymptotic rank
grows as the dimensions grow. Logarithms are binary unless
otherwise specified. We call the logarithms of the dimensions
the \emph{widths}.

For nonnegative $a,b,c$ let $\Phi(a,b,c)$ be the diameter of the
smallest closed disk containing a triangle of these side lengths.
If one side exceeds the sum of the others first replace it by that
sum. Thus for $a\ge b\ge c$,
\[
 \Phi(a,b,c)=
 \begin{cases}
 b+c & a\ge b+c,\\
 a & b+c>a,\quad a^2\ge b^2+c^2,\\
 \displaystyle\frac{2abc}
 {\sqrt{((a+b)^2-c^2)(c^2-(a-b)^2)}} & a^2<b^2+c^2 .
 \end{cases}
\]
For $w=(w_1,\ldots,w_k)\ge0$ write $w(I)=\sum_{i\in I} w_i$,
$W=w([k])$ and set
\begin{equation}\label{eq:groups}
 \T(w)=\max_{I\sqcup J\sqcup K=[k]}\Phi(w(I),w(J),w(K)).
\end{equation}
Empty parts are allowed. Write $m(w)=\max_{w(I)\le W/2} w(I)$.
A bipartition shows that $\T(w)\ge m(w)$.

\newpage
\begin{theorem}\label{t:main}
Let $A$ be a nonzero commutative ring with identity.
For every $k\ge2$ and every tensor with dimensions $d_i\le2^{w_i}$,
\begin{equation}\label{eq:finite}
                         \tR_A(T)\le2^{\T(w)}.
\end{equation}
Let $U_A(\mathbf d)$ denote the supremum of the asymptotic ranks
in format $\mathbf d$, and $U^{01}_A$ the maximum over binary tensors.
For every $w\ge0$, with $d_i(n)=\lfloor2^{nw_i}\rfloor$,
\[
 \lim_{n\to\infty}\frac{\log U_A(\mathbf d(n))}{n}
 =\lim_{n\to\infty}\frac{\log U^{01}_A(\mathbf d(n))}{n}
 =\T(w).
\]
More precisely, for each $\eta>0$, as soon as $\prod_i d_i$ exceeds
a threshold depending only on $\eta$, some single binary tensor of
format $\mathbf d$ satisfies
\[
 \log\tR_A(T)\ge(1-\eta)\T(\log d_1,\ldots,\log d_k)
 \qquad\text{simultaneously for all }A.
\]
The threshold is effective for rational $\eta>0$. One rule for
constructing the binary tensors works for all $\eta$.
\end{theorem}

\paragraph{What the theorem says at finite dimensions.}
The formula also gives the supremum of
$n^{-1}\log\tR_A(T)$ over scales $n\ge1$ and all tensors in
the indicated formats, with $\log0=-\infty$.
If $\T(\log\mathbf d)=m(\log\mathbf d)$, the maximum in the
fixed format itself equals $2^{m(\log\mathbf d)}$. Put a
rectangular identity across a maximizing cut and reduce to
a residue field to certify its rank. This reduction matters
over rings, where matrix rank need not be multiplicative.
For other formats the theorem gives asymptotic sharpness
as the dimensions grow. For order one the exponent is zero
and the maximum asymptotic rank in any positive dimension is one.

\paragraph{One decomposition over the integers.}
The upper bound comes from a polynomial identity that can be
specialized to any input over any of the rings in the theorem.

\begin{corollary}\label{c:symbolic}
Fix a format and one of its factors. Let $\mathsf X$ have a
distinct indeterminate in each entry. For each $\epsilon>0$
and all sufficiently large $n$, the power $\mathsf X^{\otimes n}$
is a sum of at most $2^{n(\T(\log\mathbf d)+\epsilon)}$ simple
tensors over $\Z[\mathsf X]$. The vectors on the chosen factor
are homogeneous of degree $n$. All other vectors have integer
entries.
\end{corollary}

The power threshold in this corollary may depend on the
format. The lower bound in Theorem~\ref{t:main} has a different
uniformity property. The same binary array works over all rings,
and the threshold on the product of the dimensions depends
only on the desired accuracy. At fixed order we also construct
a binary tensor that simulates every input of the same format
at a cost approaching one copy per output copy as the format
grows (Section~\ref{s:simulate}).

\paragraph{Proof roadmap.}
Section~\ref{s:ideas} recasts the upper bound as an extremal
problem for weighted medians. Sections~\ref{s:specialize}
and~\ref{s:binary} explain how to pass between this geometry and
tensors over rings. The three-site inequality occupies
Sections~\ref{sec:tangent}--\ref{sec:apex}. The reduction from
arbitrarily many sites to three begins in Section~\ref{s:weights}.
It is here that we need to optimize the weights as well as the
positions of the sites. Section~\ref{s:replay} specifies the
finite checks and Appendix~\ref{s:programs} gives their sources.

\subsection{What the formula gives}

\paragraph{Three factors.}
The following field case is also obtained in independent and
concurrent work by Alman, Conner, Micha{\l}ek and Vassilevska
Williams \cite[Theorems 1.1 and 1.2, Corollary 1.3]{ACMV}.
For a nonzero tensor over a field, remove unused coordinates in
each factor. The resulting dimensions $r_i$ are the ranks of
the single-factor flattenings. For $k=3$ they satisfy
$r_i\le r_jr_\ell$. Their logarithms form a possibly degenerate
triangle. The exponent in the bound is
$\Phi(\log r_1,\log r_2,\log r_3)$, since any other grouping
is a cut. Throughout the nonacute region this gives the
tensor-by-tensor equality
\[
                  \tR(T)=\max_i r_i .
\]
For example, if $r_2,r_3\le r_1^{1/\sqrt2}$, the asymptotic
rank is $r_1$ over any field. In the acute region the worst
exponent at the given proportions is the circumdiameter.
In three equal dimensions this is the exponent $2/\sqrt3$.

\paragraph{A fourth factor.}
Consider widths $(t,1,1,1)$ with $1\le t\le3$
(Figure~\ref{fig:fourwidths}).
The best cut has value $\max(2,t)$. Up to permutation the
only possible triples of nonempty group sums are $(t+1,1,1)$
and $(t,2,1)$. The first gives 2. Hence
\[
 \T(t,1,1,1)=
 \begin{cases}
 2&1\le t\le\sqrt3,\\[2pt]
 4t/\sqrt{(9-t^2)(t^2-1)}&\sqrt3<t<\sqrt5,\\[2pt]
 t&\sqrt5\le t\le3 .
 \end{cases}
\]
At $t=2$ the exponent is $8/\sqrt{15}$ while the best
flattening gives $2$. The grouping that detects the gap
combines two unit widths.

\paragraph{Equal dimensions.}
If $k=2m$ the exponent for dimensions $N,\ldots,N$, in base
$N$, is $m$. If $k=2m+1$ it is
\begin{equation}\label{eq:odd}
   \Phi(m,m,1)=\frac{2m^2}{\sqrt{4m^2-1}}
           =m+\frac1{8m}+O(m^{-3}).
\end{equation}
Here the limit is as $N\to\infty$ for fixed $m$.
For a triangle with sides $a,b,c$,
\begin{equation}\label{eq:norm}
 \Phi(a,b,c)^2=\max_{\lambda\in\Delta_3}
 4(\lambda_2\lambda_3 a^2+\lambda_3\lambda_1 b^2+
                           \lambda_1\lambda_2 c^2),
\end{equation}
where $\Delta_3$ denotes probability vectors of length three.
The expression divided by four is the variance of the vertices.
It is at most the squared enclosing radius, by testing the disk
center. Equality uses barycentric coordinates of that center
on the boundary vertices. Such coordinates exist since otherwise
moving the center towards their hull decreases the radius.
Thus the square root on the right is convex in the side
lengths. In even order every triple of group sizes forming
a triangle lies in $[0,m]^3$ with sum $2m$. The vertices of
this polygon are permutations of $(m,m,0)$. In odd order
the analogous vertices are permutations of $(m,m,1)$, using
integrality to bound each size by $m$. Clipped triples give
at most $m$. This proves both formulas. It also follows from
\eqref{eq:norm} and the clipping rule that $\Phi$ and $\T$
are continuous, homogeneous and coordinatewise nondecreasing.

\subsection{Only one triangle needs to be tested}\label{s:compute}

Despite the maximum in \eqref{eq:groups}, two subset-sum
optimizations and a single triangle suffice. This also
identifies which triples can be active in the proof.

\begin{proposition}\label{p:twocuts}
Put $m=m(w)$ and $g=W-2m$. If $g=0$ then $\T(w)=m$.
Otherwise choose a smallest weight $c=w_j$ among those at
least $g$ and set
\[
      s=\max\{w(I):j\notin I,\ w(I)\le W/2\}.
\]
Then
\begin{equation}\label{eq:twocuts}
               \T(w)=\max\{m,\Phi(s,W-c-s,c)\}.
\end{equation}
Every maximizing acute grouping has these three sums up to
permutation, with a singleton of weight $c$ as a smallest
group after zero weights are removed.
\end{proposition}
\begin{proof}
No triple has value above $W/2$, by convexity on the
triangle region and clipping elsewhere. An acute triple
has value strictly below $W/2$ by the strict majorization
argument below, applied with $(W/2,W/2,0)$. Thus a balanced
cut settles $g=0$. Suppose $g>0$.
No subset sum is in $(m,m+g)$, so a weight at least $g$
exists by accumulating the weights. Every nonacute or
clipped value comes from a cut.

Consider a maximizing acute grouping with sums $x\ge y\ge z$.
Then $x\le m$ and $z\ge g$. Among triples of sum $W$ that
are triangles, a strict increase in majorization from an
acute triple strictly increases $\Phi$. Indeed write the old
triple as a convex combination of permutations of the new
one and fix the old maximizing probabilities in
\eqref{eq:norm}. They are positive, so the resulting weighted
Euclidean norm is strictly convex on the plane of fixed
positive sum.

We have $z<2g$. Otherwise $2m+g\ge6g$, so $m\ge5g/2$ and
\[
 m^2-(m-g)^2-(2g)^2=g(2m-5g)\ge0.
\]
Thus $(m,m-g,2g)$ is a nonacute triangle with value $m$.
Its largest side is at least $x$ and its smallest at most $z$.
It strictly majorizes the acute triple, a contradiction even
when the cut ties for the maximum. The smallest group must contain
a weight at least $g$. Moving its elements successively to
the first group would otherwise cross the gap in steps
shorter than $g$, since $x+z=W-y\ge m+g$.
Exchange this group with the chosen weight $c$ if it lies
elsewhere. If it lies in the group, transfer the other
elements to the largest group. The receiving group grows
by $z-c<g$, and so still has sum at most $m$. The resulting
triangle majorizes the original one. Strictness gives $z=c$,
forcing a singleton after zero weights are ignored.
Exchange tied weights so this singleton is $j$.
Now $x\le s\le m$ and $W-c-s\le y\le m$. Since each
sum is at most $W/2$, the triple $(s,W-c-s,c)$ is still
a triangle and majorizes $(x,y,c)$, forcing $s=x$.
This proves both assertions.
\end{proof}

The two optimizations maximize a subset sum under the same
capacity, once with $j$ forbidden. Splitting each ground set
in half and sorting the two lists of sums uses
$O(k2^{k/2})$ arithmetic and comparison operations. For actual
dimensions, work with products of integers. The tests for
the capacity and $w_j\ge g$ become $D_I^2\le D$ and
$d_j D_*^2\ge D$, where $D=\prod d_i$, $D_I=\prod_{i\in I}d_i$
and $D_*=2^m$. Thus the two sums determining the formula can
be found exactly without comparing transcendental numbers.
For rational widths the two values in \eqref{eq:twocuts}
can be compared by squaring. For logarithms of integers the
product tests determine the candidate sums exactly, and the
maximum can be evaluated to any prescribed accuracy. We do
not need to decide exact equality of the two values in this case.

Splitting one side of a best cut can miss the optimal triple.
For $(24,24,24,47,47)$ we have $m=72$, $g=22$, $c=24$,
$s=71$. The unique sorted maximizing triple is $(71,71,24)$,
since $\Phi(71,71,24)^2=72^2+25633/4897$. Neither side
of a best cut occurs as one of these sums.

\paragraph{When does a cut suffice?}
A nearly balanced cut can settle the fixed-format question
without a second subset-sum computation.

\begin{corollary}[Sharp cut thresholds]\label{c:cut}
Let $p$ be the least positive width and $g=W-2m(w)$.
Assume that at least one width is positive. Then
\[
  2\T(w)\le W-\min\{g,\kappa p\},\qquad
  \kappa=\begin{cases}
    \sqrt3-1 & \text{if at least four widths are positive},\\
    2-\sqrt2 & \text{otherwise}.
  \end{cases}
\]
In particular, if $w_i=\log d_i$ and $g\le\kappa p$, then
$U_A^{01}(\dvec)=U_A(\dvec)=2^{m(w)}$ for every ring in
Theorem~\ref{t:main}. Neither threshold can be increased
uniformly in its stated class.
\end{corollary}

\begin{proof}
A clipped or nonacute triple gives at most $m(w)$.
For an acute triple $a\ge b\ge c$ put $s=b/a$, $r=c/a$ and
$D(s,r)=1+s+r-2\Phi(1,s,r)$. We claim that
\[
 D(s,r)\ge\max\{(2-\sqrt2)r,\;(\sqrt3-1)\min(r,1/2)\}.
\]
By \eqref{eq:norm}, $D$ is concave on the triangle region.
For fixed $r$ it suffices to check $s=1$ and
$s=\max(r,\sqrt{1-r^2})$. On the curved boundary the value
is $r+\sqrt{1-r^2}-1$, also concave. On each boundary arc
we can therefore check the two affine bounds separately,
splitting at $r=1/2$. The endpoint values are
\[
\begin{array}{c|ccc}
 s & \multicolumn{3}{c}{(r,D(s,r))}\\ \hline
 1 &(0,0)&(1/2,5/2-8/\sqrt{15})&(1,3-4/\sqrt3)\\
 \sqrt{1-r^2} &(0,0)&(1/2,(\sqrt3-1)/2)&(1/\sqrt2,\sqrt2-1)\\
 r &(1/\sqrt2,\sqrt2-1)&(1,3-4/\sqrt3)&
\end{array}
\]
These give both bounds. Now $c\ge p$, and with four or more
positive widths one group contains at least two, so $a\ge2p$.
Multiply by $a$ and apply Theorem~\ref{t:main} and the
rectangular identity construction.

For sharpness take $(t,1,1)$ with $t$ approaching $\sqrt2$
from below, or $(t,1,1,1)$ with $t$ approaching $\sqrt3$
from above. The acute triples $(t,1,1)$ and $(2,t,1)$
respectively beat the best cut, and $g/p$ tends to the
stated threshold. Take rational $t$ and scale the widths by
multiples of its denominator. The strict exponent gap in
Theorem~\ref{t:main} then gives counterexamples in integer
dimensions to any larger threshold.
\end{proof}

\subsection{Related work}\label{s:prior}

\paragraph{Higher order.}
For equal dimensions, Zhou
\cite[Theorems 5.23 and 5.26]{Zhou} gives the even-order
value and the odd-order lower bound \eqref{eq:odd}. Liu
\cite{Liu} obtains the odd-order upper bound $m+O(m^{-1/3})$.
Under the hypotheses of \cite[Theorem 7.4 and Proposition 7.8]{Tomar},
Tomar gives the upper bound $m+(5/16+o(1))/m$. We match the
lower bound for every $m$, including all higher odd orders
$2m+1\ge5$, answering
\cite[Problem 8.3]{Zhou}, and compute the exponent for
arbitrary unequal widths.

\paragraph{Three factors.}
Strassen's asymptotic spectrum \cite{Strassen} expresses
asymptotic rank as an extremum of multiplicative evaluations.
Kaski and Micha{\l}ek \cite{KM} use joint types to capture
universal bounds by a sequence of tensors. The spectral geometry
of OpenAI \cite{EG,ATG} gives a metric interpretation of the
evaluations. In three equal dimensions Liu \cite{Liu} gives
the upper exponent $\omega_F/\sqrt3$ in terms of the matrix
multiplication exponent. Alman, Micha{\l}ek and Vassilevska
Williams \cite[Theorem 1.1]{AMVW} bound the universal
exponent over every field between $2/\sqrt3$ and $10161/8503$.

For three logarithmic ranks proportional to $(1,a,b)$,
with 1 largest, Tomar \cite[Theorems A and B]{Tomar} proves
under the hypotheses there that the largest flattening suffices
on $a^2+b^2\le4/5$ and on a staircase extending towards the
axes. The same paper gives the planar obstruction outside the
unit disk. Over $\C$, Zuiddam \cite[Theorem 1.3(iv)]{Zuiddam}
gives $U_\C(n,n,r)=r$ for $n^{4/\sqrt5}\le r\le n^2$.
Our result gives this equality for $n^{\sqrt2}\le r\le n^2$
over every ring in Theorem~\ref{t:main}.
When the logarithms of three integers at least two form a
nondegenerate triangle, \cite[Theorem 1.6(ii)]{Zuiddam} gives
the enclosing-disk lower bound over $\C$ under the condition
$\gamma=\sqrt2$ on the sums-of-squares exponent there,
with equality if also $\omega=2$. The unconditional disk bound over fields follows both
from Theorem~\ref{t:main} and from \cite[Theorem 1.2]{ACMV}.

\paragraph{Independent and concurrent work.}
Alman, Conner, Micha{\l}ek and Vassilevska Williams
\cite[Theorems 1.1 and 1.2]{ACMV} independently obtained the
same sharp exponent for all three-factor formats over fields.
This includes the fixed-format upper bound and the
nonacute flattening criterion. Their Corollary~1.3 also gives
a nonempty Zariski open set of counterexamples for all
sufficiently large dimensions in their parametrization
outside that region.
We had proved the three-group formula for arbitrary order
before learning of their work.

Both proofs use a dual triangle for the acute lower bound.
For the upper bound both use spectral cones and polynomial multiplication
to control the change in price when a site is added. In
particular, convexity of the reciprocal gain in inverse radii
appears in \cite[Proposition 3.1]{ACMV} and in
Theorem~\ref{th:increment} here. Their stationary comparison
uses an overlapping-arc inequality for two measures. We
derive a variance bound by varying the comparison triangle,
analyzing curvature at a limiting circle and treating a
center at the cone vertex separately. They use symmetric binary tensors to study
nonadditivity under direct sums \cite[Corollary 8.1]{ACMV}.

For higher orders, the three-site bound leaves open how to
compare many sites with a single triangle. We vary the weights
to constrain all the distances to a median by a common
distribution on optimal groupings.
The integer upper bound and the construction of a binary
witness common to all rings apply to every order.

\paragraph{Grouping and spectral geometry.}
There is a related three-block question for graph tensors
\cite{Wang,GreBlocks}. There the tensor is specified by a
weighted graph, and grouping vertices gives a matrix
multiplication bound. Here we optimize over all tensors of
a given format and group the widths of the factors.

The weighted-median formulation for integral weights appears
in \cite[Lemma 3.5]{AMVW}. For real weights on a spectral hull
see \cite[Theorem 3.23]{Zhou}, and for the planar lower bound
see \cite[Lemma 3.4]{Tomar}. The central question is why
arbitrary spectral configurations give no further improvement.
We answer it by an inequality for the cost of sharing a label.
For the case of a prescribed tree metric see \cite{Grenfell}.
Our proof must also handle branching along a flat. We use the
polynomial multiplication method of \cite{MM} and the entropy
inequality of \cite{ATG}. The concavity results in
\cite[Lemma 3]{Winters} and \cite[Section 2.1]{Mixing} vary a single
input. We vary several inputs simultaneously.
The argument does not assume a value of the matrix multiplication
exponent.

\section{Why three groups suffice}\label{s:ideas}

There are two triangles in the proof. One has the widths
as side lengths. The other has vertices in a spectral space
and records the cost of moving individual tensor indices.
We begin by relating them.

\subsection{Spectral spaces and the median inequality}

A local restriction applies one linear map on each factor.
Write $X\preceq Y$ if these maps take $Y$ to $X$.
A normalized spectral point is a nonnegative monotone
evaluation $F$ which preserves direct sums and tensor products
as addition and multiplication, and assigns value one to the
unit. For integer tensors we start with positive tensors,
meaning those from which the unit is a restriction, and
extend the evaluation to all arrays. The spectral duality
we use for rank and restriction is stated precisely in
Appendix~\ref{sec:foundations}.

A spectral space assigns prices to positive arrays with
indices placed at sites. Indices at the same site are grouped. The price of a
$q$-valued label shared by the sites of $S$ is $\delta(S)\log q$.
This is the diagonal tensor
$\sum_{j=1}^q\bigotimes_{s\in S}e_j^{(s)}$.
For two sites a shared label is a wire and the rate
$\delta(\{x,y\})$ is the distance $d(x,y)$.
On a finite set of positive diameter these prices have the form
$\delta(S)\log F_S$ for a normalized spectral point. Inserting
a trivial leg elsewhere leaves the price unchanged. Prices of
positive tensors at a single site vanish. The rates and all
finite prices can be rescaled by a common positive constant.

Every normalized spectral point comes from a list with
$\delta=1$ in a complete $\cat$ spectral space. We give the
integer formulation, including the passage to complete spaces,
in Appendix~\ref{sec:foundations}. It covers the spectral spaces
over fields by restricting their evaluations to integer arrays.
The $\cat$ property is the comparison inequality
\begin{equation}\label{eq:cn}
 d(z,\gamma(t))^2\le (1-t)d(z,x)^2+td(z,y)^2-t(1-t)d(x,y)^2
\end{equation}
on the constant-speed geodesic from $x$ to $y$.
We use standard consequences such as metric projection to
closed convex subsets, the first variation formula and the
structure of tangent cones \cite{BH}.

Moving an index of dimension $d_i$ from $z$ to $X_i$ uses
one wire of that size. Placing the whole tensor at $z$ first
therefore gives the price bound $\sum_i(\log d_i)d(z,X_i)$.
The best choice of $z$ leads to the following geometric theorem.

\begin{theorem}[Three groups]\label{t:median}
For every finite list $X$ of $k\ge2$ sites in a complete
$\cat$ spectral space and every $w\in\R_{\ge0}^k$,
\begin{equation}\label{eq:median}
 L_w(X):=\min_z\sum_i w_i d(X_i,z)
             \ \le\ \T(w)\delta(X).
\end{equation}
For each $w$, equality holds for some list of shared price
one on at most three distinct sites in a spectral Euclidean
plane over any field.
\end{theorem}

The minimum exists. One can project onto the bounded closed
convex hull of the sites and use the nested intersection
property for bounded closed convex sets in a complete $\cat$
space. The theorem is about the \emph{value} of an extremum.
It requires no assertion that every maximizing configuration
embeds in the plane.

\paragraph{Sharpness of the geometric bound.}
A triangle in a spectral Euclidean plane costs its
semiperimeter \cite[Theorems 1.2 and 5.3]{EG}.
If $\T(w)=m(w)$, take two sites at unit distance and repeat them
according to a maximizing cut with both parts nonempty.
Such a cut exists even when at most one weight is positive. Otherwise a maximizing grouping
has sums $a_1,a_2,a_3$ forming an acute triangle. Indeed every
clipped or nonacute value comes from a cut. Take vertices
$v_i$ in cyclic order with $|v_i-v_{i-1}|=a_i$,
circumcenter zero and circumradius $R$. There are positive
probabilities $p_i$ with $\sum_i p_iv_i=0$. Form a second
closed triangle by $x_i-x_{i+1}=p_i v_i$. Its perimeter is $R$
and for every $z$,
\[
 \sum_i a_i|x_i-z|\ \ge\ \sum_i\ip{v_i-v_{i-1}}{x_i-z}
              =\sum_i p_i|v_i|^2=R^2 .
\]
Rescale the second triangle by $2/R$ and repeat each vertex on
its group. The list has price one and median cost at least
$2R=\T(w)$. This proves sharpness once the upper bound is known.
The lower bound on tensor rank requires an additional step.
We realize this price up to a small error by one binary tensor,
even when the field is allowed to vary
(Section~\ref{s:binary}).

\subsection{Three sites and the cost of adding a point}

The geometric issue is already present for three sites. A
triangle in a branching space may be thinner than the planar
triangle with the same edges. For instance the three leaves of a unit tripod can have
price $8/3$ by \cite[Theorem 1.1]{Grenfell}, whereas their
semiperimeter is $3$. For three sites in a
complete $\cat$ space put
\begin{equation}\label{eq:M}
 \vmin(X)^2=\inf_{p\in\Delta_3^\circ}
       \frac{\min_z\sum_i p_i d(X_i,z)^2}{4p_1p_2p_3},
\end{equation}
where the probabilities are strictly positive. In the plane
the quotient is $\frac14\sum_i |X_j-X_\ell|^2/p_i$, using
the opposite edge for each $i$. Its infimum is the squared
semiperimeter. The functional $\vmin$ allows for the actual
location of a center in the metric space.

\begin{theorem}[Three-site variance]\label{th:variance}
In every complete $\cat$ spectral space,
$\vmin(X)\le\delta(X)$ for all triples of sites.
\end{theorem}

For widths forming a triangle, Cauchy--Schwarz gives
\[
 \sum_i w_i d(X_i,z)\le
 \sqrt{\sum_i w_i^2/p_i}\,\sqrt{\sum_i p_i d(X_i,z)^2}
 \le\Phi(w)\sqrt{\frac{\sum_i p_i d(X_i,z)^2}{4p_1p_2p_3}} .
\]
The second inequality is \eqref{eq:norm}. Take the infimum.
If one width dominates the sum of the other two, use its site
as center. This proves \eqref{eq:median} for at most three
distinct sites, combining coincident weights. In particular
the low-price configurations in \cite[Question 10.2]{Tomar}
are excluded in the proposed width range.

\begin{corollary}[Equality for nonacute triangles]\label{c:rigid}
Let $w=(1,a,b)$ with $1\ge a\ge b>0$, $a+b\ge1$ and
$a^2+b^2\le1$. For $\delta(X)=1$, we have $L_w(X)=1$
exactly when $X_2=X_3$. Over any field the first flattening
rank is the unique normalized spectral point $F$ for which
\[
 \sup_{n\ge1,\ \dim_i T\le 2^{nw_i},\ T\ne0}
                 n^{-1}\log F(T)=1 .
\]
\end{corollary}
\begin{proof}
For pairwise distinct sites take a minimizing pair $(p,o)$
in \eqref{eq:M}, which exists by Lemma~\ref{lem:apex-normal}.
The preceding Cauchy--Schwarz bound and Theorem~\ref{th:variance}
give
\[
\begin{aligned}
 L_w(X)^2
 &\le 4(p_2p_3+a^2p_1p_3+b^2p_1p_2)\\
 &=4(p_2+a^2p_1)(p_3+b^2p_1)-4a^2b^2p_1^2\\
 &\le (1-(1-a^2-b^2)p_1)^2-4a^2b^2p_1^2<1 .
\end{aligned}
\]
If two sites coincide, the isolated site is at distance one.
The cost is $1$, $a$ or $b$ according to which site is isolated,
and $a<1$.

Restrict $F$ to integer tensors by base change. Transport
bounds the displayed supremum by $L_w(X)$ even for arbitrary
field entries. Indeed the coefficient tensor $C_m$ of
Section~\ref{s:specialize} specializes to $T^{\otimes m}$
by a local map, and its extra width is $o(m)$ for fixed $T$.
In detail, for each center $z$ and nonzero $T$ with $F(T)>0$,
after base change we have
\[
 m\log F(T)\le\log F(C_m)
 \le m\sum_i(\log\dim_i T)d(X_i,z)+O_{T,z}(\log m).
\]
Divide by $m$ and take the limit before minimizing over $z$.
Thus equality forces the wire between sites two and three
to have value one. Moving the third index to the second site
or back uses just such a wire, so grouping those indices
preserves $F$. On matrices the value is rank, since the wire
from the first site has unit price per bit. Conversely the
first flattening attains the exponent by rectangular identities
as $n$ grows, since $a+b\ge1$.
\end{proof}

\paragraph{A common convexity principle.}
Consider a cone with vertex $O$ and directions $e_i$. Suppose
that the shared price is homogeneous about $O$, as happens
on a tangent cone. Include $O$ and some points $e_i/f_i$ in
the list. Write $I(f,y)$ for the increase in price on adding
$e/y$ in a further direction. Our basic inequality is
\begin{equation}\label{eq:key}
             (f,y)\longmapsto 1/I(f,y)\quad\text{is convex},
             \qquad 1/0=+\infty .
\end{equation}
Although the shared price is convex under joint geodesic
interpolation, $I$ is a difference of two such prices.
Equation~\eqref{eq:key} comes from arithmetic.

We use a multiplication tensor for which the degrees at the
inputs can be changed independently. The key is to vary a
whole subset of degrees and pay only the price of a label
shared by that subset and the output. We obtain a concavity
inequality by a change of basis in two polynomial variables.
Next put two separate inputs on the \emph{same} ray at slightly
different radii. In the multiplication tensor both degrees are
still visible. In the label price only the farther site matters.
By varying a fee on one input, the identity relating the
multiplication energy to shared prices switches between the
two sites at a chosen threshold. Sending their separation to
zero gives a convexity inequality for the marginal price.
An integration argument yields \eqref{eq:key}
(Theorem~\ref{th:increment}).

\paragraph{From convexity to the variance bound.}
Suppose a strict violation exists. Start with the minimizing center in \eqref{eq:M}. Passing to its tangent cone
preserves the minimum here and cannot increase the price
(Lemma~\ref{lem:apex-normal}). If a line splits off, the
remaining three directions balance with suitable weights.
Replacing them by planar directions with the same balance
produces a Euclidean triangle of semiperimeter $\vmin(X)$.
The hard step is to prove that this replacement cannot
increase the price (Corollary~\ref{cor:axis}).

Section~\ref{sec:axis} separates the two ends of the line. The slope at either end behaves
on flat sectors like the probability of simultaneous
half-space constraints. The reciprocal estimate controls
the change in this slope on deleting one constraint.

Sections~\ref{sec:cut}--\ref{sec:curvature} compare these
slopes with their planar values. A further tangent introduces
an extra real coordinate. We keep track of it by conditioning
on finite boxes, without assuming a joint probability law
for all the directions. A Gaussian correction allows the
comparison angles to vary freely at a maximum. The resulting
circle condition forces curvature of the wrong sign for a
strict violation. Finally Section~\ref{sec:apex} treats a
center that remains at the cone vertex by varying two inverse radii
and applying the original reciprocal estimate directly.

\subsection{Vary the widths as well as the sites}

For many sites we need compatible comparisons. A planar
comparison for one triple may tell us little about the other
sites. Even the elementary upper bound can be too coarse. For example, in odd order
$\frac12\sum_i w_i$ misses the first correction in \eqref{eq:odd}
by a factor growing with the order.

We argue by contradiction at a maximum of
$L_w(X)/(\delta(X)\T(w))$, allowing both $X$ and $w$ to vary.
First, the maximum cannot have an equal cut. Indeed the mass
inequality
\begin{equation}\label{eq:mass}
    4\sum_{i<j}p_ip_jd(X_i,X_j)
        \le\delta(X)\left(\sum_i p_i\right)^2\qquad(p_i\ge0)
\end{equation}
of Zhou (see Appendix~\ref{sec:mass} for the version we need)
implies the elementary upper bound. To see this, normalize
$\delta=1$, take probabilities $p_i=w_i/W$ and let $o$ minimize
$\sum p_i d(X_i,o)^2$. Strong convexity \eqref{eq:cn} gives
the variance inequality
\[
 \sum_i p_i d(X_i,o)^2+d(o,y)^2\le\sum_i p_i d(X_i,y)^2
\]
by testing a short step from $o$ towards $y$. Average over
$y=X_j$ and use $d_{ij}^2\le d_{ij}$, then
\eqref{eq:mass}. The squared mean distance is at most $1/4$.

With equal cuts excluded, the median is unique. Normalize
$L_w=\T(w)$. At a maximum the directional derivatives in the
weights must satisfy
\[
 \sum_i d(X_i,o_*)h_i\le
       \max_{\text{maximizing groupings }g}
                    \nabla\Phi_g(w)\cdot h ,
\]
where $o_*$ is the median and $\Phi_g$ is the value of grouping
$g$. Consequently \emph{one probability distribution} on the
maximizing groupings recovers the entire vector of radii
from their gradients (Lemma~\ref{l:gradient}). In particular
the radii cannot vary independently when many groupings tie.

This observation works together with two restrictions on
an extremum. First, after normalizing the smallest cut
discrepancy to one, no subset sum lies in an open interval
of length one around $W/2$. Moving a small weight from one
group to another cannot cross the gap. Convexity in
\eqref{eq:norm} then forces all maximizing acute triples to
have the same sorted group sums. Their lightest group consists
of a single site. Second, moving a site incrementally in a
sector at the median bounds the angles of each triangle
there. The angular estimates have to be consistent both
with first variation and with \eqref{eq:mass} on every
sublist. Using the common distribution above makes it
possible to charge the angular estimates to the correct
radii even in the presence of ties.

Sections~\ref{s:weights}--\ref{s:heavy} reduce a violation
to a single site of weight $a$ opposite sites of weights
$k_i\ge1$ adding up to $b+1$. In these units the group
sums are $(a,b,1)$, $|a^2-b^2|<1$. After a change of distance
scale, the radius of a site with $k_i>1$ must be exactly
one. The sum of the deficits from radius one, weighted by
the $k_i$, is strictly less than one. Here $b$ sets the scale and
$q=a^2-b^2\in(-1,1)$ measures the imbalance.

\subsection{Comparing the same sites at different radii}

Two tools exclude this configuration. The first constructs
Euclidean vectors controlling a family of triangles
\emph{simultaneously}. They have to work for all nonnegative
linear tests, since the minimizing probabilities in
\eqref{eq:M} change with the radii. For four balanced cone
vectors we can preserve all four lengths. A variant allows
the length of one distinguished vector to increase. If its
weight in the variance is $x$, the error from a squared
length increase $\eta$ can be charged as $\eta x^2$ for a
unit radius. Only the squared norm of the resultant uses the
longer vector. The second moment keeps the real length.
This quadratic saving is needed when the distinguished site
is far away.

The other tool uses \eqref{eq:key} again. Fix a background
including the vertex and three further points $X_i,X_j,X_k$.
Let $C_i$ be the saving from deleting $X_i$ from the full
list. Write $F_{i|j}(L)$ for the cost of adding $X_i$ to the
background and $LX_j$, where $L>1$ lengthens the $j$th ray.
A supporting line to a convex set in two inverse radii gives
numbers $t_{ij},t_{ik}\ge0$ with sum one, independent of $L$,
such that
\[
       F_{i|j}(L)\le C_i+
          \frac{Lt_{ij}}{L-1+t_{ij}}F_{k|j}(L).
\]
This relates what is saved by deleting one point to what must
still be paid on extending another. For three remaining points,
the row sums of the $t_{ij}$ prevent all pairs from using
large coefficients simultaneously. For larger lists it
suffices to prove a loss in one of two orders of a pair.
Section~\ref{s:exchange} proves both forms.

\paragraph{The finite part of the proof.}
The proof includes seven small verification programs
(Table~\ref{tab:replay}). They check inequalities on closed
real boxes by subdivision and outward integer rounding.
There is no bound on the dimension or the order in the
computation. In particular seven or more unit light sites
are treated together by using $p=1/b$ and two second moments,
before and after removing a shortest radius. The parameter
box includes $p=0$. Verifying only sampled parameters or a
large finite number of orders would not suffice.

\paragraph{Reading the proof.}
Sections~\ref{s:specialize} and~\ref{s:binary} deduce the tensor
claims from Theorem~\ref{t:median}. Sections~\ref{sec:tangent}--%
\ref{sec:apex} prove the three-site and reciprocal-increment
inequalities without computer assistance. The proof for
arbitrary weights begins in Section~\ref{s:weights}. It uses
only the results summarized there from the earlier sections.
The appendices establish the precise arithmetic and geometric
inputs used throughout.

\section{A single decomposition over the integers}\label{s:specialize}

Here and in Section~\ref{s:binary} assume the geometric upper
bound of Theorem~\ref{t:median}. An integer array is
\emph{admissible} if some entry is a unit. For such an array
$S$ and any normalized integer spectral point $F$ in its order,
transport and \eqref{eq:median} give
\[
 \log F(S)\le\min_z\sum_i (\log\dim_i S)d(X_i,z)
                 \le \T((\log\dim_i S)_i).
\]
Here $\dim_i$ is the size of the $i$th index. By spectral
duality \eqref{e:duality}, the same bound holds for
$\log\tR_\Z(S)$. We next pass from these arrays to arbitrary
coefficients, including zero divisors.

\begin{proof}[Proof of Corollary~\ref{c:symbolic} and
the upper bound of Theorem~\ref{t:main}]
Fix the format $\dvec$, put $D=\prod_i d_i$, $w_i=\log d_i$
and designate factor $i_0$. For the array of indeterminates
$\mathsf X$ form the integer array
\[
 C_m=\sum_{|\alpha|=m}e_\alpha\otimes
       [\mathsf X^\alpha]\mathsf X^{\otimes m}.
\]
Group the coefficient index with factor $i_0$. The array
$C_m$ is binary, is admissible and has widths
\[
      m w+e_{i_0}\log\binom{m+D-1}{D-1}.
\]
Thus $\log\tR_\Z(C_m)\le m\T(w)+o(m)$, since the format
is fixed and $\T$ is continuous and homogeneous.

Let $L_n$ be the smallest length of a decomposition with the
specified homogeneous dependence confined to factor $i_0$.
Coefficient extraction and substitution give
$L_n=\mathrm R_\Z(C_n)$. Adding exponent vectors on factor
$i_0$ gives $C_{m+n}\preceq C_m\otimes C_n$. It follows that
$L_n$ is submultiplicative and, for each fixed $m$,
\[
       \lim_n L_n^{1/n}=\lim_r L_{mr}^{1/(mr)}
                    \le \tR_\Z(C_m)^{1/m}.
\]
Sending $m$ to infinity proves the corollary. The order of
limits lets us use an asymptotic rank estimate for $C_m$
without needing a comparable finite rank bound for it.
Specialize the indeterminates to the entries of the given
array over $A$ and take roots. This gives \eqref{eq:finite}
at the actual widths and hence at any larger widths.
\end{proof}

\section{A binary lower bound uniform in the format and the ring}
\label{s:binary}

We first work in a plane over a field and then remove the
dependence of the witness on the plane, the field and the
desired precision. The proof uses only three nontrivial
indices, even for the arbitrary-order theorem.

\subsection{Three vertices and one midpoint}

For a planar triple $x$ write
$L_x(u)=\min_z\sum_{i=1}^3 u_i|z-x_i|$.
A single midpoint lets us use the same number of wires in the
spectral separation argument at every precision.

\begin{lemma}\label{lem:fourflat}
Let $x_4=(x_1+x_2)/2$. If $y_1,\ldots,y_4$ in a $\cat$ space
have the same six distances as $x_1,\ldots,x_4$, then
$\sum_{i=1}^3 u_i d(p,y_i)\ge L_x(u)$ for all points $p$
and all $u\ge0$.
\end{lemma}
\begin{proof}
Set $d_{ij}=|x_i-x_j|$ and take the geodesic $\gamma$
from $y_1$ to $y_2$. The fourth point is its midpoint.
By \eqref{eq:cn} on all subintervals the function
$d(y_3,\gamma(t))^2-t^2 d_{12}^2$ is convex. It agrees
with its endpoint chord at the midpoint, hence everywhere.
Thus
\[
 d(y_3,\gamma(t))^2=(1-t)d_{13}^2+td_{23}^2-t(1-t)d_{12}^2.
\]
For probabilities $\lambda_i$, put $a=\lambda_1+\lambda_2>0$
and $t=\lambda_2/a$. Two applications of \eqref{eq:cn} give
\begin{align*}
 \sum_i\lambda_i d(p,y_i)^2
 &\ge a d(p,\gamma(t))^2+\lambda_3d(p,y_3)^2
                 +(\lambda_1\lambda_2/a)d_{12}^2\\
 &\ge a\lambda_3 d(y_3,\gamma(t))^2
                 +(\lambda_1\lambda_2/a)d_{12}^2\\
 &=\sum_{i<j\le3}\lambda_i\lambda_jd_{ij}^2
   =\min_z\sum_i\lambda_i|z-x_i|^2 .
\end{align*}
This also holds for $a=0$. Multiplying the first and last
expressions by the total mass gives, for all $m_i\ge0$,
\[
 \sum_i m_i d(p,y_i)^2\ \ge\ \min_z\sum_i m_i|z-x_i|^2,
\]
including the trivial case of zero total mass.
Apply this to $m_i=u_i/s_i$, add $\sum_i u_i s_i$ and take
the infimum over $s_i>0$, using $2r=\inf_{s>0}(s+r^2/s)$.
This includes zero distances and coincident vertices.
\end{proof}

\subsection{A finite list over the integers}

Let $x$ range over all planar triples of perimeter two. Every
field has a spectral plane \cite[Theorem 1.2]{EG}. The price
of the triple is one by \cite[Theorem 5.3]{EG}, and remains
one after adding $x_4$. Write $F_x$ for the normalized
evaluation on the first three sites, for any choice of the
plane. We also allow repeated sites, grouping the legs placed
there. The evaluation of an integer tensor means evaluation
after base change to the field.

\begin{lemma}\label{lem:finiteprice}
Given $u\in\Z_{\ge0}^3$ and rational $\epsilon>0$, one can
compute a finite list of integer tensors $T$ of respective
formats $(2^{h u_i})_{i=1}^3$, with positive integer scales $h$.
For every $x$ and every choice of $F_x$ as above some member
satisfies
\[
                 h^{-1}\log F_x(T)>L_x(u)-\epsilon .
\]
\end{lemma}
\begin{proof}
Fix $x$ with $L_x(u)>0$ and rational $0<\ell<L_x(u)$.
Write $B=2^\ell$. Use four old parties, including the midpoint,
and a new one $p$. Let $G_e$ be the six binary wires on pairs
of old parties, $t_e=2^{d_e}$ the desired values. Let
$S=\prod_{i=1}^3\wire_{pi}(2^{u_i})$ be a star with center
$p$. A product denotes tensor product with corresponding legs
grouped. For every normalized integer spectral point $\psi$
on five parties,
\[
 \big[\psi(G_e)=t_e\text{ for all }e\big]\ \Longrightarrow\
             \log\psi(S)\ge L_x(u)>\ell .
\]
Indeed its sites have a $\cat$ realization by
Appendix~\ref{sec:foundations}, so Lemma~\ref{lem:fourflat}
applies. These spectral points need not come from planes.

For $v>0$ write $P(v)=\sum_e(a_e v_e+b_e/v_e)$.
We can choose positive integers $a_e,b_e,c,d$ with
\begin{equation}\label{eq:penalty}
 P(t)+dB<c<\min_\psi\big(P((\psi(G_e))_e)+d\psi(S)\big).
\end{equation}
Start with $a_e=1/t_e,b_e=t_e$ and $d=1$. The penalty has
a unique minimum at $t$. On the compact set where $\psi(S)\le B$
there is a strictly positive gap above this minimum if the set
is nonempty. Scale up the penalty, use compactness of the whole
spectrum, and approximate the coefficients and an intermediate
separator by rationals before clearing denominators.

Put $M=\prod_e G_e$ and $M_e=\prod_{f\ne e}G_f$.
Using addition for direct sum on all five parties, form
\[
                Y=dMS+\sum_e(a_e MG_e+b_e M_e).
\]
Both $cM$ and $Y$ are positive and $\psi(cM)<\psi(Y)$.
By \eqref{e:duality} there are positive integers $n,K$ with
\begin{equation}\label{eq:finitecert}
          (cM)^n\preceq K Y^n\ \text{over }\Z,\qquad
                       c^n>K(P(t)+dB)^n .
\end{equation}
Indeed the necessary multiplicities have $n$th root tending
to one. We use just one such finite restriction.

On the left contract the copy index at $p$ by the all-ones
covector. The remaining four-party tensor is the direct sum
of $c^n$ copies of $M^n$. Pull the covector back along the
integer restriction and expand the right side. On a fixed
branch the $p$ index sees only the stars and the branch
label. If there are $h$ stars, the contraction before the
remaining four local maps gives an integer tensor $T$ of
format $(2^{hu_i})_i$, with trivial fourth leg, times the old
wire product. The old wire product is untouched. The branch
with no stars has only an integer scalar in place of $T$.
The resulting arrays need not be positive.

Now pass to the field. The four old parties have a normalized
evaluation $F$ restricting to $F_x$. A sum of local images
has value at most the sum of the source values by factoring
through a direct sum. If $F_x(T)\le B^h$ on every branch
with $h>0$, multiplicativity on each branch gives
\[
              c^n F(M)^n\le K F(M)^n(P(t)+dB)^n .
\]
The scalar branches cost at most one times their wire values.
This contradicts \eqref{eq:finitecert}. The successful branch
may depend on the field, but all candidate arrays were obtained
over $\Z$.

\paragraph{Effective compactness.}
Translate $x_1$ to zero and let $x_2,x_3$ range over the square
$[-1,1]^2$, which suffices since the diameter is at most one.
For $z\in\mathbb Q^2$ put $C_z(x)=\sum_i u_i|x_i-z|$.
The four-dimensional cube is covered by the open sets defined
by the following three conditions.
\begin{enumerate}
\item The perimeter is strictly less or strictly greater than two.
\item $C_z(x)<\epsilon$ for some $z$ (use a single entry one
at scale one).
\item For some positive rational $\ell$ and $z$ one has
$C_z(x)<\ell+\epsilon$, and both tests \eqref{eq:finitecert}
hold for a specified choice of integers and restriction matrices.
\end{enumerate}
At positive median cost choose $\ell$ strictly between
$\max(0,L_x(u)-\epsilon)$ and $L_x(u)$ and approximate a
minimizing center by $z$. This proves coverage. Only the
two tests in \eqref{eq:finitecert} are required of a certificate.
The integer matrix equality is decidable and the strict real
inequalities can be certified on closed rational boxes by
arbitrarily fine interval enclosures. Enumerate all choices,
boxes and precisions in parallel. Finite coverage by boxes
is decidable by sorting endpoints in each coordinate and
including the lower-dimensional faces. Every point belongs to
a relatively open box whose closure can be certified, so the
search terminates by compactness. Collect the positive-scale
arrays from all branches of the selected certificates and the
scale-one array. This proves the lemma.
\end{proof}

\subsection{One array for all lists and all precisions}\label{s:add}

In this subsection use $k=3$ and order the dimensions of the grouped
format $\dvec$ so that $d_1=D$ is largest. Write $w_i=\log d_i$ and let
\[
 L=\lfloor\log D\rfloor,\quad
 g=\left\lfloor\frac{\lfloor\log L\rfloor}{3k}\right\rfloor,\quad
 q=\left\lfloor\frac{L-\lceil\sqrt L\rceil-1}{g}\right\rfloor,
 \quad s_i=\left\lfloor\frac{g\log d_i}{L+1}\right\rfloor .
\]
If a denominator or a logarithm is undefined, $g$ or $q$ is
less than one, or the tensor below does not fit, use a single
entry one, with the other entries zero.

Use words of length $q$ on alphabets of sizes $2^{s_i}$ at
the respective sites. In addition to its word, site one records
an integer in $[0,q]$ for each of the $b=2^{\sum_i s_i}$
joint letters. Put a one precisely when this record counts
the occurrences of each joint letter in the tuple of words.
Pad by zeros. Denote the resulting binary tensor by $W_{\dvec}$.
For any array $T$ with these alphabet sizes over any
commutative ring with identity,
\begin{equation}\label{e:register}
                   T^{\otimes q}\comp W_{\dvec}
\end{equation}
whenever the word construction is used. Indeed site one
multiplies by the monomial in the entries of $T$ with exponents
given by the record and then discards the record. This is
the joint type construction of \cite{KM} with the record stored
locally.

For large $D$ the log of the register size is bounded by
$L^{1/3}\log(q+1)=o(\sqrt L)$. The word at the first site
uses at most $qg\le L-\lceil\sqrt L\rceil-1$ bits. At any
other site $qs_i\le\log d_i$. These estimates prove that the
construction fits. The floors defining $s_i$ can be found
from the bit length of $d_i^g$. Decoding the $b$ counts and
comparing them with the words uses polynomial time in
$k\log(2D)$ since $b\le L^{1/3}$ and $q\le L$ when they are
used. We order the words and the count vectors lexicographically.

\begin{lemma}\label{l:add}
For $k=3$ and rational $\xi>0$, for $D$ above a computable
threshold,
\[
             \log F_x(W_{\dvec})\ge L_x(\wvec)-\xi\log D
\]
for every normalized planar triple and field as above.
\end{lemma}

\begin{proof}
Let $\lambda_i=\log_D d_i$ and $u_i=\lfloor J\lambda_i\rfloor$
for a positive integer $J$. Take $H$ from
Lemma~\ref{lem:finiteprice} with error one, maximized over all
vectors in $\{0,\ldots,J\}^k$. Choose a successful array $T$
of scale $h\le H$ for the given $x$ and $F_x$. For sufficiently large $D$ put
$r=\lfloor(g/J-2)/h\rfloor\ge1$. Then $rhu_i\le s_i$ since
\[
      rhu_i\le (g-2J)\lambda_i
            \le \frac{g\log D}{L+1}\lambda_i
\]
and the left side is an integer. Padding $T^{\otimes r}$ and
using \eqref{e:register} gives
\[
 \frac{\log F_x(W_{\dvec})}{\log D}
       \ge\frac{qrh}{\log D}
          \big(JL_x(\boldsymbol\lambda)-k-1\big).
\]
Here we used the diameter bound to round the weights.
If the bracket is nonpositive we also have the bound zero.
Otherwise $L_x(\boldsymbol\lambda)\le k$ and
\[
 1\ge\frac{qrhJ}{\log D}\ge
 \frac{L-\lceil\sqrt L\rceil-1-g}{L+1}
              \left(1-\frac{J(2+H)}g\right).
\]
Choose $J$ to make $(k+1)/J<\xi/2$, then increase the threshold
on $L$ so that the right side exceeds $1-\xi/(2k)$. These
choices are effective, for instance by using $g\le\sqrt L$
and $g\ge(\log L-1)/(3k)-1$ for large $L$.
\end{proof}

\subsection{Back to the original factors}

\begin{proof}[Completion of Theorem~\ref{t:main}]
Write $w_i=\log d_i$ for the original format.
If $\T(w)=m(w)$, a rectangular identity across a best cut
already proves the lower bound over every $A$. Otherwise fix
a maximizing grouping, necessarily acute. Its three dimensions
are the products $D_i$ within the three groups, with
$D=\max_i D_i\ge(\prod_i d_i)^{1/3}$. For $a_i=\log D_i$,
the triangle in Section~\ref{s:ideas} gives
$L_x(a)\ge\Phi(a)=\T(w)\ge\log D$ after scaling to price one.
Use the tensor of Lemma~\ref{l:add} in the grouped format
and split its indices back into the original factors. Fix
any $A$ and a residue field $K$. Reduction to $K$ and
grouping indices can only lower rank on every power, and
the spectral value over $K$ lower bounds asymptotic rank.
Thus the resulting single binary array $W$ satisfies
\[
      \log\tR_A(W)\ge \T(w)-\xi\log D
                     \ge (1-\xi)\T(w).
\]
The threshold on the original product is at most the cube
of the threshold in Lemma~\ref{l:add} and has no dependence
on the original order.

\paragraph{Making the choice of groups effective.}
Exact comparison of expressions in logarithms is unnecessary.
If $d_i\ge\prod_{j\ne i}d_j$ for some $i$, the singleton cut
is optimal by clipping. Otherwise $m(w)\ge W_0/3$ where
$W_0=\sum w_i$. Indeed accumulate widths until reaching
$W_0/3$. If the sum exceeds $2W_0/3$, the last width alone
suffices. Compute the two values in \eqref{eq:twocuts}
to absolute error $1/8$ (with just the cut when the gap vanishes), using the continuous piecewise
formula for $\Phi$. For instance one can clip with min
operations and maximize \eqref{eq:norm} by interval
subdivision on a compact simplex. If the largest estimated
value is within $1/2$ of the estimated best cut, use a
maximizing cut, found by integer comparison of products.
Its value is at least $\T(w)-3/4$. Otherwise the winning
grouping has actual value strictly above $m(w)$ and within
$1/4$ of $\T(w)$. Use that grouping in the construction.
The additional loss is at most one, which is absorbed by
taking $\xi<\eta$ and increasing the effective threshold
on $W_0$. This choice of array is independent of $\eta$.

Finally for $d_i(n)=\lfloor 2^{nw_i}\rfloor$ the scaled
logarithms tend to $w$. Homogeneity and continuity give
both limits in Theorem~\ref{t:main}. For $w=0$ the value
is immediate.
\end{proof}

\subsection{One binary tensor that simulates every input}\label{s:simulate}

A tensor of maximum asymptotic rank need not generate other
tensors efficiently. For example, in four equal dimensions $N$
the product of two disjoint identity matrices has asymptotic
rank $N^2$, yet every power has rank one across the cut
separating the matrices. We now keep the original factors
separate and approximate all spectral evaluations at once.

\begin{theorem}\label{t:simulate}
There is a binary tensor $U_{\dvec}$ in each format $\dvec$
with the following property. Fix the order $k$ and $\epsilon>0$.
For $\max_i d_i$ sufficiently large in terms of $k,\epsilon$
and all $n$ sufficiently large in terms of $\dvec,\epsilon$,
the generic tensor $\mathsf X$ of Corollary~\ref{c:symbolic}
satisfies
\[
  \mathsf X^{\otimes n}\preceq
           U_{\dvec}^{\otimes\lceil(1+\epsilon)n\rceil}
                 \quad\text{over }\Z[\mathsf X].
\]
At any one chosen factor of dimension greater than one the
local matrix has homogeneous entries of degree $n$. All other
matrices are integral. Thus the same source works for every
input over every ring in Theorem~\ref{t:main}.
\end{theorem}

\begin{proof}
Omit factors of dimension one, restoring them at the end.
For a single remaining factor use a coordinate vector as source
and map it to the desired power. Write $k\ge2$ for the remaining
order. We first extend the finite list argument, then control
the loss when some dimensions grow much more slowly than others.

\paragraph{Finite lists for arbitrary sites.}
Let $X$ realize a normalized integer spectral point $F$,
so $\delta(X)=1$. For any fixed $u\in\Z_{\ge0}^k$ and $\xi>0$
there is a finite list, independent of $X,F$, of integer arrays
of shapes $(2^{hu_i})_i$ at positive integer scales $h$
such that some member satisfies
\[
                h^{-1}\log F(T)> L_u(X)-\xi .
\]
To see this, append iterated midpoints in a fixed order that
eventually includes a midpoint of every pair. These additions
preserve the shared price by Appendix~\ref{sec:foundations}.
Indeed, duplicating either endpoint is free, so joint convexity
bounds the price with the midpoint added by the original price.
Deletion gives the reverse inequality.
The resulting list is dense in the closed convex hull.
Consider the compact set of symmetric distance records
$D=(d_{ij})$ in the countable unit cube with zero diagonal
and $d_{il}=d_{jl}=d_{ij}/2$ at each designated midpoint $l$
of $i,j$. We need impose no further conditions. Put
\[
 H_m(D)=\min_{j\le m}\sum_{i=1}^k u_i d_{ij},\qquad
 H(D)=\inf_{m\ge k}H_m(D).
\]
For actual records $H(D)=L_u(X)$ by projection onto the hull.

Fix $0<\ell<H(D)$. For all sufficiently large $m$, any
normalized integer spectral point on the first $m$ parties
and an extra party $p$ realizing the recorded old distances
has $\sum_{i=1}^k u_i d(p,X_i)>\ell$. Otherwise, along
counterexamples with $m\to\infty$, take a diagonal subsequence
on which all distances from $p$ converge. Write $f_j$ for
their limits. The old record is then a pseudometric. Every
pair has a midpoint satisfying \eqref{eq:cn} against every
old point, so the metric completion after identifying points
at distance zero is $\cat$ by the midpoint criterion.
The $1$-Lipschitz function $f$ with values $f_j$ extends to
this completion. Its square satisfies \eqref{eq:cn} in place
of the squared distance to $z$, first at midpoints by passage
to the limit, then on segments by dyadic subdivision.
Consequently $f^2$ has a minimizer $y$ (any minimizing
sequence is Cauchy by the midpoint inequality). Testing on
the segment from $y$ to $X_i$ and letting the parameter tend
to zero gives $f_i^2\ge f(y)^2+d(y,X_i)^2$.
Thus $H(D)\le\sum_i u_i f_i\le\ell$, a contradiction.

Take $m$ also large enough that $H_m(D)<\ell+\xi$, choosing
$\ell$ within $\xi$ of $H(D)$. Use all pairs among the $m$
old parties as wires, with $t_{ij}=2^{d_{ij}}$, and the star
$S=\prod_{i=1}^k\wire_{pi}(2^{u_i})$. The implication just
proved is precisely the separation needed in
\eqref{eq:penalty} with $B=2^\ell$. The same penalty,
integer restriction \eqref{eq:finitecert} and contraction
of the copy index apply with $m$ old parties. For an actual
record evaluate the resulting branches with the extended
integer spectral point on those parties, using the additive
extension of Appendix~\ref{sec:foundations} on arbitrary
arrays. Write $G$ for this evaluation on the $m$ old parties.
For a branch array $T$ on the first $k$ parties with trivial
legs elsewhere, restriction and compatibility give
\[
 G(T)^r\le G(1\oplus_k T^{\otimes r})=1+F(T)^r .
\]
Here the direct sum is on the first $k$ parties only and
the resulting array is positive. Taking roots gives
$G(T)\le\max\{1,F(T)\}$. As before some branch with $h>0$
has $G(T)>B^h$, hence $F(T)>B^h$ since $B>1$.
The strict scalar test in \eqref{eq:finitecert} and
$H_m(D)<\ell+\xi$ persist on an open neighborhood with the
same restriction and branch arrays. The sets $H_m(D)<\xi$
use a single entry one at scale one and cover $H(D)=0$.
A finite subcover proves the assertion.

Use the word and count construction of Section~\ref{s:add}
with this $k$ in place of three. The register estimate still
holds since $\sum_i s_i\le kg$. The proof of Lemma~\ref{l:add}
uses only the finite lists for $u\in\{0,\ldots,J\}^k$,
the diameter bound and \eqref{e:register}. It gives, for
$w_i=\log d_i$ and $D=\max_i d_i$ sufficiently large,
\[
                \log F(W_{\dvec})\ge L_w(X)-\xi\log D .
\]

\paragraph{A relative bound.}
Order the dimensions decreasingly, breaking ties by index.
Reserve two first-index positions for a binary diagonal on
all factors, and $k$ disjoint first-index blocks of length
$M=\lfloor D/(2k)\rfloor$ each. If these do not fit, use
just the diagonal. In block $b$ put
\[
 W_{(e_b,d_2,\ldots,d_b)}\otimes
       \bigotimes_{j>b}\wire_{1j}(d_j),\qquad
 t_b=\prod_{j>b}d_j,\quad e_b=\lfloor M/t_b\rfloor .
\]
Skip blocks with $e_b=0$, use a single entry one for the
first tensor if $b=1$, and put a largest dimension first
when constructing $W$, undoing the permutation afterwards.
Pad by zeros. Projection of the first index selects each
block or the diagonal. This defines $U=U_{\dvec}$ independently
of the desired accuracy.

Fix $0<\eta<1$, put $\theta=\eta/(10k)$ and choose the first
$b$ with $w_{b+1}<\theta w_b$, or $k$ if there is none.
Then $w_b\ge\theta^k w_1$, $\tau=\log t_b\le k\theta w_b$
and, for large $D$, $w_1-\log e_b\le\tau+\log(8k)$.
Write $L_B$ for the median cost of the first $b$ sites with
their original weights, $\delta$ for their shared price and
$A_0=\sum_{j>b}w_jd(X_1,X_j)$. Sending a binary label from
a median to the first $b$ sites costs at least $\delta$.
Testing the full list at this median gives
\[
 \delta w_b\le L_B,\qquad
 L_w(X)\le L_B+A_0+\tau L_B/w_1 .
\]
If $\delta=0$ the first sites coincide and the tail wires
alone suffice. Otherwise normalize the prefix and all its
iterated midpoints by dividing prices by $\delta$. Its hull has diameter at most one in
this normalization. In the original metric a median for the
shortened prefix can be chosen in its hull, within $\delta$
of the first site. Thus shortening costs at most
$\delta(w_1-\log e_b)$. Shortening the first index and applying
the additive estimate with $\xi=\eta\theta^k/4$ gives
\[
 \log F(U)\ge L_B+A_0-\delta(\tau+\log(8k)+\xi w_1).
\]
Indeed $e_b$ tends to infinity uniformly and the shortened
format has largest width at most $w_1$. The deficit from
$L_w(X)$ is at most
$(2k\theta+\eta/4+\log(8k)/w_b)L_B$. For large $D$ this proves
$\log F(U)\ge(1-\eta)L_w(X)$ simultaneously for all $F$.

\paragraph{From prices to local maps.}
Form $C_r$ as in Section~\ref{s:specialize} at the chosen
factor. Let $a_r$ be the least number of copies of $U$ from
which $C_r$ is an integer restriction. The binary diagonal
makes $a_r$ finite. Addition of exponent vectors makes it
subadditive. With $V=\prod_i d_i$, transport gives
\[
 \log F(C_r)\le rL_w(X)+\log\binom{r+V-1}{V-1}
 \le \frac{r}{1-\eta}\log F(U)+O_{\dvec}(\log(r+1)).
\]
Choose $\eta$ and $\rho$ with $(1-\eta)^{-1}<\rho<1+\epsilon$.
Since $\log F(U)\ge1$, for large fixed $r$ we have
$F(C_r)\le F(U)^{\lceil\rho r\rceil}$ for every $F$.
By \eqref{e:duality},
\[
 C_{rj}\preceq C_r^{\otimes j}\preceq
 u_j U^{\otimes j\lceil\rho r\rceil},\qquad \log u_j=o(j).
\]
The diagonal absorbs the multiplicity at a cost of at most
$\lceil\log u_j\rceil$ extra copies. Hence
$\lim_n a_n/n\le\lceil\rho r\rceil/r<1+\epsilon$
for sufficiently large $r$. Contract unused copies to the
unit and substitute the monomials at the chosen factor.
There are only finitely many choices of that factor.
\end{proof}

\tocgroup{The three-site inequality}
\section{Tangent cones and transverse balance}\label{sec:tangent}

We now prove the geometric inequalities. For the rest of the main
text we use the integer spectral spaces of Appendix~\ref{sec:foundations}.
Any compatible system over a field restricts to such prices on
integer arrays by base change. All tangent
cones are completed metric tangent cones. In particular, we
do not require local compactness or the extension of geodesics.

\begin{lemma}[Tangent prices]\label{lem:tangent-price}
Let $X$ be a closed convex subset of a complete CAT(0)
spectral space and let $o\in X$. The tangent cone $T_oX$
admits a closed convex isometric embedding in a complete
CAT(0) spectral space. With the prices induced by this
embedding, its shared prices are homogeneous about the vertex.
For every finite list $x_i\in X$,
\[
 \delta_{T_oX}(\{\log_o x_i\}_i)
 \le \delta_X(\{x_i\}_i).
\]
Here $\log_o x$ has length $d(o,x)$ and the direction of
$[o,x]$, with $\log_o o=0$.

If $o$ minimizes $\sum_i a_i d(x_i,z)^2$ over $X$, where
$a_i\ge0$, then
\[
 \sum_i a_i\ip{\log_o x_i}{V}\le0
                 \qquad(V\in T_oX).
\]
On a metric cone we write $|V|$ for the distance to its vertex and
$\ip{U}{V}=(|U|^2+|V|^2-d(U,V)^2)/2$.
\end{lemma}

\begin{proof}
Use geodesic germs $\gamma$ starting at $o$, parametrized
with arbitrary constant speed. Their tangent pseudodistance is
\[
 d_0(\gamma,\eta)=
 \lim_{t\downarrow0}\frac{d(\gamma(t),\eta(t))}{t}.
\]
The limit exists by convexity of distance. By the angle
comparison formula it is the cone distance for the
Alexandrov angle. Quotienting by zero distance and completing
gives $T_oX$. In particular $\log_o$ is nonexpanding.

Fix $t_n\downarrow0$ and a nonprincipal ultrafilter.
Take the pointed ultralimit of the ambient spectral spaces
with all prices multiplied by $t_n^{-1}$ and basepoint $o$.
The map $\gamma\mapsto[\gamma(t_n)]$ is isometric for $d_0$
and extends to the completion. Its image is closed.

For clarity, we verify convexity of the image. For two germs
$\gamma,\eta$, let $m_t$ be the midpoint of
$\gamma(t),\eta(t)$ in $X$. The vector
$V_t=t^{-1}\log_o m_t$ belongs to the tangent cone and
satisfies
\[
 \max\{d_0(V_t,\dot\gamma),d_0(V_t,\dot\eta)\}
 \le \frac{d(\gamma(t),\eta(t))}{2t}.
\]
In the ambient ultralimit the CAT(0) midpoint inequality
therefore implies that the images of $V_t$ converge, as
$t\downarrow0$, to the midpoint of the two images.
Closedness and density give midpoint convexity for the entire
image, hence convexity.

For finitely many germs the induced shared price is
\[
 \lim_{t\downarrow0}
       t^{-1}\delta_X(\{\gamma_i(t)\}_i).
\]
Indeed the numerator is convex in $t$ and vanishes at zero.
This ordinary limit agrees with the ultralimit price.
Replacing $t$ by $st$ proves homogeneity for every $s>0$.
Taking the germs from $o$ to $x_i$ on the unit time interval
gives the asserted inequality by convexity. The transport
bound extends homogeneity to completed directions.

Finally, the first variation formula along a germ of
velocity $V$ gives
\[
 \left.\frac{\dd}{\dd t}\right|_{0+}
 d(x_i,\gamma(t))^2=-2\ip{\log_o x_i}{V}.
\]
Minimality gives the claim on germs, and continuity gives it
on their completion.
\end{proof}

\begin{lemma}[Splitting off a radial coordinate]
\label{lem:transverse}
Suppose that a closed convex spectral copy of
$\R^m\times C$ is given, where $C$ is a complete CAT(0)
metric cone. For a unit vector $w\in C$, the tangent cone
of this copy at $(0,w)$ has a price-preserving realization
of the form
\[
                 \R^m\times\R\times C',
\]
with the tangent prices of Lemma~\ref{lem:tangent-price},
where $C'$ is a complete CAT(0) metric cone. The new real
coordinate points radially outwards.

For each unit vector $e_i\in C$, put
$c_i=\ip{e_i}{w}$ and $b_i=\sqrt{1-c_i^2}$. The germ
$w+t e_i$, formed in the flat sector of $w,e_i$, has
velocity
\[
                       E_i=(c_i,b_i e_i')
\]
in the last two factors, with $e_i'$ a unit vector of $C'$
when $b_i>0$. For opposite rays use their common line.

Let $\lambda_i\ge0$. If
\[
 \sigma=\sup_{|u|=1}\sum_i\lambda_i\ip{e_i}{u}>0,
\]
the supremum is attained. At any maximizing $w$, even
when the supremum is zero, the
transverse vectors satisfy
\[
       \sum_i\lambda_i b_i\ip{e_i'}{Z}\le0
                         \qquad(Z\in C'),
\]
where terms with $b_i=0$ are omitted.
\end{lemma}

\begin{proof}
The tangent construction commutes with finite metric
products by the squared product distance formula. Write
$C$ as the Euclidean cone over its unit directions with
angular distance. Directions at distance less than $\pi$
are joined by a shortest angular arc, whose cone is a flat
sector. This also follows directly by taking the directions
along the segment between the two unit points and applying
the cone cosine formula.

Every geodesic germ at $w$ lies in such a sector or on the
radial line, by taking a sufficiently short initial segment.
In polar coordinates its radius and angular displacement
from $w$ have the expansions
\[
             1+at+O(t^2),\qquad bt+O(t^2),
             \qquad b\ge0.
\]
The angular motion follows a fixed angular geodesic germ.
Conversely every such angular germ, every $b>0$ and every
$a\in\R$ are realized by a straight segment in its sector.
For $b=0$ use the radial line.

For two germs with radial speeds $a,\tilde a$ and angular
coordinates $\xi(t),\tilde\xi(t)$, the cone cosine formula
gives
\[
 \frac{d_C(\gamma(t),\tilde\gamma(t))^2}{t^2}
 =(a-\tilde a)^2+
 \frac{d_{\rm ang}(\xi(t),\tilde\xi(t))^2}{t^2}+o(1).
\]
The angular limit exists by first taking the corresponding
germs of radial speed zero. It is unchanged by angular
reparametrizations differing by $O(t^2)$. Thus the germ
pseudometric splits as the product of the radial line and
the zero-radial-speed germ pseudometric. Completing gives
the asserted product. The second factor is a complete
CAT(0) cone, being the closed convex zero-coordinate slice
of the tangent cone, invariant under tangent dilations.
The formula for $E_i$ follows in its individual sector.
No common flat containing all the $e_i$ is required.

For attainment, minimize $\sum_i\lambda_i d(e_i,z)^2$
in $C$. A minimizer exists by completeness and the CAT(0)
midpoint inequality. On writing $z=ru$, the objective is
\[
       (1+r^2)\sum_i\lambda_i
                 -2r\sum_i\lambda_i\ip{e_i}{u}.
\]
Positivity of $\sigma$ excludes the vertex and radial
minimization proves attainment.

For the transverse assertion put $\Lambda=\sum_i\lambda_i$
and $A=1+\Lambda-\sigma\ge1$. The extra point $Aw$ of weight
one makes $w$ a barycenter even if $\sigma=0$. Indeed,
\[
 \sum_i\lambda_i d(e_i,ru)^2+d(Aw,ru)^2
 \ge \Lambda+A^2+(1+\Lambda)(r^2-2r)
\]
with equality at $ru=w$. Apply Lemma~\ref{lem:tangent-price}
at $w$ with velocity $(0,Z)$. In the individual sectors,
$\log_w e_i=(c_i-1,b_i e'_i)$ and $\log_w(Aw)=(A-1,0)$.
The transverse inequality follows.
\end{proof}

\section{Multiplication with a subset of variable inputs}\label{sec:profile}

We now use natural logarithms. This multiplies base-two
prices by $\ln 2$ and leaves distances and label rates unchanged.
Fix an output $O$ and finitely many inputs, at least one at positive distance from $O$. Denote the common label price of the list, including $O$, by $D$. Write $M(n)$ for the multiplication of homogeneous binary forms of degrees $n_i$ into forms of degree $\sum n_i$. Dehomogenizing identifies this with ordinary polynomial multiplication. Denote tensor price by $\mathcal H$. Appendix~\ref{sec:reduction} proves the following integer form of
\cite[Lemma 9.1, equation (10.1) and Lemma 10.3]{MM}.
\begin{itemize}
\item If $n_i/N\to u_i>0$, then
\[
 \mathcal H(M(n))=D\log N+P(u)+o(1).
\]
The finite continuous profile $P$ is nondecreasing, with $P(tu)=P(u)+D\log t$. Its energy on positive fees is
\[
 Q(f)=D+\sup_{u>0}(P(u)-f\cdot u),\qquad Q(tf)=Q(f)-D\log t.
\]
The supremum is finite by monotonicity and scaling.
\item Move each input along its segment to $O$, retaining a fraction $\rho_i\in(0,1]$ of its distance. With $Q'$ the new energy, $f'_i=\rho_i f_i$ and $a>0$,
\begin{equation}\label{eq:contract}
 Q'(f')-Q'(f'+a\one)\le Q(f)-Q(f+a\one).
\end{equation}
\end{itemize}
The lengths in \cite[Lemma 9.1]{MM} are $L_i=n_i+1$.
Both placements have positive label rate since some input is
away from the output and every contraction fraction is positive.
Fees in \eqref{eq:contract} are indexed by input slots. When two slots coincide one groups their tensor factors but retains the two independent degree parameters and fees.

For the entropy inequality, suppose a nonempty set $V$ of sites can all read the same index $l$ of a block decomposition of a tensor $T$. At each such site the blocks occupy separate direct summands. Other sites may use the same space for every block. Assume each block is admissible, that is, has a unit entry. For any probability vector $\pi$ on those blocks,
\begin{equation}\label{eq:label}
 \mathcal H(T)\ge\delta(V)\Ent(\pi)+\sum_l\pi_l\mathcal H(T_l),
 \qquad \Ent(\pi)=-\sum_l\pi_l\log\pi_l .
\end{equation}
This is the form of \cite[Corollary 4.1, equation (4.2)]{ATG}
proved in Appendix~\ref{sec:reduction} using integer labels. Multiple input indices at one site may be treated separately in the construction, then grouped. A tensor factor common to all blocks at that site preserves the direct-sum decomposition.

\subsection{Energies on cones}
A \emph{homogeneous cone} here is a closed convex isometric copy of a complete CAT(0) metric cone in a spectral space, on which $\delta$ scales linearly under simultaneous dilations about the vertex. Only the shared prices have to be homogeneous. Use the vertex as output and put the inputs at radii $r_i>0$ on fixed unit directions. Write $F(r)$ for the label price including the vertex.

\begin{lemma}\label{lem:integral}
On such a list
\begin{equation}\label{eq:radial}
 Q(f)-Q(\one)=\int_0^\infty
 \left[F\left(\left(\frac{r_i}{f_i+s}\right)_i\right)
                   -\frac{D}{1+s}\right]\dd s .
\end{equation}
In particular $Q$ is submodular in the fees, meaning
$Q(f)+Q(g)\ge Q(f\wedge g)+Q(f\vee g)$.
\end{lemma}
\begin{proof}
Compare the original list at fees $f$ with inputs at radii $tr_i/f_i$ and fees $t\one$. For $t<\min f_i$ this is a contraction. For $t>\max f_i$ the original is a contraction of this list. By \eqref{eq:contract} the difference $Q(f)-Q(f+a\one)$ is bounded below and above, respectively, by
\[
                 tF(r/f)\log(1+a/t).
\]
Divide by $a$ and take $a\downarrow0$. This gives the right derivative in the common fee direction. The finite convex energy is locally absolutely continuous along this line. Integrate and use
$Q(f+s\one)-Q((1+s)\one)\to0$ by scaling and continuity. The tail after subtraction is $O_f((1+s)^{-2})$ by transport. For submodularity, add all shorter points on each ray for free. The two lists now have at least the shorter list in common and their union has the price of the longer list. Apply intersecting submodularity at each $s$ and integrate.
\end{proof}

\subsection{A common interval index}

\begin{lemma}\label{lem:positive}
Fix the positive widths $u_J$ for any list of complementary
inputs. Assume that the remaining list $K$ contains an
input at positive distance from the output. Let $D_K>0$
be the shared price of $K$ and the output alone. Then
$\exp(P(u_K,u_J)/D_K)$ is concave along every segment in
the positive orthant whose endpoints are coordinatewise ordered.
\end{lemma}
\begin{proof}
Take $0<a_i<u_i$ on $K$ and tensor the original multiplication with a second multiplication on $K$ and $O$ alone. The degrees of the two multiplications are $n_i=Nu_i+O(1)$ and $m_i=Na_i+O(1)$, respectively. Denote the second profile by $P_K$. All weight selections below use the coefficient argument of
Appendix~\ref{sec:foundations}. We give an integral basis for the product of the two input spaces. Use ordinary variables $X,Y$, with $m_i=0$ for $i\in J$. For degrees bounded separately by $n,m$, fix a total degree $t$ and put $K_t=\min(n,t)$. Use the basis
\[
 B_{j,t}^{n,m}=X^{K_t-j}Y^{t-K_t}(Y-X)^j,\qquad
 0\le j\le K_t-\max(0,t-m).
\]
Indeed the lowest exponent of $X$ is $K_t-j$ with coefficient one. These exponents run through all allowed values without repetition, so the change of basis is unitriangular up to ordering.

Use this basis also at the output. Write $n=\sum_i n_i$, $m=\sum_i m_i$, $t=\sum_i t_i$, $k=\sum_i j_i$ and $\Delta=\min(n,t)-\sum_i\min(n_i,t_i)\ge0$. Then
\begin{equation}\label{eq:binary-basis}
 \prod_i B_{j_i,t_i}^{n_i,m_i}
   =\sum_{l=0}^{\Delta}\binom{\Delta}{l} B_{k+l,t}^{n,m}.
\end{equation}
This expands $Y^\Delta=(X+(Y-X))^\Delta$. All terms are legal since the lowest exponent of $X$ on the left is at least $\max(0,t-m)$. Assign weights $-j_i$ at inputs and the label at the output. The weight-zero map keeps just the term at $k$, with coefficient one in every characteristic. At label $j_i$, the index $t_i-j_i$ runs from zero to $n_i+m_i-2j_i$, and the output index $t-k$ is their sum. Thus each tuple of labels gives ordinary multiplication of these reduced degrees. Different tuples can still share an output.

Fix $0=\xi_0<\xi_1<\cdots<\xi_b=1$ and take integer endpoints $A_{il}=\xi_l m_i+O(1)$ with the first and last endpoints exact. Put piecewise linear convex weights on the input labels, with slope $l$ on segment $l$ of every input in $K$. At label $k$ subtract the least sum of weights for that total label, computed before deleting all segment endpoints in $K$. The surviving interior indices have a common segment $l$. Indeed, two distinct slopes permit transferring one unit to decrease the sum. Conversely a common supporting slope gives equality. The output sees $l$ since
\[
             \sum_{i\in K} A_{i,l-1}<k<\sum_{i\in K} A_{il}.
\]
This argument includes $|K|=1$.

For large $N$ each $n_i$ on $K$ exceeds $m_i$, and every segment has interior labels. For an interior label $j_i$ in segment $l$ keep the low powers
\[
          0\le t_i-j_i\le n_i+m_i-2A_{il}.
\]
This is a legal restriction since $j_i<A_{il}$. At every surviving output label $k$ the reduced exponent $t-k$ ranges from zero to the sum of these fixed bounds and the degrees for $J$. Indeed the full allowed upper limit $n+m-2k$ is at least this sum. Thus each segment retains a tensor product. One multiplication acts on the consecutive labels within the segment and the other has fixed reduced degrees, with the original inputs in $J$ unchanged. The first has limiting width $(\xi_l-\xi_{l-1})a$. All segment labels are readable at precisely the sites needed for \eqref{eq:label} with coefficient $D_K$.

Take $N\to\infty$ with the partition fixed. The two leading logarithmic terms cancel, and
$P_K((\xi_l-\xi_{l-1})a)-P_K(a)=D_K\log(\xi_l-\xi_{l-1})$.
Consequently
\[
 P(u)\ge\sum_l\pi_l P(u_K+(1-2\xi_l)a,u_J)
             +D_K\sum_l\pi_l\log\frac{\xi_l-\xi_{l-1}}{\pi_l}.
\]
Optimize $\pi$, exponentiate and let the mesh go to zero. Writing $Z(x)=\exp(P(x,u_J)/D_K)$ gives
\[
 Z(u_K)\ge\int_0^1 Z(u_K+(1-2t)a)\dd t .
\]
This holds at every center for all sufficiently short symmetric intervals. Convolve on an interior subinterval of a line in this direction. Taylor expansion gives nonpositive second derivative for the convolution. Pass to the limit and allow zero components by continuity.
\end{proof}

\section{Two inputs on one ray}\label{sec:increment}

\begin{lemma}\label{lem:onefee}
In a homogeneous cone with output at its vertex and all input radii positive, distinguish one new input from the old ones. Let $D_0$ be the old label price including the output, $D=D_0+e$ the full price, and $e>0$. For fixed positive old fees $c$ the function
\[
                      h\longmapsto\exp(-Q(c,h)/e)
\]
is convex on $h>0$.
\end{lemma}

\begin{proof}
If there are no old inputs, use scaling. Otherwise write
$G(u)=\exp(P(u,1)/D_0)$, which is concave on ordered
segments by Lemma~\ref{lem:positive}. Write the old widths
as $x=zu$ and the new one as $z$. Optimize over $z>0$
using $P(zu,z)=P(u,1)+D\log z$. The maximum occurs at
$z=D/(h+c\cdot u)$, so
\[
 \exp(-Q(c,h)/e)=\inf_{u>0}
       \left(\frac{h+c\cdot u}{D}\right)^{D/e}
                       G(u)^{-D_0/e}.
\]
The objective is the perspective $b(a/b)^{D/e}$ with
$a=(h+c\cdot u)/D$ and $b=G(u)$. It is convex in $(a,b)$
and decreasing in $b$ since $D/e=1+D_0/e$. Thus we may
interpolate two tests provided their $u$ vectors are ordered.

Fix $0<h_1<h_2$. By continuity we may take $c$ where
both finite convex functions $Q(\cdot,h_j)$ are differentiable,
a set of full measure. For $j=1,2$ take positive pairs
$(x_j,z_j)$ within $\epsilon$ of the supremum defining
$Q(c,h_j)$. As $\epsilon\downarrow0$,
\[
 x_j\longrightarrow-\nabla_c Q(c,h_j),
 \qquad (h_2-h_1)(z_2-z_1)\le2\epsilon .
\]
For the first assertion test the same pair at $c\pm t e_i$.
Suppressing the fixed last fee, this gives
\[
 \frac{Q(c)-Q(c+te_i)-\epsilon}t\le x_{j,i}\le
 \frac{Q(c-te_i)-Q(c)+\epsilon}t.
\]
Let $\epsilon$ tend to zero and then $t$ to zero.
For the second test each pair at the other fee and add.
Submodularity of $Q$ gives
$-\nabla_c Q(c,h_1)\le-\nabla_c Q(c,h_2)$ by forward
differences. Replace $x_2$ by $x_1\vee x_2$ and $z_1$
by $\max(z_1,z_2)$. The fees increase by $o(1)$ while
$P$ cannot decrease. Optimizing the scale at each
corrected ratio $u_j=x_j/z_j$ can only improve the value,
already within $o(1)$ of the supremum. Thus the ratios
approach the respective infima in value. Now $u_1\le u_2$. Interpolate and pass
to the limit. No lower bound on the $z_j$ was used.
\end{proof}

For positive inverse radii $(f,y)$ let $H(f,y)$ be the price of the vertex, the old points at inverse radii $f$, and one new point at inverse radius $y$. Denote the price without the new point by $H_0(f)$. Allow repeated directions throughout. Put
\[
           I=H-H_0,\qquad w(f,y)=-\partial_y^+ H(f,y).
\]
The right derivative exists since the price is convex and nondecreasing in each radius. We use $1/0=+\infty$.

\begin{theorem}\label{th:increment}
On a homogeneous cone both $w^{-1/2}$ and $I^{-1}$ are jointly convex in all inverse radii,
with values in $(0,+\infty]$. Neither increment need be strictly positive.
\end{theorem}

\begin{proof}
The function $w$ is homogeneous of degree $-2$ and $0\le w(f,y)\le y^{-2}$ by transport. It is lower semicontinuous as the supremum of continuous negative forward difference quotients. At fixed $f$ it is right continuous and nonincreasing in $y$.

Fix $x=(f,y)$ and $b=(g,d)$ with $w(b)>0$. Put the ordinary old inputs at radii $1/g_i$. On the new ray put an extra old input at radius $1/(d+\eps)$ and the new input at radius $1/d$. The increase in the physical label price is
\[
 e_\eps=H(g,d)-H(g,d+\eps),\qquad e_\eps/\eps\longrightarrow w(b).
\]
The two inputs have independent fees. Give the ordinary inputs fees $f_i/g_i$, the nearer copy fee $y/(d+\eps)$, and the farther copy fee $(y+\eps t)/d$ for $t\ge0$. Write $q_\eps(t)$ for the energy. After adding the common fee $s$, the two effective inverse radii in \eqref{eq:radial} are
\[
                       y+sd+\eps s,\qquad y+sd+\eps t.
\]
At fixed $\eps$ the physical placement and $e_\eps$ do
not depend on $t$. The multiplication retains both labelled
inputs. Only in the shared price inside \eqref{eq:radial}
does the smaller effective inverse radius suffice. Consequently
\[
 q_\eps(t)-q_\eps(0)=\int_0^\infty
 \big[H(f+sg,y+sd+\eps\min(s,t))-H(x+sb)\big]\dd s .
\]
Divided by $\eps$, the integrand is bounded in absolute value by $t/(y+sd)^2$. Since $w(b)>0$, we have $e_\eps>0$ for all sufficiently small $\eps>0$. By Lemma~\ref{lem:onefee} and dominated convergence we obtain
the convex function
\[
 \exp\left(\frac1{w(b)}\int_0^\infty \min(s,t)\,w(x+sb)\dd s\right).
\]
Put $A(t)=\int_t^\infty w(x+sb)\dd s$. The exponent equals $\int_0^t A(v)\dd v/w(b)$. Since $A$ is continuous, the exponential is differentiable
from the right at zero and differentiable on the interior.
Comparing derivatives at $0$ and $t$ gives
\[
 A(0)-A(t)\le A(t)\left[\exp\left(\frac1{w(b)}\int_0^t A(v)\dd v\right)-1\right].
\]
Divide by $t$ and let $t\downarrow0$. Lower semicontinuity yields $w(x)w(b)\le A(0)^2$. Substituting $u=s/(1+s)$ and using homogeneity gives
\begin{equation}\label{eq:mean}
             \int_0^1 w((1-u)x+ub)\dd u\ge\sqrt{w(x)w(b)} .
\end{equation}
This is automatic if one end value vanishes.

On a segment with positive end values write $k(u)=w((1-u)x+ub)$ and let $\ell$ interpolate the two end values of $k^{-1/2}$ linearly. The function $\ell^{-2}$ has mean equal to the geometric mean of its end values on every subinterval. No open interval can have $k<\ell^{-2}$ throughout. Otherwise extend it up to the nearest points of $\{k\ge\ell^{-2}\}$ on both sides, allowing limits of such points. Apply \eqref{eq:mean} on intervals with endpoints in that set approaching the two limits. Local boundedness gives a mean at least that of $\ell^{-2}$ on the intervening interval, a contradiction.

Thus $k\ge\ell^{-2}$ on a dense set. Lower semicontinuity
alone does not extend this lower bound to every point.
To obtain the pointwise bound
write $p_u=(1-u)x+ub$ and let $v$ be the last coordinate
vector. Apply the dense-set conclusion to $p_u+\tau v$
for small $\tau>0$, writing $\ell_\tau$ for the corresponding
interpolant. The endpoints retain positive values by right
continuity. Convexity in the last coordinate gives
\[
 w(p_u+\tau v)\le
       \frac{H(p_u)-H(p_u+\tau v)}{\tau}.
\]
The right side is continuous in $u$ and dominates
$\ell_\tau^{-2}$ on a dense set, hence everywhere. Letting
$\tau\downarrow0$ proves $k\ge\ell^{-2}$ everywhere.

Finally $I(f,y)=\int_0^\infty w(f,y+t)\dd t$ by local absolute continuity and transport. Here is the one-dimensional integration argument. Let $A_0,A_1>0$ be the two endpoint integrals, $w_0,w_1$ their integrands and $T_0,T_1$ the quantile functions of the probability densities $w_j/A_j$. They are locally absolutely continuous on $(0,1)$ since the densities are nonincreasing and positive up to the end of their supports. For $0<\theta<1$ let $T=(1-\theta)T_0+\theta T_1$. At almost every quantile,
\[
 w_\theta(T)T'\ge
 \frac{(1-\theta)A_0/w_0(T_0)+\theta A_1/w_1(T_1)}
 {((1-\theta)/\sqrt{w_0(T_0)}+\theta/\sqrt{w_1(T_1)})^2}
 \ge \frac1{(1-\theta)/A_0+\theta/A_1}.
\]
The first inequality applies the just-proved convexity with the shifted coordinates, the second is Cauchy--Schwarz. Integrate first over $[\tau,1-\tau]$, where the quantile functions are Lipschitz. The image of this interval under $T$ lies in the nonnegative half-line. Let $\tau\downarrow0$ to obtain the second assertion. Endpoints of zero mass require no comparison.
\end{proof}

\section{Separating the two ends of a line}\label{sec:axis}

Work first in a convex isometric copy of $\R\times Y$, where $Y$ is any complete CAT(0) space. For a nonempty finite list $S=((x_i,Y_i))_i$ write $S+[a,b]$ for both endpoints of each translated horizontal interval. One may freely add the intervening segments. Common translation preserves $\delta$ by convexity on the whole line and the uniform tree bound obtained by connecting the points to one member.

\begin{lemma}\label{lem:ends}
For $o\in Y$ put
\[
 R(S)=\lim_{T\to\infty}\big[\delta(S,(-T,o))-T\big],\qquad
 L(S)=\lim_{T\to\infty}\big[\delta(S,(T,o))-T\big].
\]
These limits are independent of $o$ and $\delta(S)=R(S)+L(S)$.
The two-point formulas, with $d_{ij}$ the product distance, are
\[
 R(i,j)=\tfrac12(x_i+x_j+d_{ij}),\qquad
 L(i,j)=\tfrac12(-x_i-x_j+d_{ij}).
\]
\end{lemma}

\begin{proof}
The function $F(t)=\delta(S+[0,t])$ is convex. Overlapping this interval with $[h,t+h]$ for $0\le h\le t$ gives
$2F(t)\ge F(t-h)+F(t+h)$ by submodularity. Hence $F$ is affine. It lies between $t$ and $t+2\delta(S)$, by first joining two copies of one site and then adding the two lists. Thus $F(t)=\delta(S)+t$.

Write $F(l,r)$ for the price of all endpoints of intervals $[l_i,r_i]$ at $Y_i$. The identity just proved, applied to the endpoint list, gives
\[
 F(l-h,r+h)-F(l-h,r)=h=F(l,r+h)-F(l,r).
\]
The cost of extending the right endpoints cannot increase upon extending the left ones by any amounts between 0 and $h$. It therefore stays constant. For any $0\le q\le h\one$, split the uniform right extension into $q$ and $h\one-q$. The sum of the two changes of cost under left extension is zero, and neither change can be positive. Each is therefore zero. Taking $h$ large, and comparing with coordinatewise minima of left endpoints and maxima of right endpoints, gives
\[
 F(l,r)+F(l',r')=F(l',r)+F(l,r')
\]
whenever the four lists are legal.

Both limits exist by transport and the two-point lower bound. To change the left anchor, move $(-T,o)$ to $(-2T,o')$. The cost after subtracting the extra $T$ is at most $\sqrt{T^2+d(o,o')^2}-T=o(1)$. Interchange the anchors. The same proof works at the other end. Taking $o=Y_i$ now gives the two-point formulas by the flat triangle law.

Apply the rectangle identity to the interval at the first site only, initially a singleton, extending its two ends to $-T,T$. This gives
\[
 \delta(S)=\delta(S,(-T,Y_1))+\delta(S,(T,Y_1))
                   -\delta(S,(-T,Y_1),(T,Y_1)).
\]
The last term is $2T+O(1/T)$, by adding each site to the two anchors and using the flat strip $\R\times[Y_1,Y_i]$ and submodularity. This proves the assertion.
\end{proof}

The functional $R$ is convex along simultaneous geodesics, monotone under inclusion, and submodular on intersecting lists. It takes the value $x$ on a singleton $(x,Y)$ and increases by $a$ under common translation by $a$. For a list of at least two sites, sending one horizontal coordinate to $-\infty$ deletes that site in the limit, by bounding its increment using a retained point and the two-point formula. Convexity therefore implies monotonicity in each horizontal coordinate. In particular a point below another at the same $Y$ is free for $R$. Reversing the coordinate gives the statements for $L$. We make no identification of the two functionals by reflection.

\subsection{A function of thresholds}
Assume now that $Y$ is a metric cone and that we have a homogeneous cone about $(0,0)$. This gives homogeneity about every point of the axis by translation. Fix unit directions $e_i$ of $Y$ and write $Y_i=r_i e_i$, $r_i>0$. There is a function $P$ with values in $[0,1]$ such that
\begin{equation}\label{eq:slope}
 \partial_t^+ R(S,(t,0))=P\left(((t-x_i)/r_i)_i\right).
\end{equation}
Here and below $P$ denotes a threshold function, distinct from the multiplication profile of Section~\ref{sec:profile}.

To see this, translate the test site to zero. Shortening the other vectors towards it can only increase the cost of subsequently adding a point $(h,0)$, $h>0$, by submodularity. The original test site is free once the new one is added. Simultaneous proportional shortening does not change the derivative by homogeneity. Sandwich any individual shortenings between simultaneous ones to get \eqref{eq:slope}. Monotonicity and translation covariance give the bounds on $P$. Increasing a threshold makes the corresponding point lower and can only increase $P$. With repeated directions the smaller threshold prevails. The function is right continuous under simultaneous positive translation of thresholds by using $r_i=1$ in \eqref{eq:slope}.

Write $P(S)$ also for a list of constraints $(e_i,u_i)$ when no confusion can arise. An empty list gives 1. A constraint $(V,h)$ with $V\ne0$ denotes $(V/|V|,h/|V|)$. Two constraints imply any nonnegative linear combination formed in their common flat sector. Indeed the sites $(-h,V)$ can be scaled independently, so that the new site is in their convex hull. The test site can always be retained in computing the derivative. A zero vector with a negative threshold makes the value zero, and one with a nonnegative threshold is redundant.

The two-point formula gives $R(S,(t,0))-t\to0$ as $t\to+\infty$ and $R(S,(t,0))\to R(S)$ at the other end. Integrating with $u_i(t)=(t-x_i)/r_i$ gives, for any $a$,
\begin{equation}\label{eq:R}
 R(S)=a+\int_a^\infty(1-P(u(t)))\dd t-\int_{-\infty}^a P(u(t))\dd t .
\end{equation}
On any flat sector containing the directions, or a product of such a sector with a Euclidean factor, the patch law gives
\begin{equation}\label{eq:gauss}
 P(u)=\Prob\big((G/\chi_2)\cdot e_i\le u_i\ \text{for all }i\big).
\end{equation}
Here $G$ is a standard normal vector and $\chi_k$ denotes the norm of an independent standard normal vector in $\R^k$. Indeed on inserting a far left anchor in the Gaussian width, only the positive horizontal normal $G_0$ contributes to the derivative, with weight $\sqrt{2\pi}G_0$. This changes its distribution on the positive half-line to $\chi_2$. Equivalently one can first take the limit of the width by dominated convergence, subtracting the negative-horizontal contribution of the anchor. For one direction the answer is
\[
                        p(u)=\tfrac12(1+u/\sqrt{1+u^2}).
\]

\subsection{Short points and differences}
\begin{lemma}\label{lem:short}
Increasing one threshold from $a$ to $b>a$ increases $P$ by at most $p(b)-p(a)$. This increase cannot grow on adding any constraints. In particular $P$ is continuous. The inverse square root of the increase is jointly convex in $a,b$ and all other thresholds. The conclusion includes $b=+\infty$, meaning removal of the constraint.
\end{lemma}
\begin{proof}
Fix a compact segment of parameters $(u,a,b)$ with $a<b$,
where $u$ gives the other thresholds. Keep $O=(0,0)$ and
$A=(-T,0)$ for one fixed $T$ so large that the denominators
below stay positive on a neighborhood of the segment.
Represent a constraint $(e,t)$ by
\[
 Q(r,t,e)=\frac{r}{1+rt/T}(-t,e).
\]
From $A$ this lies on the fixed ray through $(0,re)$,
with inverse radius $(1+rt/T)/\sqrt{T^2+r^2}$, affine in $t$.
Use $r=1$ for the other constraints and for $(e_i,b)$.
Let $D_\eps$ be the increase in $\delta$ on adding the
short point $Q(\eps,a,e_i)$, divided by $\eps$.

We claim that
\[
 D_\eps\ \longrightarrow\
 D=\int_a^b [P(u,b)-P(u,t)]\dd t.
\]
Indeed the contribution of $L$ before division is at most
$L(A,Q)-L(A)$ by submodularity. For $Q=(x,Y)$ the latter is
$(\sqrt{(T+x)^2+|Y|^2}-(T+x))/2=O(\eps^2/T)$.
For $R$ the anchor $A$ is free in the presence of $O$.
In \eqref{eq:R} only nonnegative layers contribute.
Use layers $\eps s/(1+\eps a/T)$ for $s\ge0$. This keeps
the short threshold exactly at $a+s$, even when $a<0$.
Each ordinary threshold $t$ becomes
\[
 t+\frac{\eps s(1+t/T)}{1+\eps a/T}.
\]
The smaller threshold on $e_i$ prevails. For small $\eps$
the short constraint is redundant for $s>2(b-a)$.
All coordinates approach their limits from above or stay
fixed. Monotonicity and right continuity under a common
positive shift thus give the limiting integrand
$P(u,b)-P(u,\min\{b,a+s\})$. After division by $\eps$ the
Jacobian tends to one, so bounded convergence proves the claim.

For $a<a'<b$, the short point at $a'$ lies between $A$
and the one at $a$. Hence $D_\eps(a)-D_\eps(a')$ cannot
increase on adding old constraints, by submodularity.
Pass to the limit and take the negative right derivative in
$a$. By right continuity this gives the same comparison for
$P(u,b)-P(u,a)$. Keeping just the repeated direction bounds
the increase by $p(b)-p(a)$, proving continuity.

Finally $D_\eps$ is convex in $a$ by convexity and monotonicity
in the radius. With $A$ as vertex, Theorem~\ref{th:increment}
gives joint convexity of $(-\partial_a^+D_\eps)^{-1/2}$,
since the negative derivative is $w/(T\sqrt{T^2+\eps^2})$ at the
affine inverse radii above. The cone is homogeneous about $A$
by translation. Since $D$ is now differentiable in $a$, the
secant bounds give $-\partial_a^+D_\eps\to P(u,b)-P(u,a)$.
Pass to the limit on segments with positive endpoint
increments to obtain the assertion.

Finally send $b$ to infinity. The site $(-b,e_i)$ disappears from $R$ in the limit. The convex functions of the test coordinate converge to one with a continuous derivative by the part already proved for the shorter list. Their right derivatives therefore converge. This proves the deletion assertion.
\end{proof}

\section{Cutting a cone and conditioning on a box}\label{sec:cut}

We use the short-point inequalities and the flat formula on products of Euclidean factors with a sector. We do not assume that the values of $P$ for all lists arise from one random field.

\subsection{A cut along one direction}
In $\R\times Y$ fix a unit vector $w$ of the cone $Y$. Pass to the tangent cone at $W=(0,w)$ with its limiting prices as described above. The transverse cone now has the form $\R\times Y'$, with the new real coordinate in the radial direction $v$ at $w$. Write
\[
 c_i=\ip{e_i}{w},\qquad b_i=\sqrt{1-c_i^2},\qquad
 E_i=(c_i,b_i e'_i).
\]
Here $E_i$ is the velocity at $w$ of $w+\eps e_i$, taken within the flat sector of $w,e_i$. When $b_i=0$ we omit $e'_i$. Write $P'$ for the threshold function of the new price, keeping the original line as the first factor.

\begin{lemma}\label{lem:cut}
For $S=((e_i,u_i))_i$ and any $a<b$,
\[
 P(S,(w,b))-P(S,(w,a))
 \le P'\big(((E_i,u_i))_i,(v,b),(-v,-a)\big).
\]
Any existing Euclidean factors perpendicular to $w$ and the constraints on them can be retained throughout.
\end{lemma}
\begin{proof}
In addition to $W$ use the sites
\[
 (-\eps b,(1+\eps)w),\quad
 (\eps a,(1-\eps)w),\quad
 (-\eps u_i,w+\eps e_i)\quad(\text{all }i),
 \qquad 0<\eps<1/2.
\]
Increase the horizontal coordinate of $W$ from zero to $h>0$. The change in $R$ is the integral of a nonnegative drop in $P$ by \eqref{eq:R}. At layer $s\in[a,b]$ the threshold for $w$ changes from $s$ to $s-h$. The two neighbors impose thresholds
\[
 (s+\eps b)/(1+\eps),\qquad (s-\eps a)/(1-\eps),
\]
exceeding $s$ by $\eps(b-s)/(1+\eps)$ and
$\eps(s-a)/(1-\eps)$ respectively, both nonnegative.
By Lemma~\ref{lem:short}, adding $S$ can only decrease the drop. After this addition all constraints $(w+\eps e_i,s+\eps u_i)$ are redundant at both thresholds by the linear combination rule. Thus the increase in $R$ is at least
\[
 \int_a^b\big[P(S,(w,s))-P(S,(w,s-h))\big]\dd s.
\]
Fix $x>0$ and set $h=\eps x$. After division by $h$ the
integral is the difference of the averages over $[b-h,b]$
and $[a-h,a]$ of $P(S,(w,s))$. It tends to the left side of
the lemma by continuity.

To pass $R$ to the tangent, let $S_\eps$ be any finite list
of geodesic germs from $W$ evaluated at time $\eps$.
For $T>0$ put
\[
 B(\eps,T)=\eps^{-1}\delta(S_\eps,(-T\eps,w))-T .
\]
The parameters range over a product
$(0,\eps_0)\times(0,\infty)$ since the anchor follows the
germ of velocity $(-T,0)$ on a complete line.
The function $B$ is nondecreasing in $\eps$ by simultaneous convexity
and vanishing at the common starting point. It is nonincreasing
in $T$ by transport. The two limits are therefore infima
and commute, giving
\[
 \lim_{\eps\downarrow0}\eps^{-1}R(S_\eps)
 =\inf_\eps\inf_T B(\eps,T)
 =\inf_T\inf_\eps B(\eps,T)=R'(\dot S),
\]
where $R'$ uses the tangent prices and $\dot S$ is the
velocity list. For fixed $x$ the lists before and after
the move above are both of this form, the moved point
having velocity $(x,0)$. Take the limits separately before
subtracting. Thus the change in $R$
divided by $\eps x$ tends to the secant slope from zero
to $x$ for the tangent functional. Now let $x\downarrow0$
and apply \eqref{eq:slope}, since the other points have
become $(-b,v),(a,-v)$ and $(-u_i,E_i)$.
\end{proof}

\subsection{Normalized box limits}
Write the transverse cone as $\R^m\times Y$, with $d=m+2$. Put two constraints on each extra axis to require membership in a bounded rectangular box $B=\prod_j[l_j,h_j]$ of positive volume. We denote the resulting value by $P(B,S)$. By \eqref{eq:gauss},
\[
 P(B)=\mu_m(B),\qquad \mu_m=\mathcal L(G_m/\chi_2).
\]
For an independent standard normal vector $G$ of the dimension needed, set
\[
 T_d=\sqrt d\,G/\chi_d,\qquad F_d(t)=\Prob((T_d)_1\le t),
 \qquad L_d(z)=\sqrt{(1+|z|^2)/d}.
\]
Conditioning on $G_m/\chi_2=z$ gives $G/\chi_2$ the law of $L_d(z)T_d$. Indeed, the density of $\chi_2$ at $r$ acquires a factor proportional to $r^m\exp(-r^2|z|^2/2)$. We also use $d=\infty$ for the standard normal limit of $T_d$.

Fix the cone, $z\in\R^m$ and a finite list of unit directions $e_i$ in $Y$. Take boxes converging to $z$ with diameters tending to zero. Consider any locally uniform subsequential limit $H$ of
\[
 H_B(u)=\frac{P(B,((e_i,L_d(z)u_i))_i)}{\mu_m(B)}.
\]
Include all sublists in the same limit, writing $H_{-i}$ for omission of $i$. When $m=0$, take $H(u)=P(u/\sqrt2)$. Write
\[
 G_d(n,u)=\Prob(T_d\cdot n_i\le u_i\text{ for all }i)
\]
for Euclidean unit vectors $n_i$. We record the properties needed below.
\begin{enumerate}
\item Such limits exist. Each coordinate increase from $a$ to $b$ raises $H$ by at most $F_d(b)-F_d(a)$, and removing other constraints can only increase the gain. Indeed, by Lemma~\ref{lem:short} one can keep just the box and the single direction for an upper bound. The resulting normalized difference is an average of one-dimensional differences under the conditional law above. This gives local equicontinuity and the claim. Deleting a constraint costs at most $1-F_d(u_i)$. All directions within one flat sector give exactly $G_d$ by the same computation. In particular this holds for every pair, using its actual angle.
\item $(H_{-i}-H)^{-1/2}$ is convex with value $+\infty$ at zero difference. This follows from Lemma~\ref{lem:short} before taking limits, testing segments with positive differences at both endpoints. Consequently $H_{-i}-H$ is quasiconcave, meaning that each upper level set is convex.
\item Say that $\lambda\ge0$, $\|\lambda\|_2=1$, balances the directions if
\begin{equation}\label{eq:balance}
                 \sum_i\lambda_i\ip{e_i}{V}\le0
                  \qquad(V\in Y).
\end{equation}
Then $H(u)=0$ for $\lambda\cdot u\le0$. For a strict inequality the points $(-L_d(z)u_i,e_i)$ have squared-distance barycenter at a positive horizontal coordinate and transverse coordinate zero, with weights proportional to $\lambda_i$. This follows by expanding squared distances. The barycenter belongs to the closed convex hull by projection. It makes the test point and small increases of its coordinate free for $R$, even in the presence of the box. Apply continuity for equality.
\end{enumerate}

For three positive balancing weights, each is at most the sum of the others by testing \eqref{eq:balance} at $e_i$. Choose planar unit vectors $n_i$ with $\sum_i\lambda_i n_i=0$. Their Gram matrix is unique. Write $G_d(\lambda,u)$ for their probability and $\beta_{ij}$ for their angles. The actual angles $\gamma_{ij}$ satisfy $\gamma_{ij}\ge\beta_{ij}$. Indeed, testing \eqref{eq:balance} on $V=\lambda_i e_i+\lambda_j e_j$ in their sector gives $|V|\le\lambda_k$ unless $V=0$, when the inequality is automatic.

\subsection{Finite boxes and Gaussian coordinates}

We first establish additivity in the existing Euclidean
coordinates. This property does not require the remaining
directions to lie in a common flat.

\begin{lemma}\label{lem:condition}
For any fixed list $S$, the function $B\mapsto P(B,S)$
is additive under finite rectangular subdivisions.
\end{lemma}
\begin{proof}
Let $v$ be an existing Euclidean coordinate direction.
The tangent construction at $(0,v)$ preserves all shared prices under its natural identification with the original
product. Indeed, translation along this coordinate preserves
the price by convexity and the uniform tree bound.
After translation, homogeneity gives precisely the original
shared price at every scale. The velocities of the other directions
are their original vectors in this identification.

Consequently Lemma~\ref{lem:cut} gives
\[
 P(S,(v,b))-P(S,(v,a))
 \le P(S,(v,b),(-v,-a)).
\]
For the reverse inequality append $(-v,-a)$ to both
terms of the difference and apply Lemma~\ref{lem:short}.
The term at $a$ then vanishes by the two-direction formula
and monotonicity. We have proved equality. Retain a lower constraint $(-v,-l)$ with $l<a$ in the
background list. The identity gives
\[
 P(S,l\le v\le b)=P(S,l\le v\le a)+P(S,a\le v\le b),
\]
since $v\ge l$ is redundant on the last interval.
This proves additivity on splitting any one interval. Iteration proves
the assertion.
\end{proof}

We use physical thresholds $h_i$ for finite boxes.
Let $\rho$ have law $\chi_2$, and let $Z$ and $G$ be
independent standard normal vectors, also independent of
$\rho$, with $Z$ of dimension $m$. Write
\[
 {\cal B}=\{Z/\rho\in B\},\qquad
 \mu_m(B)=\Prob({\cal B}).
\]
For Euclidean unit vectors $n_i$ set
\[
 {\cal G}(B,n,h)=
 \Prob({\cal B},\ G\cdot n_i\le \rho h_i\ \text{for all }i).
\]
For balanced planar reference vectors we write
${\cal G}(B,\lambda,h)$. Also put
\[
 {\cal V}(B,h)=\E[\one_{\cal B}\exp(-\rho^2h^2/2)],
 \qquad V_d(t)=(1+t^2/d)^{-d/2},
 \qquad V_\infty(t)=e^{-t^2/2}.
\]
The conditional law of $\rho$ given $Z/\rho=z$ is that
of $\chi_d/\sqrt{1+|z|^2}$. Hence
\begin{align}
 {\cal G}(B,n,h)
 &=\int_B G_d(n,h/L_d(z))\dd\mu_m(z),
 \label{eq:finiteG}\\
 {\cal V}(B,h)
 &=\int_B V_d(h/L_d(z))\dd\mu_m(z).
 \label{eq:finiteV}
\end{align}
For $m=0$ the box has mass one and these formulas use
$L_2(0)=1/\sqrt2$.

On adjoining a new independent standard normal coordinate
$X$, the mass of a new box is exactly
\begin{equation}\label{eq:next}
 \mu_{m+1}(B\times[a,b])
 =\int_B\left[
 F_d\left(\frac b{L_d(z)}\right)
 -F_d\left(\frac a{L_d(z)}\right)
 \right]\dd\mu_m(z).
\end{equation}
In particular the masses of the new boxes over a partition
of the whole real line sum to $\mu_m(B)$. All these
identities concern the Euclidean comparison measure.

\begin{lemma}\label{lem:loss}
If $b>0$ and $c^2+b^2=1$, then
\[
 \E\left[\one_{\cal B}
 \exp\left(-\frac{(\rho h-cX)^2}{2b^2}\right)\right]
 =b\,{\cal V}(B,h).
\]
\end{lemma}
\begin{proof}
Condition on $\rho,Z$ and complete the square in the
standard normal integral over $X$.
\end{proof}

\section{Free variation of the comparison triangle}\label{sec:variation}

\begin{theorem}\label{th:box}
For three unit directions with positive balancing weights and every box limit as in Section~\ref{sec:cut},
\[
                               H(u)\le G_d(\lambda,u).
\]
\end{theorem}

The balancing condition restricts the comparison triangle.
We remove this restriction locally at a maximum using
a Gaussian correction. The proof of
Theorem~\ref{th:box} ends in Section~\ref{sec:curvature}.

\subsection{A maximum over finite boxes}

Suppose some box limit has discrepancy
$H(u)-G_d(\lambda,u)\ge4\delta_0>0$.
For $\eta>0$ put $A_\eta(t)=\max\{1,\sqrt{\eta/t}\}$ for $t>0$.
This factor excludes vanishing weights at fixed $\eta$ and
will be identically one near the final contact points.
Define
\begin{equation}\label{eq:pen}
 \Psi_d(\lambda,u)=\sum_i A_\eta(\lambda_i)V_d(u_i),
 \qquad
 {\cal P}(B,\lambda,h)=
 \sum_i A_\eta(\lambda_i){\cal V}(B,h_i).
\end{equation}
Write $P(B,e,h)$ for the constraints $(e_i,h_i)$
together with $B$. For $\eta>0$ let
\[
 J_\eta=\sup
 \frac{P(B,e,h)-{\cal G}(B,\lambda,h)
                   -\eta{\cal P}(B,\lambda,h)}
      {\mu_m(B)}.
\]
Take the supremum over all finite $m$, homogeneous priced
cones with the indicated factors, finite boxes of positive
mass, triples of unit directions, positive balancing
weights of norm one and physical thresholds.

We claim that equivalently
\begin{equation}\label{eq:limitmax}
 J_\eta=\sup_{H,\lambda,u}
 \big[H(u)-G_d(\lambda,u)-\eta\Psi_d(\lambda,u)\big]
\end{equation}
over the corresponding box limits. The inequality from
finite boxes to each limit follows by taking
$h=L_d(z)u$ on the defining sequence of boxes and using
\eqref{eq:finiteG}--\eqref{eq:finiteV}.

Conversely fix a finite box and all its data, including
the physical thresholds. By Lemma~\ref{lem:condition}
the quotient is a mass-weighted average of the quotients
on any finite subdivision. Successive bisections of all
coordinates therefore give nested boxes of vanishing
diameter whose quotients are at least the original one.
At their common limiting point $z$, extract a locally
uniform box limit and take $u=h/L_d(z)$. The resulting
value on the right of \eqref{eq:limitmax} dominates the
original quotient. The case $m=0$ is immediate.
In particular a maximizing sequence of finite boxes can
be refined to arbitrary precision before passing to box
limits, without any loss in its value.

For sufficiently small fixed $\eta>0$ we have
$J_\eta\ge3\delta_0$. Use a maximizing sequence in
\eqref{eq:limitmax}. All discrepancies at least $\delta_0$
have $|u_i|\le M-1$ for some common $M$. Indeed, a large
negative threshold is excluded by the one-direction
bound. For a large positive threshold omit its constraint.
The remaining pair has probability at most its planar
reference probability, since the actual angle is at least
the reference angle and overlap of two arcs decreases
with their angular separation. The reference cost of
omission is bounded by the single tail. These tails tend
to zero uniformly in $d\ge2$ by the Gaussian ratio
representation and convergence to the normal law.

The coordinate Lipschitz bounds are uniform in $d$.
Vanishing at balance therefore keeps $\lambda\cdot u$
bounded away from zero. Since
\[
                V_d(t)\ge e^{-t^2/2},
\]
the weights along this sequence stay bounded away from
zero for fixed $\eta$.

A collinear reference cannot have positive discrepancy.
Keep the stricter of two coincident constraints and the
opposite one. Their actual angle is necessarily $\pi$.
Along a sequence approaching collinearity, pass to a
subsequence with a fixed stricter index in the limiting pair.
Its actual angle with the opposite constraint tends to $\pi$,
so the two-constraint upper bound converges to the full
collinear reference probability, even as $\eta\downarrow0$. Euclidean probabilities are
continuous also at degenerate angles and $d=\infty$
by the Gaussian representation. Thus for fixed $\eta$
the triangle inequalities on the weights stay uniformly
strict along the sequence.

\subsection{Free variation}

\begin{lemma}\label{lem:free}
For fixed $\eta$ and all sufficiently late members of
this sequence, throughout a neighborhood of uniform
positive radius depending on $\eta$,
\[
 H(\widetilde u)-G_d(\widetilde\lambda,\widetilde u)
       -\eta\Psi_d(\widetilde\lambda,\widetilde u)
 \le J_\eta .
\]
The perturbed positive unit weights need not balance
the actual directions.
\end{lemma}
\begin{proof}
Keep the strict triangle inequalities,
$\widetilde\lambda\cdot\widetilde u>0$ and
$|\widetilde u_i|\le M$. If the perturbed weights
balance, apply \eqref{eq:limitmax}. Otherwise choose a
unit direction $w$ maximizing
\[
 \sigma=\sum_i\widetilde\lambda_i\ip{e_i}{w}>0.
\]
Lemma~\ref{lem:transverse} gives attainment and balance
of the transverse vectors $b_i e'_i$ with weights
$\widetilde\lambda_i$. With $c_i,b_i$ as in Section~\ref{sec:cut},
the original balance gives
\[
 0<\sigma\le\|\widetilde\lambda-\lambda\|_2\,|c|.
\]
The $b_i$ cannot all vanish, since the signed sums of
the perturbed weights stay away from zero while $\sigma$
is small. Set
\[
 \lambda'_i=
 \frac{\widetilde\lambda_i b_i}
      {\|\widetilde\lambda b\|_2}
 \ge\widetilde\lambda_i b_i .
\]
If some $b_i=0$, the other two transverse directions
are opposite with equal normalized weights by balance.
Choose planar unit vectors $n'_i$ balanced by the
positive $\lambda'_i$ and put $n_i=(c_i,b_i n'_i)$,
with zero transverse component when $b_i=0$.

We first carry out the comparison on any finite box
$B$ with physical thresholds $h$. Append the constraint
$(w,t)$ and telescope its increments over a partition
of $[-K,K]$. For each interval $I=[a,b]$,
Lemma~\ref{lem:cut} bounds the increment by the cut
value with box $B\times I$. For $b_i>0$ replace the
mixed constraint by the weaker transverse constraint
with physical threshold
\[
                 h_i^I=\max_{t\in I}
                            \frac{h_i-c_i t}{b_i}.
\]
This follows by combining the mixed constraint with
the appropriate axial constraint. For $b_i=0$ the
condition is $c_i t\le h_i$. Include all such breakpoints
in the partition. Intervals on the forbidden side
contribute zero, since a singleton axial interval has
zero mass.

For each allowed interval the definition of $J_\eta$
gives the upper bound
\[
 {\cal G}(B\times I,\lambda',h^I)
 +\eta{\cal P}(B\times I,\lambda',h^I)
 +J_\eta\mu_{m+1}(B\times I).
\]
With a zero $b_i$ the first term alone suffices by the
flat pair formula, and the penalty uses only positive
weights. We may retain the nonnegative last two terms.
By \eqref{eq:next} the sum of the $J_\eta$ terms is
at most $J_\eta\mu_m(B)$, independently of the mesh.

The two omitted tails are bounded by
$\Prob({\cal B},|X|>K\rho)$ using
Lemma~\ref{lem:short} and the flat formula.
Let the mesh tend to zero and then $K$ to infinity.
For the Euclidean terms, the thresholds converge to
$(h_i-c_iX/\rho)/b_i$ on the event
$X/\rho\in I$ containing the sampled coordinate.
Gaussian boundaries have zero probability. Dominated
convergence gives precisely ${\cal G}(B,n,h)$,
including the scalar conditions. For the correction
terms we can drop the scalar conditions for an upper
bound. At fixed configuration the positive weights
are fixed, so dominated convergence and
Lemma~\ref{lem:loss} give
\begin{align*}
 P(B,e,h)
 &\le {\cal G}(B,n,h)+J_\eta\mu_m(B)
       +\eta\sum_{b_i>0}
                A_\eta(\lambda'_i)b_i{\cal V}(B,h_i)\\
 &\le {\cal G}(B,n,h)+J_\eta\mu_m(B)
       +\eta\sum_i A_\eta(\widetilde\lambda_i)
                         \sqrt{b_i}\,{\cal V}(B,h_i).
\end{align*}

Indeed $b A_\eta(t')\le\sqrt b\,A_\eta(t)$ whenever
$0<b\le1$ and $t'\ge bt$, by checking both entries of the maximum.

Now take the original sequence defining $H$ at $z$,
with $h=L_d(z)\widetilde u$, and divide by $\mu_m(B)$.
By \eqref{eq:finiteG}--\eqref{eq:finiteV} and
$1-\sqrt{b_i}=1-(1-c_i^2)^{1/4}\ge c_i^2/4$,
\[
 H(\widetilde u)\le
 G_d(n,\widetilde u)+J_\eta+
 \eta\Psi_d(\widetilde\lambda,\widetilde u)
                  -\eta\kappa|c|^2,\qquad
 \kappa=\tfrac14e^{-M^2/2}.
\]
The mesh and tail limits were taken for each fixed perturbation.
Only this last loss estimate is needed uniformly in the
dimension and the positive transverse lengths. In particular
we need no uniform positive lower bound for the $b_i$.

Since $\sum_i\widetilde\lambda_i n_i=(\sigma,0,0)$,
\[
 2\widetilde\lambda_i\widetilde\lambda_j n_i\cdot n_j
 =\widetilde\lambda_k^2-\widetilde\lambda_i^2
 -\widetilde\lambda_j^2+\sigma^2
 -2\sigma\widetilde\lambda_k c_k .
\]
Thus the pairwise angles differ from the planar
reference by $O_\eta(\sigma|c|)$, as the latter stay
away from $0,\pi$. Moving arcs on each circle bounds
the changes in pairwise exceedance probabilities by
the same order. Simultaneous exceedance of all three
thresholds is impossible in the planar reference since
$\widetilde\lambda\cdot\widetilde u>0$. Its probability
for $n$ enters inclusion-exclusion with negative sign.
Hence
\[
 G_d(n,\widetilde u)
 \le G_d(\widetilde\lambda,\widetilde u)
                         +C_\eta\sigma|c|.
\]
Choose the neighborhood so that
$C_\eta\|\widetilde\lambda-\lambda\|_2<\eta\kappa$.
The Gaussian correction absorbs the error.
\end{proof}

At fixed $\eta$ extract a subsequence with convergent
parameters and angles, $d$ constant or tending to infinity,
and all $H$ and sublists converging locally uniformly.
The functions $V_d$ and their first two derivatives
converge locally uniformly to those of $V_\infty$ as
$d\to\infty$, directly from their formula.
By Lemma~\ref{lem:free} the limiting objective has a
local maximum of value $J_\eta$. Indeed, if the uniform
radius in the lemma is $r_\eta$, the ball of radius
$r_\eta/2$ about the limiting parameters lies in every
sufficiently late neighborhood. Pass to the limit there
and use the maximizing sequence for equality at the center.
The reference angles
$\beta_{ij}\in(0,\pi)$ may vary freely subject to sum
$2\pi$, with $\lambda_i$ proportional to $\sin\beta_{jk}$.
The actual angles and $H$ stay fixed. Neither a spectral
realization of the limiting function nor a neighborhood
uniform in $\eta$ is needed.

\subsection{The limiting circle}
Let $\eta\downarrow0$ through a convergent subsequence of these local maxima, retaining a discrepancy of at least $2\delta_0$. Write $q_i=1-F_d(u_i)$ and $C_{ij}(\beta,u)$ for the probability of simultaneous strict exceedance for two directions separated by $\beta$. Then
\[
 G_d(\lambda,u)=1-\sum_i q_i+\sum_{i<j} C_{ij}(\beta_{ij},u).
\]
The two-dimensional radial distribution $\nu_d$ has density $t(1+t^2/d)^{-(d+2)/2}$, with limit $t e^{-t^2/2}$. For $0<\beta<\pi$,
\begin{equation}\label{eq:angle}
 \partial_\beta C_{ij}=-\frac{\nu_d((T_{ij},\infty))}{2\pi},
 \qquad T_{ij}^2=\frac{u_i^2+u_j^2-2u_i u_j\cos\beta}{\sin^2\beta}.
\end{equation}
Indeed the two exceedance arcs at radius $t$ have half-angles
$\theta_i(t)=\arccos(\clip(u_i/t,-1,1))$ and $\theta_j(t)$, with the argument clipped to $[-1,1]$. Their overlap length in radians has derivative $-1$ precisely when
\[
 |\theta_i-\theta_j|<\beta<
           \min(\theta_i+\theta_j,2\pi-\theta_i-\theta_j),
\]
equivalently $t>T_{ij}$, and zero on the other open intervals. Integrate using the Lipschitz bound. The tail in \eqref{eq:angle} is $(1+T_{ij}^2/d)^{-d/2}$ with the usual exponential limit. All derivatives through order two of the pair probabilities are continuous up to $d=\infty$ on compact sets with interior angles. For threshold derivatives put $R_d=\chi_d/\sqrt d$ and $R_\infty=1$. The pair probability is the expectation of its Gaussian counterpart at thresholds $R_du$. Conditioning on the first Gaussian projection gives a first derivative equal, up to sign, to the marginal density times a conditional tail. Differentiating once more bounds all threshold derivatives through order two by $C(1+R_d^2)$ on compact interior angle ranges. Since $\E R_d^4=1+2/d\le2$, the bounds are uniformly integrable. Angle and mixed derivatives follow directly from \eqref{eq:angle}.

If $\lambda_1\to0$, then $\beta_{23}\to\pi$ and $\lambda_2,\lambda_3\to1/\sqrt2$. The other two angles remain interior by exclusion of collinearity. Since $u_2+u_3$ stays positive and bounded away from zero, $T_{23}\to\infty$ while the other intersection radii remain bounded. In the direction
$(\dot\beta_{23},\dot\beta_{12},\dot\beta_{13})=(-2,1,1)$,
the derivative of $G_d$ is thus strictly negative and bounded away from zero. In $\lambda_1=\sin\beta_{23}/\|(\sin\beta_{ij})_{i<j}\|_2$, the denominator tends to a positive number, its derivative is bounded and the numerator has derivative tending to $2$. Thus the first weight increases. Its correction cannot increase, even at the corner of $A_\eta$, and the other two factors are locally constant at one. This contradicts local minimality in the angles of $G_d+\eta\Psi_d$. Thus all limiting weights are positive and all angles interior.

For all sufficiently small $\eta$ in this subsequence,
$A_\eta(\lambda_i)=1$ throughout a neighborhood of the contact point.
At fixed thresholds the correction is therefore independent of
the angles. Stationarity and \eqref{eq:angle} give
$T_{12}=T_{23}=T_{31}=T$ at each such contact and in the limit.
The half-planes $n_i\cdot z\le u_i$ enclose a nondegenerate triangle, since their normals strictly balance and translating the origin can make all three offsets equal to $(\lambda\cdot u)/\sum_i\lambda_i>0$. Its vertices lie on the circle of radius $T$ about zero. The outward normals point to the midpoints of the arcs opposite the third vertex. Consequently
\begin{equation}\label{eq:circle}
 |u_i|<T,\qquad \theta_i=\arccos(u_i/T),\qquad
 \sum_i\theta_i=\pi,\qquad \beta_{ij}=\theta_i+\theta_j .
\end{equation}
Every pair of thresholds has positive sum, even when the center is outside the triangle.

The limiting actual angles still satisfy $\gamma_{ij}\ge\beta_{ij}$.
The curvature argument below allows equality.

\section{Curvature at the limiting circle}\label{sec:curvature}

Order the limiting thresholds so that $u_1\ge u_2\ge u_3$. In particular $u_1\ge u_2>0$. Vary only $u_1,u_2$. We will find a contradiction to the quasiconcavity of $H_{12}-H$, where $H_{12}$ retains the first two directions.

\subsection{Two moving intersections}

In a neighborhood of the limiting thresholds, solve
$\sum_i\theta_i(T)=\pi$ for $T$ and set
$\beta^*_{ij}(u)=\theta_i(T)+\theta_j(T)$. These functions are smooth there. Indeed, when both angles are unclipped the derivative in the radius of each pair sum is positive since $u_i+u_j>0$. The reference probability for these angles is
\begin{equation}\label{eq:star}
 G_*(u)=1-\sum_i q_i+C(u),\qquad
 C(u)=\int_T^\infty \left(\sum_i\theta_i(z)-\pi\right)
                                      \frac{\dd\nu_d(z)}\pi .
\end{equation}
For radii below $T$, the exceedance arcs have disjoint interiors because their half-angle sums are smaller than the separations whenever both arcs are nonempty. If a negative threshold gives the whole circle, the other arcs are empty. Above $T$ the arcs cover the circle, since each gap between consecutive normals is covered by their two arcs.

For the first two directions at the actual angle $\gamma=\gamma_{12}\ge\beta_{12}$ at the base point, the joint exceedance probability is
\[
 C_\gamma(u)=\int_B^\infty
     (\theta_1(z)+\theta_2(z)-\gamma)\frac{\dd\nu_d(z)}{2\pi},
 \qquad \theta_1(B)+\theta_2(B)=\gamma .
\]
At the base point $B\ge T$, with equality allowed.
For finite $B$ the two lower endpoints are smooth nearby.
We differentiate the integrals separately, so no ordering
of their endpoints is needed off the base point.
For $\gamma=\pi$ take $B=\infty$ and $C_\gamma=0$. The angles of the first two arcs are each less than $\pi/2$ in half-length and $\gamma$ exceeds their absolute difference near the intersection and thereafter. Indeed at $B$ both are positive and their difference in absolute value is nonincreasing for larger radii,
since $u/\sqrt{z^2-u^2}$ is increasing in $u$ for $|u|<z$. In particular
\[
                 H_{12}(u)-G_*(u)=q_3-E(u),\qquad E=C-C_\gamma.
\]
The factor $1/2$ in the second integral will be important.

\subsection{A strictly negative tangential second derivative}

Use the value $T_0$ of $T$ at the base point as a fixed unit for all radii and thresholds. In these coordinates $T=1$ at the base point only. Suppressing a common positive factor in $E$ and its derivatives, write the radial density as
\[
 k(z)=z\,g\big(\sqrt{z^2-1}\big)\quad(z\ge1),\qquad
 g(y)=
 \begin{cases}
  (1+c y^2)^{-p}, & p=(d+2)/2,\quad c=T_0^2/(d+T_0^2),\\
  e^{-a y^2},& d=\infty,\quad a=T_0^2/2.
 \end{cases}
\]
Use $c=0$ in the Gaussian case. The density extends smoothly across $z=1$ using the same formula in $z^2-1$. Put
\[
 s_i=\sqrt{1-u_i^2},\quad W=\sum_i u_i/s_i,\quad L=\sqrt{B^2-1},
 \qquad w(y)=g(y)\left(1-\tfrac12\one_{\{y>L\}}\right),
\]
\[
 b(s)=\int_0^\infty\frac{y\,w(y)}{\sqrt{s^2+y^2}}\dd y,\qquad
 h(s)=-b'(s),\qquad J(s)=s b(s).
\]
Here $W>u_1/s_1>0$ by $u_2+u_3>0$. The function $b$ decreases strictly, $h$ is positive and $J$ increases strictly, by differentiation under the integral.

For a velocity $v=(v_1,v_2,0)$, primes on $E$ denote derivatives along the straight line in $u$. In particular no derivative of $L$ is needed at $B=1$.
Differentiating the integrals before the substitution $y=\sqrt{z^2-1}$ gives
\begin{align}
 E'&=-\sum_{i=1,2} b(s_i)v_i,\label{eq:first}\\
 E''&=-\sum_{i=1,2}\frac{u_i}{s_i} h(s_i)v_i^2
     +\frac{(\sum_{i=1,2}v_i/s_i)^2}{W}
     -\frac{k(B)B}2
       \frac{(\sum_{i=1,2}v_i/\sqrt{B^2-u_i^2})^2}
            {\sum_{i=1,2}u_i/\sqrt{B^2-u_i^2}} .\label{eq:second}
\end{align}
The last term is omitted at infinity. For the first derivative both integrands vanish at their lower endpoints. For the second derivative use
\[
 T'=\frac{\sum_i v_i/s_i}{W},\qquad
 B'=B\frac{\sum_{i=1,2}v_i/\sqrt{B^2-u_i^2}}
                {\sum_{i=1,2}u_i/\sqrt{B^2-u_i^2}} .
\]
All lower endpoints are separated from the relevant absolute thresholds.

Write
\[
 s=s_1,\quad t=s_2,\quad x=s/t,\quad U=u_2/u_1,\quad
 l=b(s)/b(t),\quad r=xl=J(s)/J(t),\quad D=1-r .
\]
Thus $0<x\le r\le1$ and $0<U\le1$. Take $v=(1,-l,0)$, so $E'=0$. Put
\[
 m=\frac{s}{\sqrt{s^2+L^2}},\qquad
 n=\frac{t}{\sqrt{t^2+L^2}},\qquad \Delta=m-rn .
\]
For finite $L$, $0<m\le n\le1$. Equation~\eqref{eq:second} becomes
\begin{equation}\label{eq:jump}
 s^2 W E''=D^2-u_1sW\big[h(s)+Ux l^2h(t)\big]
 -\frac{g(L)(1+L^2)}{2}\frac{sW}{u_1}\frac{\Delta^2}{m+Uxn}.
\end{equation}
When $L=\infty$ take $m=n=0$ and omit the last term.

First, $h(t)\ge x^2 h(s)$ by comparing the integrands
$syw(y)/(s^2+y^2)^{3/2}$ and its counterpart at $t$. By \eqref{eq:circle},
\[
 W=\frac{u_1}{s}+\frac{s}{t\sin(\theta_1+\theta_2)},\qquad
 u_1sW=1-s^2+\frac{x^2}{1+Ux}.
\]
Since $s\le x\le r$,
\[
 u_1sW\ge1-\frac{Ux^3}{1+Ux}\ge\frac1{1+Ux^3}
                                      \ge\frac1{1+Ux r^2}.
\]
It follows that $u_1sW[h(s)+Ux l^2h(t)]\ge h(s)$, and also $sW/u_1\ge1$.

The two radial laws satisfy the same differential identity.
Set $F(y)=(1+cy^2)g(y)$, and put $\kappa=dc$ for finite $d$
and $\kappa=2a$ for the Gaussian. Then $F(0)=1$,
$F(\infty)=0$ and $F'(y)=-\kappa y g(y)$.
Writing $K=\kappa+c$, we get
\[
 -\frac{\dd}{\dd y}\frac{s F(y)}{\sqrt{s^2+y^2}}
 =\frac{(1-cs^2)s y g(y)}{(s^2+y^2)^{3/2}}
  +K\frac{s y g(y)}{\sqrt{s^2+y^2}}.
\]
Integrate with weight one below $L$ and half above it.
With $\rho=F(L)/2$ this gives
\[
                  (1-cs^2)h(s)=1-KJ(s)-\rho m ,
\]
also at $L=0$ and $L=\infty$ by the endpoint conventions.
Subtracting $r$ times the identity at $t$ eliminates $K$ and gives
\[
 h(s)=D-\rho\Delta+cs^2h(s)+r(1-ct^2)h(t).
\]

Finally $g(L)(1+L^2)/2\ge\rho$ for either density. For $\Delta\le0$ the expression $\rho(\Delta-\Delta^2/(m+Uxn))$ is nonpositive, with value zero at infinity. For $\Delta>0$,
\[
 \rho\left(\Delta-\frac{\Delta^2}{m+Uxn}\right)
 =\rho n(r+Ux)\frac{\Delta}{m+Uxn}
 \le rD ,
\]
since $n\ge m$ gives $\Delta=m-rn\le m(1-r)$, while
$n\le1$, $Ux\le r$ and $\rho\le1/2$. Combining with \eqref{eq:jump} and $D^2-D+rD=0$ proves
\begin{equation}\label{eq:margin}
             s^2 W E''\le -cs^2 h(s)-r(1-ct^2)h(t)<0.
\end{equation}
The last term is strictly negative since $r>0$, $h(t)>0$
and $ct^2<1$, also in the Gaussian limit.

\subsection{Return to the local maxima}
\begin{proof}[Conclusion of the proof of Theorem~\ref{th:box}]
At each limiting local maximum for sufficiently small fixed $\eta$, $H_{12}-H$ is touched from below by
\[
 H_{12}(u)-G_d(\lambda,u)-\eta\sum_i V_d(u_i)-J_\eta .
\]
The reference angles here can vary with $u$ by Lemma~\ref{lem:free}. Use the smooth functions $\beta^*_{ij}(u)$ above. They agree with the reference angles at contact by \eqref{eq:circle}. The actual angle of the first two directions is held fixed at each step.

The first and second derivatives of these lower supports at the contact points converge to those of $q_3-E$ in the original units. This follows from the interior smoothness in Section~\ref{sec:variation} and the bounded derivatives of the penalty before multiplication by $\eta$. For the possible endpoint $\gamma\uparrow\pi$, work on a
compact neighborhood with $u_1+u_2$ bounded away from zero.
Since $C_\pi=0$, equation~\eqref{eq:angle} gives
\[
 C_\gamma=\frac1{2\pi}\int_\gamma^\pi f_d(Q_\beta)\,\dd\beta,
 \quad f_d(q)=\E e^{-qR_d^2/2},\quad
 Q_\beta=\frac{(u_1+u_2)^2}{4\cos^2(\beta/2)}
        +\frac{(u_1-u_2)^2}{4\sin^2(\beta/2)} .
\]
For $j=0,1,2$ we have
$q^j|f_d^{(j)}(q)|\le C_j f_d(q/2)\le C_j/(1+q/4)$,
by absorbing the polynomial into the exponential and using
$(1+q/(2d))^{d/2}\ge 1+q/4$, also in the limit.
Near $\pi$, $Q_\beta\asymp(\pi-\beta)^{-2}$ and its first
two threshold derivatives are $O(Q_\beta)$. Thus the integral
and both orders of threshold derivatives are
$O((\pi-\gamma)^3)$ uniformly in $d$.

The limiting gradient in the first two coordinates is a positive multiple of $(b(s),b(t))$. Writing $\phi_\eta$ for the lower support with the moving
reference angles, take the exact tangent velocity at contact
\[
 v_\eta=\left(1,-\frac{\partial_1\phi_\eta}{\partial_2\phi_\eta},0\right)
 \longrightarrow (1,-l,0).
\]
The denominator has a strictly positive limit. Write $u$ for the contact point and $D=H_{12}-H$.
By \eqref{eq:margin}, $D^2\phi_\eta(u)[v_\eta,v_\eta]>0$
for all sufficiently small $\eta$. The lower support agrees with $D$ at $u$ and is strictly larger than $D(u)$ at both $u+sv_\eta$ and $u-sv_\eta$ for all small $s>0$. Thus $D(u)<\min\{D(u+sv_\eta),D(u-sv_\eta)\}$, contradicting quasiconcavity, which passes to locally uniform limits. Only a neighborhood for each fixed $\eta$ is needed.
\end{proof}

\begin{corollary}[Planar replacement]\label{cor:axis}
In a homogeneous priced cone $\R\times Y$, let three unit directions $e_i$ in $Y$ be balanced by positive weights $\lambda_i$. Choose planar unit vectors $n_i$ with $\sum_i\lambda_i n_i=0$. For all $x_i\in\R$ and $r_i>0$, the price of the three sites $(x_i,r_i e_i)$ is at least the Euclidean semiperimeter of the sites $(x_i,r_i n_i)$.
\end{corollary}
\begin{proof}
With no extra axes, Theorem~\ref{th:box} gives
\[
 P(u)\le \Prob\big((G/\chi_2)\cdot n_i\le u_i\text{ for all }i\big)
\]
for either end of the line. Formula~\eqref{eq:R} therefore bounds each end price below by its Euclidean counterpart, using the same cutoff $a$ on both sides of the comparison. Adding the two inequalities gives the result by Lemma~\ref{lem:ends} and the Gaussian width formula.
\end{proof}

\section{The vertex case}\label{sec:apex}

We finish the proof of Theorem~\ref{th:variance}. The comparison
on a cone with a line factor proved above handles any minimizing
center at which the tangent cone splits off a line. It remains
to exclude a strict violation for which the minimizing center
stays at the vertex as the three radii vary. A penalty on the largest
radius will give an exact contact while leaving the other
two radii free for Theorem~\ref{th:increment}.

\subsection{Minimizing weights and tangent cones}

Write $D(X)=\delta(\{X_1,X_2,X_3\})$ and
\[
 V_X(p)=\inf_z\sum_i p_i d(X_i,z)^2.
\]
We call a pair $(p,o)$ minimizing if it attains both infima
in \eqref{eq:M}. All centers may be restricted to the closed
convex hull of the sites, since metric projection onto this
hull does not increase any of the three distances.

By Lemma~\ref{lem:tangent-price}, the tangent sites $Z_i=\log_o X_i$ satisfy
\begin{equation}\label{eq:apex-tangent}
 |Z_i|=d(o,X_i),\qquad
 \delta(\{Z_1,Z_2,Z_3\})\le D(X).
\end{equation}
Lemma~\ref{lem:transverse} applies at any nonvertex point of a metric cone, by scaling its radius to one.

\begin{lemma}[A fixed center]\label{l:fixedcenter}
For $u_i\ge0$ put
\[
 H(u)=\frac12\inf_{p\in\Delta_3^\circ}
             \sqrt{\sum_i\frac{u_i^2}{p_jp_k}},
       \qquad \{i,j,k\}=\{1,2,3\}.
\]
Then
\begin{equation}\label{eq:fixedcenter}
 H(u)=\max_{\beta_i\ge0,\ \sum_i\beta_i=\pi}\sum_i u_i\sin\beta_i .
\end{equation}
For $u_i>0$ the maximizing angles are
$\alpha_i=\arccos(\tau/u_i)$, where $\sum_i\alpha_i=\pi$
and $0<\tau<\min_i u_i$. The function is smooth there, with
$\partial_i H=\sin\alpha_i$.
\end{lemma}
\begin{proof}
The numbers $\sin\beta_i$ are side lengths of a triangle on
a circle of radius $1/2$, with limiting cases allowed.
By Cauchy--Schwarz and \eqref{eq:norm} the right side is at
most $H(u)$. For positive $u$ the infimum defining $H$ is
attained in the open simplex. Put $P=p_1p_2p_3$ and
$q_i=1-2p_i$ at a minimizer. Differentiate
$(\sum p_i u_i^2)/P$ on the simplex. The expressions
$u_i^2/\sum_jp_j u_j^2-1/p_i$ are equal, with weighted
average $-2$. Thus
\[
 u_i^2=4H(u)^2p_jp_kq_i,\quad q_i>0,\quad\sum q_i=1,
 \qquad
 u_i^2-H(u)^2q_i^2=H(u)^2q_1q_2q_3 .
\]
Take $\tau=H(u)\sqrt{q_1q_2q_3}$. Then
$u_i\sin\alpha_i=H(u)q_i$ and
$\sum_i\tan\alpha_i=1/\sqrt{q_1q_2q_3}=\prod_i\tan\alpha_i$.
The angles are acute, so the sine addition formula gives
sum $\pi$ and proves equality. The angle sum decreases
strictly with $\tau$, and strict concavity of sine gives
uniqueness. The implicit function theorem gives smoothness.
The angle terms in the differential sum to
$\tau\sum_i\dd\alpha_i=0$. The identity extends to zero
coordinates by taking $u+\eps\one$ down to $u$, using
monotonicity and testing each fixed positive $p$.
\end{proof}

\begin{lemma}\label{lem:apex-normal}
Suppose that the sites are pairwise distinct. A minimizing
pair $(p,o)$ exists. Put $M=\vmin(X)$, $P=p_1p_2p_3$,
$q_i=1-2p_i$ and $Z_i=\log_o X_i$. Then
\begin{align}
 |Z_i|^2&=4M^2p_jp_kq_i,\qquad q_i\ge0,
       \qquad \sum_iq_i=1, \label{eq:apex-radii}\\
 \sum_i p_i\ip{Z_i}{V}&\le0
       \qquad\text{for every tangent vector }V.
       \label{eq:apex-balance}
\end{align}
Moreover,
\begin{equation}\label{eq:apex-edges}
                  d(Z_i,Z_j)\ge 2Mp_k.
\end{equation}
If $D(X)<M$, then all $q_i$ are positive and the tangent
sites in \eqref{eq:apex-tangent} have variance minimum $M$.
\end{lemma}

\begin{proof}
For every $p$ in the open simplex the squared distance
functional has a unique minimizer by completeness and
strong convexity. Its minimum depends continuously on $p$
since the centers can be restricted to a bounded hull.
For distinct $i,j,k$,
\[
 V_X(p)\ge \frac{p_ip_j}{p_i+p_j}d(X_i,X_j)^2.
\]
Consequently the quotient in \eqref{eq:M} tends to infinity
whenever a coordinate $p_k$ tends to zero. This proves
attainment in the open simplex.

Keeping $o$ fixed and differentiating the quotient with
respect to $p$ on the simplex gives
\[
 \frac{|Z_i|^2}{V_X(p)}-\frac1{p_i}=-2.
\]
Indeed the three expressions are equal, and their average
with weights $p_i$ is $-2$. This proves
\eqref{eq:apex-radii}. The first variation of squared distance
at the minimizing center gives \eqref{eq:apex-balance},
first on geodesic germs and then by continuity on the
tangent cone.

Take $V=p_iZ_i+p_jZ_j$ in their sector. Balance gives
$|V|^2\le p_k|Z_k||V|$. Using \eqref{eq:apex-radii} we obtain
\[
 0\le p_k^2|Z_k|^2-|V|^2
   =p_ip_j\big(d(Z_i,Z_j)^2-4M^2p_k^2\big),
\]
which proves \eqref{eq:apex-edges}. If $q_k=0$, this already
gives $D(X)\ge M$ by \eqref{eq:apex-tangent} and inclusion.

It remains to show that the tangent retains the variance
minimum if all $q_i>0$. Write $r_i=|Z_i|$. At this fixed
center $H(r)=M$, and Lemma~\ref{l:fixedcenter} gives
\[
         w_i=\sin\alpha_i=Mq_i/r_i=p_ir_i/(4MP).
\]
By \eqref{eq:apex-balance} the first variation of
$\sum_iw_i d(Z_i,\cdot)$ at the vertex is nonnegative in
every direction. Convexity makes the vertex a minimizer
with value $\sum_iw_ir_i=M$. By \eqref{eq:fixedcenter},
$H((d(Z_i,z))_i)\ge\sum_i w_i d(Z_i,z)\ge M$ at every
center $z$. Testing the vertex gives equality for the
tangent variance minimum.
\end{proof}

If two sites coincide, their closed convex hull with the
third is a segment, on which the Euclidean formula in
Section~\ref{s:ideas} applies. Thus a strict violation
always has three distinct sites.

\begin{lemma}\label{lem:apex-line}
A strict violation cannot have a minimizing center whose
tangent cone splits as $\R\times C$ with $C$ a metric cone.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:apex-normal} and write the tangent
sites as $Z_i=(x_i,r_ie_i)$ with $r_i\ge0$. If a transverse
radius vanishes, the other two transverse rays together
with the line lie in a Euclidean convex patch. The flat
price formula gives the conclusion.

Otherwise \eqref{eq:apex-balance} gives
$\sum_i p_ix_i=0$ and
\[
             \sum_i p_ir_i\ip{e_i}{V}\le0
             \qquad(V\in C).
\]
Put $\mu_i=p_ir_i$. Testing with $V=e_i$ gives
$\mu_i\le\mu_j+\mu_k$, so the requested planar vectors
exist, possibly on a line. Apply Corollary~\ref{cor:axis} with
the balanced weights $\lambda_i=\mu_i/\|\mu\|_2$. The resulting
Euclidean sites $Z_i^*=(x_i,r_in_i)$ have price at most
the original tangent price, and satisfy
$\sum_i p_iZ_i^*=0$ and $|Z_i^*|=|Z_i|$.
The calculation giving \eqref{eq:apex-edges} now gives
equality for each pair. Their semiperimeter is
$\sum_k Mp_k=M$, a contradiction.
\end{proof}

\subsection{The minimum at the vertex}

Suppose henceforth that there is a strict violation.
By Lemma~\ref{lem:apex-normal} we may start in a homogeneous
cone with vertex $O$, with three fixed unit directions $e_i$
and positive weights $\lambda_i$ such that
\begin{equation}\label{eq:apex-fixed}
             \sum_i\lambda_i\ip{e_i}{V}\le0
             \qquad\text{for all cone vectors }V.
\end{equation}
These directions are distinct, since otherwise the sites
lie in a Euclidean sector or line.

Vary the radii $r_i>0$ freely and abbreviate
\[
 D(r)=\delta(\{r_ie_i\}_i),\qquad
 M(r)=\vmin((r_ie_i)_i).
\]
For every choice of radii, $O$ is the squared distance
barycenter with weights proportional to $\lambda_i/r_i$,
by \eqref{eq:apex-fixed} and the cone distance formula.
In particular $O$ belongs to the closed convex hull and
may be included in $D(r)$ for free.

Whenever $D(r)<M(r)$, every minimizing center is $O$.
Indeed, at any other center the tangent cone of our cone
splits off a line, contradicting Lemma~\ref{lem:apex-line}.
We record the resulting formula on the open set of strict
violations.

\begin{lemma}\label{lem:apex-threshold}
For $r_i>0$ put $h(r)=H(r)$, with angles
$\alpha_i$ as in Lemma~\ref{l:fixedcenter}.
On the set $D(r)<M(r)$ one has
\begin{equation}\label{eq:apex-form}
 M(r)=h(r),\qquad
 \gamma_{ij}:=\angle(e_i,e_j)\ge\alpha_i+\alpha_j.
\end{equation}
\end{lemma}
\begin{proof}
At a strict violation take a minimizing pair $(p,O)$.
Then $M(r)=h(r)$, and in the notation of
Lemma~\ref{lem:apex-normal} we have
$r_i\sin\alpha_i=M q_i$ and $r_i\cos\alpha_i=\tau$.
In a Euclidean sector of angle $\alpha_i+\alpha_j$,
the two points at radii $r_i,r_j$ are joined by a segment
whose perpendicular foot from the vertex lies between
them, at distance $\tau$ from the vertex. Its length is
$M(q_i+q_j)=2Mp_k$. Applying \eqref{eq:apex-edges} at $O$
proves the angle comparison.
\end{proof}

We shall also need continuity away from the set of violations.

By \eqref{eq:fixedcenter}, $H$ is $1$-Lipschitz in each
coordinate. Since
\[
 M(r)=\inf_z H\big((d(r_ie_i,z))_i\big),
\]
$M$ is $1$-Lipschitz in each radius. The same holds for $D$
by transport. Both functions are homogeneous of degree one.
Both dominate the diameter, for $M$ by the two-site bound
in the proof of Lemma~\ref{lem:apex-normal} and
$4p_k(p_i+p_j)\le1$.

\subsection{A normalized discrepancy}

\begin{proof}[Proof of Theorem~\ref{th:variance}]
Assume that a strict violation exists. Put
\[
 S(r)=\sum_i r_i-h(r),\qquad
 q_\eta(r)=\frac{(M(r)-D(r))_+}{S(r)+\eta\max_i r_i}
 \qquad(\eta\ge0).
\]
By Lemma~\ref{l:fixedcenter} all maximizing angles are acute,
so $S=\sum_i r_i(1-\sin\alpha_i)>0$.
We claim that for some $\eta\ge0$ this quotient attains
a positive maximum at positive radii, with the largest
radius unique if $\eta>0$.

By homogeneity work on $\sum r_i=1$. Order the radii as
$r_1\le r_2\le r_3$, relabeling the directions with them.
At a strict violation put $t_i=r_i\sin\alpha_i$. Then
$M=\sum_i t_i$ and $D\ge t_2+t_3$ by the angle comparison
in \eqref{eq:apex-form}. Thus $(M-D)_+\le r_1$, so for
$\eta>0$ the quotient extends continuously by zero to
the boundary. On the tie set $r_2=r_3$ the same holds for
$q_0$. Indeed, as $r_1\to0$ we have $\tau\le r_1$ and
$\alpha_2=\alpha_3\to\pi/2$, whence
\[
 q_0\le\frac{t_1}{r_1-t_1}
      =\frac{\sin\alpha_1}{1-\sin\alpha_1}\longrightarrow0 .
\]
Consequently $q_0$ attains its maximum on the union of
the sets where the largest radius is tied, including their boundary. If this is the
global supremum, take $\eta=0$. Otherwise fix a point
of strictly larger value. For small $\eta>0$ its $q_\eta$
still exceeds every tie value since $q_\eta\le q_0$.
Compactness proves the claim.

Write $\eps$ for the positive maximum and fix the third
radius at its maximizing value. On a neighborhood in the
first two radii we have $D<M$, hence $M=h$, and
$\eta\max_i r_i=\eta r_3$.

Take the first two sites as the old sites, with price
including the vertex
\[
 B_0=\frac{r_1+r_2+d(r_1e_1,r_2e_2)}2.
\]
Since the vertex is free for every choice of radii,
$I=D-B_0$ is the increment for adding the third site.
Put $C=1+\eps$ and define
\[
 F=h-B_0-\eps S
   =C h-B_0-\eps\sum_i r_i.
\]
By maximality and homogeneity, throughout this neighborhood
\begin{equation}\label{eq:apex-contact}
                   I\ge F-\eps\eta r_3,
\end{equation}
with equality at the chosen point. The last term is constant
as the first two radii vary.

\medskip\noindent\emph{A lower support depending on two radii.}

Use the maximum in \eqref{eq:fixedcenter}.
At the contact point freeze $\alpha_3$ and set
\[
 \theta=\pi-\alpha_3,\qquad a=1+\cos\theta,\qquad
 b=1+\cos\gamma_{12}.
\]
Then $1/2\le a<1$ by the ordering, and $0\le b\le a$ by
\eqref{eq:apex-form}. Write $d_c$ for the distance at radii
$r_1,r_2$ and angle $\arccos(c-1)$. Maximizing with
$\beta_1+\beta_2=\theta$ gives
\[
             h(r)\ge d_a+r_3\sin\alpha_3
\]
with equality at the base point. In fact the amplitude of
$r_1\sin\beta_1+r_2\sin(\theta-\beta_1)$ is $d_a$ and the
maximum is interior since $\theta>\pi/2$.

In inverse radii $z=(x,y)=(1/r_1,1/r_2)$ put
\[
 N_c=\sqrt{(x+y)^2-2cxy},\qquad J_c=\frac{x+y+N_c}{2c}
 \quad(0<c\le1).
\]
Then $r_1+r_2-d_c=1/J_c$, interpreting $1/J_0=0$.
We thus obtain, with equality at the base point,
\begin{equation}\label{eq:apex-support}
 F\ge Cr_3\sin\alpha_3-\eps r_3-\frac1G,\qquad
 G=\left(\frac C{J_a}-\frac1{2J_b}\right)^{-1}.
\end{equation}

For any $C\ge1$ and $0\le b\le a\le1$ with $a>0$,
$G$ is positive, homogeneous of degree one and has positive
second derivative in every nonradial direction $v$. Indeed
along $z+sv$ we have
\[
               J_c''=\frac{(2-c)\det(z,v)^2}{2N_c^3}.
\]
This proves the assertion for $b=0$. Otherwise write
$J=J_a$, $K=J_b$. Since $N_a\le N_b$,
\[
 \frac JK\le\frac ba,\qquad
 \frac{J^2 K''}{K^2 J''}\le\frac{b^2(2-b)}{a^2(2-a)}\le1
\]
for nonradial $v$. As a function of $J,K$,
$G=JK/(CK-J/2)=J/C+J^2/(2C(CK-J/2))$ is convex
by the quadratic-over-linear inequality. Its Hessian
contribution is nonnegative, so
\[
 G''\ge\frac{CK^2J''-J^2K''/2}{(CK-J/2)^2}
       \ge\frac{C-1/2}{C^2}J''>0.
\]

At the contact point choose a nonzero $v$ in the kernel
of the differential of $G$. By homogeneity $v$ is nonradial.
Along this line $-1/G$ has zero first derivative and strictly
positive second derivative $G''/G^2$. Both lower bounds
\eqref{eq:apex-contact} and \eqref{eq:apex-support} are
exact at the contact point, with all terms involving $r_3$
constant. Hence $I(z\pm sv)>I(z)$ for every sufficiently
small $s>0$. Yet Theorem~\ref{th:increment} gives
\[
 \frac1{I(z)}\le\frac12\left(\frac1{I(z+sv)}+\frac1{I(z-sv)}\right)
 <\frac1{I(z)}.
\]
The middle term is finite even when $I(z)=0$, with $1/0=+\infty$.

Thus no strict violation exists, proving
Theorem~\ref{th:variance}.
\end{proof}

\tocgroup{The proof for arbitrary weights}
\section{Varying the weights of an extremum}\label{s:weights}

We turn to the upper bound in Theorem~\ref{t:median}. We work
throughout with complete $\cat$ spectral spaces over the integers
as in Appendix~\ref{sec:foundations}. This class is closed under
rescaling and pointed ultralimits. We will also use its closed
convex subsets with induced prices. Projection preserves the
minimum of each objective on a list in such a subset. By
Lemma~\ref{lem:tangent-price}, at any stage the tangent of such
a subset again has a realization of this kind, with homogeneous
shared price. In particular the multiplication argument still
applies after passing to a limit and then to a tangent cone.
The argument below uses the full system of compatible prices.

Here are the inputs to the rest of the proof.
\begin{enumerate}
\item Shared price is monotone, submodular on intersecting
sets and convex under simultaneous geodesic interpolation.
It is unchanged on adjoining hull points. A pair costs its
distance and moving one site costs at most the distance moved.
A triangle in a flat sector costs its semiperimeter.
Passing to a tangent cone by the logarithm map cannot
increase price.
\item The mass inequality \eqref{eq:mass} holds for all
nonnegative masses. On three sites Theorem~\ref{th:variance}
gives
\begin{equation}\label{eq:variance}
 \nu^2=\inf_{\substack{p_i>0,\ \sum p_i=1\\ z}}
 \frac{\sum_i p_i d(X_i,z)^2}{4p_1p_2p_3}
 \le\delta(X)^2 .
\end{equation}
On a Euclidean triple $\nu$ is the semiperimeter.
For distinct sites minimizing probabilities exist, $p_i\le1/2$,
and $2\nu p_i\le d(X_j,X_\ell)$ for the opposite pair, by
Lemma~\ref{lem:apex-normal} and the nonexpanding logarithm map.
\item We use Theorem~\ref{th:increment} on the reciprocal
increment in a homogeneous cone in Section~\ref{s:exchange}.
\end{enumerate}

\subsection{The extremal list}
Suppose Theorem~\ref{t:median} fails for at most $k$ sites.
Maximize $L_w(X)/(\T(w)\delta(X))$ over such lists and weights
with nonzero denominator. Normalize $W=\delta=1$ for compactness.
A weight at least $1/2$ is impossible in a counterexample,
by testing its site as center. Otherwise $m(w)\ge1/3$.
Indeed, accumulate weights until reaching $1/3$. If the result
exceeds $2/3$, use the last weight by itself.
In a maximizing sequence fix the number of sites by taking a
subsequence and use the first site as basepoint. The median
exists by projection to the bounded closed convex hull and the
nested sublevel set property in complete $\cat$ spaces. All
sites and medians lie in the closed unit ball. Take a further
subsequence with limiting weights $w$, so $\T(w)\ge1/3$.
In the marked ultralimit the medians give a competitor of limiting
cost. Every competitor is represented by a bounded sequence,
so its cost is at least the limit of the minima. The price is
still one and the maximum is attained. Take a maximizer with
fewest sites. Zero weights or coincident sites could be deleted
or combined, as this cannot increase the remaining price or
the set of possible groupings. Thus the weights are positive,
the sites are distinct, and there are at least four.

Write $P=\T(w)$ and $M=L_w/\delta>P$. For fixed weights $M$ is
the largest possible ratio of median cost to price. Write $H=W/2$.
Then $M\le H$ by \eqref{eq:mass} and the $\cat$ variance inequality,
applied to the barycenter of the probabilities $w_i/W$ and using
$d_{ij}^2\le\delta d_{ij}$, where $d_{ij}=d(X_i,X_j)$.
Consequently no bipartition has equal sums.

Two distinct medians would make every individual distance
affine on their segment. The squared-distance comparison at
the midpoint then forces the absolute difference between the two
endpoint values of every distance to equal the segment length.
The signs would give an equal bipartition. This argument also
shows that every bounded minimizing sequence converges to the
median, by passing to an ultrapower if necessary.

Pass to the tangent cone at the median $O$. The first variation
of the distance sum is unchanged on geodesic germs, including
the speed term at a central site. By continuity and convexity
the vertex minimizes the sum in the cone, with the original
value. The price cannot increase, hence is still one by maximality.
Here and below we may work in the complete convex isometric
copy of the tangent cone, projecting all competing centers onto it.
Distinctness is retained by minimality. Use scale
\begin{equation}\label{eq:scale}
 L_w=P,\qquad\delta=P/M<1,\qquad X_i=r_i e_i,\quad 0\le r_i\le\delta.
\end{equation}
The last bound follows by projection to the closed convex hull.
At a noncentral site $e_i$ is a unit vector. For two noncentral sites
the angle $\beta_{ij}$ at $X_i$ in the sector with vertex $O$
satisfies
\begin{equation}\label{eq:angular}
 \cos\beta_{ij}\ge w_i/M,\qquad
 \theta_{ij}:=\angle_O(X_i,X_j)\ge
 \arcsin(w_i/M)+\arcsin(w_j/M).
\end{equation}
To see this, move a noncentral site $X_i$ to $Y_h$ with
$d(X_i,Y_h)=O(h)$ and $|Y_h|=r_i+h+o(h)$ as $h\downarrow0$.
The new medians $z_h$ are bounded and minimize the old objective
up to $O(h)$, so $z_h\to O$. The CAT(0) four-point inequality gives
\[
 \left|d(Y_h,z_h)^2-d(X_i,z_h)^2-|Y_h|^2+r_i^2\right|
 \le2d(X_i,Y_h)d(z_h,O)=o(h).
\]
Divide by the distance sum, which tends to $2r_i>0$.
Testing at the old and new minimizers now gives a change of
$w_i h+o(h)$ in $L_w$.

Two distinct sites cannot lie on the same ray. Indeed the
nearer one could move slightly outwards for free by retaining
the old sites and $O$ in the hull. Here $O$ belongs to the closed convex hull by projection. On opposite rays the estimate
follows by the transport bound $w_i\le M$, obtained by moving
$X_i$ radially outwards. Otherwise work in the Euclidean sector
spanned by the two rays, with $X_i=(r_i,0)$ and $X_j$ above the
horizontal axis. Put $Y_h=(r_i+h,th)$ for any fixed $t\ge0$.
It lies in the sector for small $h$. Retain both old sites.
Submodularity bounds the price increase by the cost of adding
$Y_h$ to the pair alone. The flat triangle formula gives this as
\[
 \tfrac12\bigl(|Y_h-X_i|+|Y_h-X_j|-|X_i-X_j|\bigr).
\]
By maximality, dividing by $h$ and taking the limit gives
\[
 \frac{w_i}{M}\le
 \frac{\sqrt{1+t^2}+\cos\beta_{ij}-t\sin\beta_{ij}}{2}.
\]
The infimum on the right is $(|\cos\beta_{ij}|+\cos\beta_{ij})/2$.
Positivity proves the claim. The angle sum in the sector gives
\eqref{eq:angular}.

Put $v_{ij}=\sin(\theta_{ij}/2)$, with value one across
a central edge and zero on the diagonal. First variation at $O$
gives, for each noncentral site,
\begin{equation}\label{eq:energy}
 E_i=\sum_jw_jv_{ij}^2-H\ge0 .
\end{equation}
When no point is central we have the balance condition
$\sum w_i\ip{e_i}{v}\le0$ for every vector $v$ of the cone.
Here $\ip{u}{v}=|u||v|\cos\angle(u,v)$.

Call a grouping active if it realizes $P$. Its value is locally
$C^1$ in the weights, with the two gradients agreeing across a
right triangle,
since the degenerate transition to clipping would imply an
equal cut. We use the following identity throughout.
\begin{lemma}\label{l:gradient}
The entire radius vector is a convex combination of gradients
of the active groupings. A grouping whose triangle is not acute
contributes the indicator of a set of weight $m(w)$.
\end{lemma}
\begin{proof}
A bounded minimizing sequence for the median objective converges
to $O$ by the no-equal-cut argument above.
Thus the medians after a small change in weights converge to $O$.
Testing both objectives at both medians gives directional derivative
$\sum r_i h_i$ in every direction $h$. Homogeneity removes the
normalization on $W$. By maximality and \eqref{eq:scale},
\[
 L_{w+u}(X)\le \frac{L_w(X)}{\T(w)}\T(w+u)=\T(w+u)
\]
for every sufficiently small $u$. The directional derivative
on the right is the support function of the convex hull of the
active gradients, pulled back to the individual weights.
Separation gives one probability distribution on the active
groupings for all coordinates at once. For a nonacute grouping the value is
a lighter cut sum, either the longest side or the sum of the two
shorter sides, and equals $m(w)$ by activity.
\end{proof}

\subsection{Identifying the active group sums}\label{s:groups}
Scale weights so that the least cut discrepancy is one.
Then $W=2m+1$, $m=m(w)$ and no subset has sum in $(m,m+1)$.
Call weights at least one large and the rest small.

By \eqref{eq:norm}, strictly increasing the majorization of
an acute triple of fixed sum strictly increases the diameter
if the new sides are still a triangle, as in
Proposition~\ref{p:twocuts}.

\begin{lemma}\label{l:classification}
If an acute grouping is active, all active acute groupings have
the same sorted group sums. The lightest group consists of a single
smallest large weight $c$. After dividing weights by $c$, the sums
are $(a,b,1)$ with $a\ge b\ge1$, $a^2-b^2<1$. The small weights
all lie in a largest group and have total $\sigma\le a-b$ in
these new units.
\end{lemma}
\begin{proof}
Proposition~\ref{p:twocuts} gives the assertions about the
sorted sums and the singleton, including ties with a cut.
Moving a small weight from the next largest group to the largest
cannot cross the gap, so it would strictly increase the value.
Conversely move all the small weights from the largest to the
other group. No step can cross the gap, and the receiving group
cannot end larger than the original largest. Division by $c$
proves the assertions.
\end{proof}

We will call a large site \emph{heavy} when it is the only
large weight in one of the first two groups of an active acute
grouping. If there are just three large sites, both groups have
this property. With at least four large sites, a heavy weight
has size $a-\sigma$ or $b$, at least $b>a-1$, and $a\ge2$.
It is therefore alone among large weights in its group in
every active acute grouping. The remaining nonminimal group
contains at least two large sites. In particular there is only
one heavy site in this case.

If a nonacute grouping ties an acute grouping, the best cut
has lighter side of weight $p=P>a$ in the new units. A heavy
site excludes such a tie. In fact the side containing it has
weight at most $a$ if it has no other large weight, and at least
$b+1=W-a>W-p$ otherwise. For the case of three large weights
use the site of weight $a-\sigma$.
Every small site belongs to every maximum light side, since
otherwise it could be added without crossing the gap.
Thus, even at a tie, small sites have radii at least as large
as those of all large sites. Indeed the derivatives of an acute
diameter in the three sides are proportional to the secants of
their respective angles, as follows by differentiating the
displayed formula for $\Phi$.

If no site is heavy and $a<5/2$, there are exactly five large sites.
In decreasing order their weights $u_1,\ldots,u_5$ satisfy
\begin{equation}\label{eq:five}
 u_1+u_2+\sigma=a,\qquad u_3+u_4=b,\qquad u_5=1.
\end{equation}
Indeed $H<3$, so any two large sites together with all the small
ones are on the lighter side. Take the largest two avoiding a
fixed minimal singleton. The other two sum to at most $b$, since the chosen pair with all small weights
has sum at least $a$. Strict majorization excludes a sum larger
than $a$ for that first group. Thus \eqref{eq:five}
holds and $m(w)=a$, since a light side cannot contain three large
sites. This also excludes a nonacute tie in this range.

\section{When neither large group has a single large site}\label{s:noheavy}
Put
\[
 D_M=H^2/M-H,\qquad h_k=D_M/(H-k),\qquad f(x)=x/(1+x).
\]
The following test rules out all nonacute extrema and leaves
a short interval of weights in the acute case.

\begin{lemma}\label{l:row}
There is no extremum as above if all noncentral large weights $k$
satisfy
\begin{equation}\label{eq:criterion}
 h_k<f(k/M)
 \quad\Longleftrightarrow\quad
 G(k,M):=HM^2-(H-k)^2M-kH^2>0 ,
\end{equation}
and, if small sites are present, $\sigma<1$, their radii dominate
the large radii and \eqref{eq:criterion} also holds at $k=1$.
Here we assume at least one large site and $\sigma$ denotes the
total small weight in the current units.
\end{lemma}
\begin{proof}
For two noncentral large sites of weights $k,j$, write
$v=v_{ij}$, $z=(r_i-r_j)/(r_i+r_j)$ and
$\ell=d_{ij}/(r_i+r_j)=\sqrt{v^2+(1-v^2)z^2}$.
The two endpoint cosines are $(v^2\pm z(1-v^2))/\ell$.
Averaging with coefficients $(1\pm z)/2$ gives
$\ell\ge((1+z)k+(1-z)j)/(2M)$. Concavity of $f$ and
\[
 \ell-v^2-(1-v^2)f(\ell)=\frac{\ell^2-v^2}{1+\ell}
\]
give
\begin{equation}\label{eq:paircharge}
 d_{ij}\ge(r_i+r_j)v^2+(1-v^2)(r_i h_k+r_j h_j),
\end{equation}
strictly if $v<1$. At a central edge only the first term is
needed. For an edge between a small site and a large site of
weight $k$, the latter endpoint cosine is at most $v$ by the
ordering of the radii. Hence $v\ge k/M$, so that
$d_{ij}\ge(r_i+r_j)v$ suffices to pay the large endpoint as
in \eqref{eq:paircharge} and at least $f(1/M)$ per unit of
$(1-v^2)r_j$ at the small endpoint. Central edges still have $v=1$.

Multiply by the products of weights and sum over unordered pairs.
The coefficient of $w_i r_i$ at a large site is at least
$H+E_i+h_k(H-k-E_i)\ge H+D_M$. It is strictly larger if
$E_i>0$, or if any incident $v<1$ off the diagonal. The remaining
possibility has $E_i=H-k>0$. At a small site the coefficient
is at least
$H+E_i+f(1/M)(H-\sigma-E_i)>H+D_M$.
This contradicts \eqref{eq:mass}, because
$(H+D_M)P=H^2\delta$.
\end{proof}

\paragraph{No active acute triangle.}
Use gap one, so $P=m$. Each site is excluded by some maximum
lighter side since $r_i<1$. Its weight $k$ is at least one by
the gap. As $k\le m$, the partition $(m,m+1-k,k)$ is a triangle.
It cannot be acute, so $k^2+(m+1-k)^2\le m^2$. In particular
$k\ge c>1$, where $c$ is the smaller root in $k$ and
$m=c+1/(2(c-1))$. A site of weight $m$ could not be excluded,
since this would leave a subset of weight one. Every noncentral
site belongs to some maximum lighter side by Lemma~\ref{l:gradient},
so $c\le k\le m-c$. Hence $u=c-1\le(\sqrt3-1)/2$.
The function $G$ is increasing in $M\ge m$ and concave in $k$.
At $M=m$ the values of $8u^2G$ at the two endpoints are
\[
 (1+u)(1-4u^3-4u^2),\qquad
 1-4u^4-6u^3-2u^2 ,
\]
both positive in this interval. Lemma~\ref{l:row} applies.

\paragraph{The large-parameter range.}
Use Lemma~\ref{l:classification} and the units in which $c=1$.
If there is no heavy site, then $a\ge b\ge2$ and every large
weight lies in $[1,a-1]$. Put $t=a-b$, so $0\le t<1/4$.
We prove \eqref{eq:criterion} for $a\ge2.244$.
Set
\[
 h=2a-t+1=2H,\quad N=4a^2(a-t)^2,\quad
 B=((2a-t)^2-1)(1-t^2).
\]
Then $P^2=N/B$. By monotonicity in $M$ and concavity in $k$
it suffices to check $G(k,P)>0$ at the endpoints.
For $a\ge2.267$ take $k=1,a-1$. For $2.244\le a\le2.267$
use $k=1,(a+t)/2$, by \eqref{eq:five}.
Here and below decimals in inequalities are exact rationals.

For reproducibility, \code{five.py} checks the signs by expanding
\[
 (2hN-kh^2B)^2-(h-2k)^4NB
\]
after $a=A+x$, $t=(j+(j+1)y)/(4n(1+y))$. Clear $(1+y)$
to the degree in $t$. For $A=2.267,n=8$ and $A=2.244,n=4$,
respectively, and each $j=0,\ldots,n-1$, all coefficients
are nonnegative and the constant is positive. The first
parenthesis is positive by continuity and its sign at $x=t=0$.
This proves the claim, including the possible ties with nonacute
groupings.

\subsection{The five large sites}\label{s:five}
It remains to treat $2\le b\le a\le2.244$. Use \eqref{eq:five}.
Let $(\alpha,\beta,\gamma)=\nabla\Phi(a,b,1)$ and $s=(a+b)/2$.
Here $P>a$ and there is no nonacute tie. The small radii equal
$\alpha$, and any two large sites obey
\begin{equation}\label{eq:correlated}
 r_i\ge\gamma,\qquad r_i+r_j\ge\beta+\gamma .
\end{equation}
Indeed each active grouping assigns the smallest derivative to
only one site. Put $K=b/2+t$. Since $b\ge2$ we have $0\le t<\sqrt5-2<.24$.
By \eqref{eq:five}, $u_2\ge u_3\ge b/2$, so $u_1\le a-\sigma-b/2\le K$.
Any two large weights together with all small weights sum to at most $a$.

The mass bound and $d_{ij}\ge(r_i+r_j)v_{ij}$ imply
\begin{equation}\label{eq:rows}
 \sum_i w_i r_i\left[
 E_i+\sum_{j\ne i}w_j(1-v_{ij}^2) f(v_{ij})-D_M\right]\le0 .
\end{equation}
Set $D=H^2/P-H$, $c_0=.41$, $Y=.64$,
$x=(k+1)/(2P)$, $X=(K+1)/(2P)$.
We give the scalar checks used in the proof together. Put
\[
 g=\gamma/P,\quad e=\beta/P,\quad R=(e+g)/2,\quad U=H-k.
\]
The first part of \code{five.py} verifies
\begin{align}
 &P<2.4,\quad D<.54,\quad
           2f(1/P)-D/(H-t)>c_0 .\label{eq:fivechecks}\\
 &U f(x)>D\qquad (.21\le t\le.24).\label{eq:easyfive}
\end{align}
For $0\le t\le.21$ put
\begin{align*}
 \lambda&=\min\left\{
 \frac{1.18aR}{1-R},
 \frac{1.18ag}{1-g}\left(1+\frac{P^2}{2}(1-g/e)\right),
 \frac1{Y+X}-.59\right\},\\
 d&=\min\{c_0-\lambda,f(1/P)\}.
\end{align*}
The remaining checks on this interval are
\begin{align}
 &U f(Y)-K(1-x)(Y-x)/(1+Y)>D,\qquad
   0<\lambda\le.4,\label{eq:oneclose}\\
 &2x(1-x)+d(U-2+2x^2)+\lambda/(aP^2)>D.\label{eq:twoclose}
\end{align}
For all three tests involving $k$ it suffices to take $k=1,K$
by concavity. The code uses interval arithmetic in $b,t$ with
$s=b+t/2$, $z=1/(2s)$, $q=\sqrt{1-z^2}$ and $h=\sqrt{1-t^2}$.
The following rearrangements avoid cancellation.
\begin{align*}
 P&=s(1-z^2t^2)/(qh),\\
 D&=(1+z)(q-z/(1+q))/2
       -(H^2/P)t^2(1/(1+h)-z^2)/h,\\
 B&=(4s^2-1)(1-t^2),\qquad
 g=(1-4s^2t^2)/B,\qquad e=1/b-2b(1+2st)/B .
\end{align*}

\paragraph{Splitting the rows.}
In a small row the sum of $w_j(1-v_{ij}^2)$ over large neighbors
is at least $H-\sigma-E_i$. Pay $D_M$ from those edges at rate
$D_M/(H-t)$, and from $E_i$ at the same rate. This rate is at
most $.54/2.26<.24$, whereas $f(1/M)> .26$. Since small radii
dominate the large ones, the remaining small-to-large contribution
can be transferred to the corresponding large row. A mixed
edge there now has rate at least $2f(1/M)-D_M/(H-t)>c_0$.
Indeed its derivative in $M$ is
$H^2/(M^2(H-t))-2/(M+1)^2>0$.
Reserve $.59 E_i$ in every row for later use.
In a large row the remaining $c_0 E_i$ and the off-diagonal
terms distribute total weight $U$, with rates at least $c_0$
except possibly on large-to-large edges.

For the next estimates first use $M=P$ in the scalar bounds,
then restore the error as below. Every large-to-large edge at our
row has $v\ge (k+1)/(2M)$ by \eqref{eq:angular} and concavity of
sine. Since $f(X)<c_0$, \eqref{eq:easyfive} handles $t\ge.21$.
Otherwise take the two smallest large-to-large edge parameters
$v_1\le v_2$ with neighboring weights $j,l$.
If $v_2\ge Y$, the loss relative to rate $f(Y)$ is at most
$K(1-x)(Y-x)/(1+Y)$, by the identity
$(1-v^2)(f(Y)-f(v))=(1-v)(Y-v)/(1+Y)$.
Use \eqref{eq:oneclose}.

Suppose $v_2<Y$ and write
\[
 p=U-j(1-v_1^2)-l(1-v_2^2)\ge0.
\]
The third smallest large-to-large parameter is at least
$\sqrt{1-U/3}>.64$ since $U\le1.744$. If $p\ge.51$ then
$U\ge .51+2(1-Y^2)>1.69$, and the row receives at least
$(U-.51)f(1/P)+.39\cdot.51>1.18/3.4+.39\cdot.51>.545>.54>D$.
For $p<.51$ each remaining large-to-large parameter exceeds $.7$,
so all remaining rates are at least $c_0$.
On $x\le v\le Y$ the quantity $Q(v)=(1-v^2)(f(v)-d)$ satisfies
$Q(v)\ge Q(x)\ge0$. Indeed
\[
 Q(v)-Q(x)=(v-x)(1-(1-d)(v+x))
\]
and $d\ge1-1/(Y+X)$ by the choice of $\lambda$ and
$Y+X\le1+1/P$. Using $j,l\ge1$ and $c_0-d\ge\lambda$,
the row contribution after paying $D$ and reserving $.59E_i$
is at least
\[
 2x(1-x)+d(U-2+2x^2)+\lambda p-D
 >\lambda\left(p-\frac1{aP^2}\right).
\]

For the true $M=P+\Delta$, write $x_M=(k+1)/(2M)$.
Since $k+1\le a<P$ and $P\le M\le H$, we have
\[
 D-D_M=\frac{H^2\Delta}{PM}\ge\Delta,\qquad
 0\le x-x_M=\frac{(k+1)\Delta}{2PM}\le\frac{\Delta}4.
\]
On $[x_M,x]$ the inequality $Q'\le1$
gives $Q(v)\ge Q(x)-(x-x_M)$. Thus
\[
 jQ(v_1)+lQ(v_2)\ge2Q(x)-(j+l)(x-x_M)
                        \ge 2Q(x)-a\Delta/4.
\]
Here only $Q(x)$ needs to be nonnegative. Replacing $P^{-2}$ by $M^{-2}$ costs
at most $2\lambda\Delta/(aP^3)\le.05\Delta$.
The combined loss is at most $(2.244/4+.05)\Delta<\Delta$. In the preceding easier cases
the loss is at most $\max(K,U)\Delta/4$ by the same derivative
bound or $f'\le1$. Thus every large row is strictly positive
after the reservation, except possibly in the two-close-edge
case where it strictly exceeds
$\lambda(p-1/(aM^2))$.

\paragraph{Paying a shortfall from the complementary sites.}
Consider such a row with $p<1/(aM^2)$, and let $I$ consist of
its site and its two close neighbors. The complement $J$ has
two large sites of weights $m,n$ and edge parameter $v$.
Put $w=w(I)$, $Z=jv_1^2+lv_2^2=w-H+p$. Subtract the two
weighted sums of $E_i$ on $J$ and $I$. Cross terms cancel, giving
\[
 \sum_{q\in J} w_qE_q\ge
 2\left(H(w-H)+mnv^2-kZ-jl v_{jl}^2\right).
\]
The sum of the half angles is below $\pi/2$ since $v_2<.64$.
The triangle inequality for angles and Cauchy--Schwarz give
\[
 jl v_{jl}^2\le
 jl(v_1\sqrt{1-v_2^2}+v_2\sqrt{1-v_1^2})^2
 \le Z(j+l-Z).
\]
Since $w=k+j+l$ and $Z=w-H+p$,
\[
 H(w-H)-kZ-Z(j+l-Z)=-(2H-w)p+p^2 .
\]
Using $mn\ge1$ and $2H-w=w(J)\le a$ yields
\begin{equation}\label{eq:complement}
                  \sum_{q\in J} w_q E_q\ge2(v^2-ap+p^2).
\end{equation}

Put $z$ equal to the smaller large radius in $J$, divided by $P$.
If $z<R$, the ratio of smaller to larger radius is at most
$\rho=z/(e+g-z)$ by \eqref{eq:correlated}.
Write $\rho_0$ for the actual ratio and $u=1/M$.
The cosine at the smaller-radius endpoint satisfies
\[
 \rho_0-1+2v^2\ \ge\ u\sqrt{(1-\rho_0)^2+4\rho_0 v^2}.
\]
The nonnegative left side selects the larger root after
squaring. Using $\rho_0\le\rho$ gives
\[
 v^2\ge\frac{1-\rho(1-u^2)+u\sqrt{1-\rho^2(1-u^2)}}2
       \ge u^2+(1-\rho)/2 .
\]
The first expression is decreasing and concave in $\rho$, and
the second bound follows from its endpoint values and $u\le1/2$.

For deficit row $i$ use from each $q\in J$ the fraction
$w_ir_i/(P-w_qr_q)$ of its reserved amount $.59w_qr_q E_q$.
For fixed $q$ these fractions sum to at most one, since
all requesting rows have $i\ne q$ and their numerators sum
to at most $P-w_qr_q$. Put
$z'=\min(z,R)$. We have $r_q/(P-w_qr_q)\ge z'/(1-z')$
for every $q\in J$. For a small site this follows from
$g\le1/15$, $4e+g\le1$ by Euler's identity, $R\le.15$ and
$\alpha/P\ge1/(2H)\ge1/5.488>.15/.85$.
Thus per unit of $w_ir_i$, \eqref{eq:complement} supplies at least
\[
 1.18\,\frac{z'}{1-z'}(v^2-ap)\ \ge\
                \lambda\left(\frac1{aM^2}-p\right).
\]
For the last inequality put $C=M^{-2}-ap>0$. On $g\le z\le R$
multiply by $1-z$ and replace $v^2-ap$ by
$C+(1-z/(e+g-z))/2$. The resulting left side has second
derivative $-1.18(e+g)^2/(e+g-z)^3$, and the right side
is affine. At $R$ use the first bound on $\lambda$,
and at $g$ the second with $C\le P^{-2}$. For $z\ge R$ use
$v^2\ge M^{-2}$ directly. This settles every shortfall and
contradicts \eqref{eq:rows}.

\section{Reduction to one heavy site and no small weights}\label{s:heavy}

Suppose there is a heavy site. Use the notation $(a,b,1)$,
$\sigma$ of Lemma~\ref{l:classification} and
$(\alpha,\beta,\gamma)=\nabla\Phi(a,b,1)$. All active groupings
are acute. In particular $P=a\alpha+b\beta+\gamma$.
We first eliminate $\sigma>0$. Then $a>b$.

\paragraph{Three large sites.}
Let $I$ consist of these sites and add any one small site $s$.
By Lemma~\ref{l:gradient}, $r_s=\alpha$ and
\[
 \sum_{i\in I}w_ir_i\ge b(\alpha+\beta)+\gamma,\qquad
 \sum_{i\in I}w_i\ge2b+1 .
\]
Indeed in each grouping the three weights are $a-\sigma,b,1$,
in their assigned order. This argument allows all tied assignments
of the minimal group. By \eqref{eq:angular} and the endpoint average
in Lemma~\ref{l:row},
\[
 Md_{ij}\ge w_ir_i+w_jr_j,\qquad
 Md_{si}\ge w_i(\alpha+r_i)\quad(i,j\in I,\ i\ne j).
\]
Thus $M$ times the sum of the six distances is at least
$b(5\alpha+3\beta)+3\gamma+\alpha$. In excess of $4P$ this is
\[
 b(\alpha-\beta)+(\alpha-\gamma)-4(a-b)\alpha
 \ge (b+1)(\alpha-\beta)-4(a-b)\alpha>0 .
\]
For the last step, putting $D=a^2-b^2$,
\[
 b(1-\beta/\alpha)=(a-b)\frac{(a+b)^2-1}{1+D}>2b^2(a-b).
\]
Indeed $(a+b)^2-1-2b^2(1+D)=2b(a-b)+(2b^2-1)(1-D)>0$.
This contradicts \eqref{eq:mass} with equal masses.

\paragraph{At least four large sites.}
Let $k$ be the heavy site and $j$ a site of largest radius among
the other large sites. For this paragraph only put
\begin{align*}
 z&=1/b,\quad D=a^2-b^2,\quad L=M/b,\quad
 X=br_k/P,\quad Y=br_j/P,\\
 p&=b\alpha/P,\quad q=b\beta/P,\quad R=\gamma/P .
\end{align*}
We have $a\ge2$, so $z^2(4-D)\le1$, $0<z\le1/\sqrt3$,
$0<D<1$, $1\le L\le(\sqrt{1+Dz^2}+1+z)/2<1.4$.
Differentiation gives
\begin{align*}
 K&=4-z^2(1-D)^2,\qquad F=(2-z^2(1-D))/K,\\
 p&=(1+D)F/\sqrt{1+Dz^2},\qquad q=(1-D)F,\qquad
 R=z^2(1-D^2)/K .
\end{align*}
In any active grouping the heavy derivative is $\alpha$ or $\beta$.
Among any three of the remaining large sites at most one receives
$\gamma$, and the rest receive the other large derivative.
Taking the common average gives
\[
 q\le X\le p,\qquad
 Y_0(X)=\big(2(p+q-X)+R/z\big)/3\le Y\le p .
\]

For a small site $s$ put $f_L(x,y)=x+\sqrt{L^2y^2-(L^2-1)x^2}$.
The three distances $d_{ks},d_{kj},d_{sj}$, divided by $\delta$,
are bounded below respectively by
\[
 A=f_L(X,p),\qquad B=f_L(X,Y),\qquad
 C=zY+\sqrt{L^2p^2-(L^2-z^2)Y^2}.
\]
These are the larger roots from \eqref{eq:angular} using the
weight bounds $b,b,1$ at the relevant endpoints. For example,
$D_{kj}=d_{kj}/\delta$ satisfies
\[
 D_{kj}^2-2XD_{kj}+L^2(X^2-Y^2)\ge0,\qquad
 D_{kj}^2>L^2(X^2-Y^2).
\]
The second inequality follows from the strict positivity of the
other endpoint cosine. It excludes the smaller-root branch
when both roots are positive, since the square of the smaller
root is at most their product. If the product is nonpositive,
$D_{kj}>0$ suffices. The same argument applies to the other
two edges. We now check where the roots are real.

First use only the edge $ks$. Since $X\le p$ its root is real
and $A$ increases weakly with $L$. Thus
$A_0(X):=f_{L_0}(X,p)\le A\le1$ for $L_0=P/b$,
using $d_{ks}\le\delta$. Substitution gives
\[
 1-R-q=(1+D)F,\qquad L_0^2-1=z^2(1+D)^2/K\le z^2 ,
\]
since $K-(1+D)^2=(1-D)(3+D-z^2(1-D))\ge0$.
Hence $A_0(q)=1-R$, $A_0(p)=2p$ and
$A_0'(X)\ge A_0'(p)=2-L_0^2\ge1-z^2$. We can therefore
restrict to the quadrilateral
\[
 q\le X\le X_*:=\min(p,q+R/(1-z^2)),\qquad Y_0(X)\le Y\le p.
\]
We keep the entire interval even if $A_0(X_*)>1$.
The formulas give $0\le R/z\le q\le p$, so $0\le Y_0(X)\le p$
and the root in $C$ is real. For $B$, \code{fixed.py} verifies
positive radicand at both lower vertices for both endpoint
values of $L$. The radicand is affine in $L^2$, so this holds
there for intermediate $L$ as well. At the upper vertices use
$X\le Y=p$. For each fixed $L$ the domain
$LY\ge\sqrt{L^2-1}\,X$ is convex and hence contains the entire
quadrilateral.

Now apply \eqref{eq:mass} with masses $3,2,1$ at $k,s,j$ to get
\begin{equation}\label{eq:threebound}
                         6A+3B+2C\le9 .
\end{equation}
For fixed $L$ the left side with $A$ replaced by $A_0$ is
concave on this quadrilateral, since the square root
of $u^2-v^2$ is concave on $u\ge|v|$. At $Y=p$ we have
$A_0,B\ge1-R$, $C=2zp$ and
\[
 \frac{4zp}{R}=\frac{4(2-z^2(1-D))}
 {z(1-D)\sqrt{1+Dz^2}}\ge10
\]
by $z\le1/\sqrt3$. This contradicts \eqref{eq:threebound}.
At $Y=Y_0(X)$ the radicands in $B,C$ are affine in $L^2$,
so again by concavity we need only check $L=1$ and
$L=(\sqrt{1+Dz^2}+1+z)/2$. The program verifies the strict
reverse inequality at $q,X_*$ by subdivision of $z,D$ alone,
using upper bounds $R$ and $(1-2p)_+$ for $1-A_0$
at the two endpoints. The second bound follows from
$A_0'\ge1-z^2$ if $X_*<p$. This eliminates all small weights.

\subsection{Notation for the remaining cases}\label{s:basic}
There are now at least four sites and no small ones.
Write $a$ for the actual weight of the heavy site, $b$ for the
sum in the other nonminimal group. From here on \emph{either}
ordering of $a,b$ is allowed. There are at least three other
sites, called light sites, with weights $k_i\ge1$. Set
\[
 n=b+1=\sum_i k_i,\quad q=a^2-b^2,\quad
 d=n-a,\quad P=\Phi(a,b,1).
\]
Then $b\ge2$ and $-1<q<1$. The heavy site stays alone in every
active grouping. Divide all distances, radii and prices by
$\beta=\partial_b\Phi(a,b,1)>0$.
We reuse $r_i,d_{ij},\delta$ in these units. The ratio $M$,
the target $P$ and the weights remain unchanged.
Write $hE$ for the heavy site with $|E|=1$. Lemma~\ref{l:gradient}
and the secant ratios give
\begin{equation}\label{eq:ht}
 h=\frac{(1+q)b}{(1-q)a},\qquad
 t=\frac{(1+q)b}{2b^2+q-1},\qquad
 t\le r_i\le1,\qquad \sum_i k_i r_i=R=b+t .
\end{equation}
In each active grouping all light radii except one are one before
averaging, and the exceptional radius $t$ is assigned to a site
of weight one. Every $k_i>1$ thus forces $r_i=1$.
Define
\begin{align}
 x_i&=1+\ip{E}{e_i},\qquad D_i=1-r_i,\qquad z_i=r_ix_i,
       \qquad s=d-\sum_i k_i x_i\ge0, \label{eq:x}\\
 1+\eps&=(ah+R)/P-h,\qquad
 \delta=(ah+R)/M<h+1+\eps .\label{eq:eps}
\end{align}
Here $s\ge0$ is balance in direction $E$. In these new units
\eqref{eq:scale} becomes
\[
 L_w=ah+R=P/\beta,\qquad \delta=P/(M\beta),\qquad
              (M/P)\delta=h+1+\eps .
\]
Writing $g=1/P$ gives
\begin{equation}\label{eq:ge}
 bg=\sqrt{1-(1+q)^2/(4a^2)},\qquad
 ag=\sqrt{1-(1-q)^2/(4b^2)},\qquad
 \eps=tg-h(1-ag)-(1-bg).
\end{equation}
In particular $1+\eps\ge1$. Indeed, put
$\alpha=\partial_a\Phi(a,b,1)$, so $h=\alpha/\beta$.
By \eqref{eq:norm} and the triangle inequality, the directional
derivative along $(1,1,0)$ satisfies
$\alpha+\beta\le\Phi(1,1,0)=1$. Hence
$1+\eps=1/\beta-h=(1-\alpha)/\beta\ge1$.

We distinguish real light distances, their upper truncations
after scaling, and distances in Euclidean comparison models.
Let
\[
 w_{ij}=\min\{(M/P)d_{ij},r_i+r_j\}.
\]
This is a metric on the light sites. The direct scaled edge is
supplemented by paths through a hub at distances $r_i$.
The scaled distances dominate $|r_i-r_j|$, so such paths cannot
be shortened by other scaled edges. For $r_i\le r_j$,
\begin{equation}\label{eq:lightedge}
 w_{ij}\ge
 \max\{g(k_i r_i+k_jr_j),\,
       k_i g r_i+\sqrt{r_j^2-(1-k_i^2g^2)r_i^2}\}.
\end{equation}
The first bound is the weighted endpoint average. The second
comes from the smaller-radius endpoint, with the factor $M/P$
in the radial difference decreased to one. Both survive truncation.

Write $H_i=d(hE,X_i)-h$. If $v_i\ge1+\eps-H_i$,
then for arbitrary light masses $\mu_i\ge0$ of total $N$ and
$V=\sum\mu_i v_i$,
\begin{equation}\label{eq:lightmass}
 \sum_{i<j}\mu_i\mu_j w_{ij}
 \le m V+(N-m)^2(h+1+\eps)/4\qquad(m\ge0).
\end{equation}
Indeed use heavy mass $m$ in \eqref{eq:mass}, multiply by $M/P$,
truncate the light distances and decrease the scaled heavy
distances to their original values. In particular for $m=N$
one obtains $NV$ and for a single pair
$w_{ij}\le(\sqrt{v_i}+\sqrt{v_j})^2$ by optimizing the light
mass ratio. Real lower bounds from \eqref{eq:lightedge} do
not apply to a smaller model edge.

\section{A common Euclidean comparison for four points}\label{s:four}
In a complete $\cat$ metric cone $C$ use
$\ip{f}{v}=(|f|^2+|v|^2-d(f,v)^2)/2$ with $|\cdot|$ the
distance to the vertex. For a list $f$ and nonnegative $t_i$ put
\[
 R_f(t)=\sup_{|v|\le1}\sum_i t_i\ip{f_i}{v}.
\]
In a Euclidean space this is the norm of the indicated sum.
We call $f$ balanced if $R_f(\one)=0$.
The quantity $R_f$ also gives a variance formula. For probabilities
$p_i$,
\begin{equation}\label{eq:conevar}
 \min_z\sum_i p_i d(f_i,z)^2=\sum_i p_i|f_i|^2-R_f(p)^2 .
\end{equation}
Indeed one first minimizes on each ray and then takes the
infimum over rays. Thus an upper bound for all the supports,
with lengths unchanged, gives a lower bound for every variance.
We will use this observation on a fixed list and all its
radial rescalings.

\begin{theorem}\label{t:four}
For a balanced list of at most four vectors $f_i$ in a complete
CAT(0) metric cone there are Euclidean vectors $F_i$ with
\begin{equation}\label{e:common}
 |F_i|=|f_i|,\qquad \sum_i F_i=0,\qquad
 R_f(t)\le\left|\sum_i t_iF_i\right|
                         \quad\text{for all }t_i\ge0 .
\end{equation}
\end{theorem}

The last inequality is equivalent to the following condition.
For each $v$ one can find $V$ with $|V|\le |v|$ and
$\ip{F_i}{V}\ge\ip{f_i}{v}$ for all $i$. Indeed apply separation
to the compact convex image of the ball of radius $|v|$ under
$V\mapsto(\ip{F_i}{V})_i$, plus the negative orthant.
Only nonnegative functionals have finite supremum on that set.

\subsection{Radial splitting and three vectors}
We recall two elementary facts about CAT(0) cones
(see \cite[Chapters II.3 and II.9]{BH} for tangent cones and angles). At a unit vector $w$ there is a
length-preserving map into the tangent cone
$\R\times C'$ sending
\[
 f_i\longmapsto(c_i,f_i'),\qquad c_i=\ip{w}{f_i}.
\]
It is the velocity of the germ $\gamma_i(t)=w+t f_i$
constructed in the individual flat sector, as in
Lemma~\ref{lem:transverse}. For opposite directions use the
line through the vertex. Zero transverse components are
mapped to zero without assigning an angle. The map is
nonexpanding. Indeed $d(\gamma_i(t),tf_i)=1$ for all $t\ge0$.
The distance of two such rays at time $t$ is convex in $t$,
vanishes at zero, and divided by $t$ tends to $d(f_i,f_j)$
at infinity. Thus all inner products
can only increase, including with any test vector.

If $R_f(s)>0$ it is attained at a unit $w$, since minimizing
$\sum s_i d(f_i,z)^2$ gives a nonzero minimizer in that direction.
For this splitting $\sum s_i c_i=R_f(s)$ and $R_{f'}(s)=0$.
For example, put $b=R_f(s)/\sum s_i$. The minimizer is $bw$.
Its logarithms to $f_i$ have components $(c_i-b,f_i')$, with
the same angular tangent identified by rescaling. First variation
in transverse directions proves balance. If $R_f(s)=0$ we may
use a dummy zero coordinate, keeping the whole original cone
as transverse factor.

\begin{lemma}\label{l:three}
For at most three cone vectors $v_k$ and specified $s\ge0$,
there are Euclidean $W_k$ of the same lengths with
\[
       R_v(t)\le\left|\sum_k t_k W_k\right|\quad(t\ge0),
 \qquad R_v(s)=\left|\sum_k s_k W_k\right|.
\]
\end{lemma}
\begin{proof}
First take positive $s$ and $R_v(s)=0$. Put $g_k=s_kv_k$ and
pad to length three with zeros. Testing the sum of two vectors
in their sector gives $|g_i+g_j|\le|g_k|$ for complementary
indices. Here the norm of a pair sum is exactly the support
supremum for that pair, by the angular triangle inequality.
The lengths thus form a triangle. Take Euclidean vectors $G_i$
of these lengths summing to zero. Then
$|g_i+g_j|\le|G_i+G_j|$ implies
$\ip{g_i}{g_j}\le\ip{G_i}{G_j}$. For any test $t$, subtract
$\min_k(t_k/s_k)$ times $s$. This can only increase $R_v(t)$
and does not affect the Euclidean sum for $W_i=G_i/s_i$.
There remain at most two terms, so the pair comparison suffices.

For $R_v(s)>0$ apply radial splitting in the maximizing direction
and the preceding result to the transverse list. Adding back the
real components gives equality at $s$. For other tests, use
nonexpansion and the Euclidean product rule for the support
supremum, obtained by optimizing the two component lengths.
Pass to general $s$ by approximation and compactness of the
Gram matrices.
\end{proof}

\subsection{A two-dimensional space of Gram matrices}
\begin{proof}[Proof of Theorem~\ref{t:four}]
Pad to length four by zeros. In the affine space
\[
   G=G^\top,\qquad G_{ii}=|f_i|^2,\qquad G\one=0
\]
we seek $t^\top Gt\ge R_f(t)^2$ for each $t\ge0$.
These inequalities imply positive semidefiniteness by adding
a multiple of $\one$ to an arbitrary real vector. The space
has dimension two, since the four row-sum equations on the
six off-diagonal entries are independent. By Helly's theorem
it suffices to solve every three tests. For the infinite family
one first includes all pair tests $t=e_i+e_j$, which bound
the off-diagonal entries below and hence above by the row sums.
The finite intersection property then applies on a compact set.

For a family of at most three tests, Farkas' lemma reduces
feasibility to the following implication. Write the test vectors
as columns of a matrix $(\lambda_{ik})$, absorbing square roots
of nonnegative multipliers into the columns. Denote its rows
by $\lambda_i$. Suppose
\[
 \lambda_i\cdot\lambda_j=x_i+x_j\quad(i\ne j),
 \qquad d_i=|\lambda_i|^2-2x_i .
\]
Then we need
\begin{equation}\label{e:farkas}
             \sum_k R_f(\lambda_{\cdot k})^2
                        \le \sum_i d_i |f_i|^2 .
\end{equation}
Indeed the condition says precisely that the combined test
matrix is diagonal plus $x\one^\top+\one x^\top$, the orthogonal
complement of the variations of $G$. Its pairing with $G$
is the right side of \eqref{e:farkas}. By optimizing radially
in each column, it suffices to show for every list $v_k$ in
the cone that
\begin{equation}\label{e:bilinear}
  2\sum_{i,k}\lambda_{ik}\ip{f_i}{v_k}
       \le \sum_i d_i|f_i|^2+\sum_k |v_k|^2 .
\end{equation}
Since $|\lambda_i-\lambda_j|^2=d_i+d_j$, at most one $d_i$
is negative.

\paragraph{Nonnegative diagonal.}
For all $d_i>0$ put $D=\sum_i1/d_i$,
$s=D^{-1}\sum_i\lambda_i/d_i$, and $u_i=\lambda_i-s$.
Then $u_i\cdot u_j=d_i\one_{i=j}-1/D$, by expanding the
squared differences and using $\sum u_i/d_i=0$.
The Gram matrix of $u_i/\sqrt{d_i}$ is an orthogonal projection.
If some $d_j=0$, take $s=\lambda_j$ instead. The $u_i$ for
zero entries vanish and the remaining normalized vectors are
orthonormal. In both cases $s\ge0$ and
\begin{equation}\label{e:bessel}
                  \sum_{d_i>0}\frac{u_i u_i^\top}{d_i}
                                     \preceq I
\end{equation}
with the $u_i$ written as column vectors here.

Split along a maximizer for $R_v(s)$ as above, writing
$v_k\mapsto(b_k,V'_k)$ and $f_i\mapsto(c_i,F'_i)$.
In the zero case all real coordinates are zero. Apply
Lemma~\ref{l:three} to $V'_k$ at $s$ to obtain $W'_k$ and
set $W_k=(b_k,W'_k)$. Thus
$\sum s_kW_k=(R_v(s),0)$. For each $F'_i$ choose its
Euclidean witness by separation as after \eqref{e:common}.
All $\lambda_{ik}$ are nonnegative. Since $\sum c_i\le0$
by the original balance, we get
\[
  \sum_{i,k}\lambda_{ik}\ip{f_i}{v_k}
    \le\sum_i |f_i|\left|\sum_k u_{ik} W_k\right|.
\]
Indeed after the comparison, the common part contributes
$R_v(s)\sum_i c_i\le0$, so only the centered terms remain.
Young's inequality and \eqref{e:bessel} now imply
\eqref{e:bilinear}.

\paragraph{One negative entry.}
Write $d_1=-a<0$. For $i>1$ put $u_i=\lambda_i-\lambda_1$.
Then $u_i\cdot u_j=d_i\one_{i=j}-a$. The augmented vectors
$(u_i,\sqrt a)$ are orthogonal with squared lengths $d_i$.
Consequently for any Euclidean $W_k$ and $P$,
\begin{equation}\label{e:aug}
  \sum_{i>1}\frac{|\sum_k u_{ik}W_k+P|^2}{d_i}
                   \le \sum_k|W_k|^2+|P|^2/a .
\end{equation}

Split now at a maximizer for the nonnegative combination
of the $v_k$ with coefficients $\lambda_{1k}$ together
with $f_1$ of coefficient $a$. Write $b$ for its support
supremum. In the same notation, including the zero convention,
\[
 \sum_k\lambda_{1k} b_k+a c_1=b,\qquad
 \sum_k\lambda_{1k}\ip{V'_k}{Z}
                          +a\ip{F'_1}{Z}\le0
                       \quad\text{for every transverse }Z.
\]
Apply Lemma~\ref{l:three} to the at most three $V'_k$ at
$\lambda_1$ and put $W_k=(b_k,W'_k)$. Then
\[
 P=\sum_k\lambda_{1k}W_k-(b,0),\qquad
 |P|^2=a^2 c_1^2+R_{V'}(\lambda_1)^2\le a^2|f_1|^2 .
\]
For the first row, take $Z=F'_1$ in transverse balance to get
\[
           \sum_k\lambda_{1k}\ip{f_1}{v_k}-bc_1
                         \le -a|f_1|^2 .
\]
For $i>1$ the individual Euclidean witness gives
\[
        \sum_k\lambda_{ik}\ip{f_i}{v_k}-bc_i
                \le |f_i|\left|\sum_k u_{ik} W_k+P\right|.
\]
Since $b\sum_i c_i\le0$, summing, doubling and applying
Young's inequality and \eqref{e:aug} gives
\[
 2\sum_{i,k}\lambda_{ik}\ip{f_i}{v_k}
  \le -2a|f_1|^2+\sum_{i>1} d_i|f_i|^2
                      +\sum_k|v_k|^2+a|f_1|^2 .
\]
This is \eqref{e:bilinear} and completes the proof.
\end{proof}

\subsection{Allowing one length to increase}

For a list $f$ call a Gram matrix $G$ admissible if it has diagonal
$|f_i|^2$ and
\[
                  t^\top Gt\ge R_f(t)^2\quad(t\ge0).
\]
Here and below a Gram matrix is positive semidefinite. Its
off-diagonal entries satisfy $G_{ij}\ge\ip{f_i}{f_j}$ by the
two-vector test. The set of admissible matrices is compact and
convex. It is always nonempty, since parallel vectors suffice.

\begin{lemma}\label{l:contact}
For a list $g$ of at most four vectors and any $s\ge0$ an admissible
matrix can be chosen with $s^\top Gs=R_g(s)^2$. When $s=\one$,
write $G$ as the Gram matrix of $Y_i$ and put $P=\sum_iY_i$.
Given any finite list $z_k$ one can additionally find Euclidean
$Z_k$ of lengths $|z_k|$ satisfying
\[
 \ip{Y_i}{Z_k}\ge\ip{g_i}{z_k},\qquad
 \sum_k t_k\ip{P}{Z_k}\le |P| R_z(t)\quad(t\ge0).
\]
\end{lemma}
\begin{proof}
For $s>0$ apply radial splitting to the combination with
coefficients $s_i$. Apply Theorem~\ref{t:four} to the balanced
transverse list multiplied by $s_i$, divide the images by $s_i$,
and restore the radial coordinates. Approximation proves the
first assertion for all $s$. For $s=\one$ choose the witnesses
for the transverse parts of the $z_k$ by separation and complete
their lengths in extra orthogonal dimensions. Keep their radial
coordinates unchanged. If $P\ne0$, it is purely radial and
$\ip{P}{Z_k}=|P|\ip{w}{z_k}$ for the splitting direction $w$.
If $P=0$ the last inequality holds trivially.
\end{proof}

\begin{theorem}\label{t:flex}
Let $(f_i)_{i\in I\cup J}$ be a finite balanced list in a complete
$\cat$ cone, with $|I|\le4$ and $I\cap J=\varnothing$. There are
Euclidean $F_i$ for $i\in I$ with $|F_i|=|f_i|$ such that
\begin{equation}\label{e:group}
 R_f(t)\le \left|\sum_{i\in I}(t_i-t_0)F_i\right|
 \quad\text{if }t\ge0\text{ and }t_j=t_0\ge0\ (j\in J).
\end{equation}
In particular, for $J=\{0\}$ put $F_0=-\sum_{i\in I}F_i$.
Then $|F_0|\ge|f_0|$, the support inequalities
in \eqref{e:common} hold for every nonnegative test vector, and
$\ip{F_i}{F_j}\ge\ip{f_i}{f_j}$ for every distinct pair.
\end{theorem}
\begin{proof}
The empty $I$ case follows from balance. For nonempty $I$, seek
a symmetric matrix $H$ on $I$ with the given diagonal and
$u^\top Hu\ge R_f(t)^2$, where $u_i=t_i-t_0$. Every real $u$
arises this way, so the inequalities imply positive semidefiniteness.
The tests $u=e_i\pm e_j$ bound the off-diagonal entries on both
sides. Compactness therefore reduces the problem to finite systems.

Write a finite family of tests as columns $\lambda_{\cdot k}$,
absorbing square roots of nonnegative multipliers as before.
The common row on $J$ is $\lambda_0$, and $u_i=\lambda_i-\lambda_0$
for $i\in I$. If $J$ is empty, retain the separate row of chosen
values $t_0$. By Farkas' lemma we need only consider mutually
orthogonal $u_i$, since then and only then the combination does
not depend on the unknown off-diagonal entries. The desired bound is
\[
 \sum_k R_f(\lambda_{\cdot k})^2
                 \le\sum_{i\in I}|u_i|^2 |f_i|^2 .
\]
There is no restriction on the number of columns.

Take arbitrary cone vectors $v_k$. Split radially for $R_v(\lambda_0)$,
writing $v_k\mapsto(b_k,z_k)$ and $f_i\mapsto(c_i,g_i)$.
Then $B=\sum_k\lambda_{0k}b_k\ge0$, $\sum_i c_i\le0$ and
$R_z(\lambda_0)=0$. Apply Lemma~\ref{l:contact} to $(g_i)_{i\in I}$
and the $z_k$. The transverse contributions from $j\in J$ have
nonpositive sum by balance of $z$ with weights $\lambda_0$.
Hence
\begin{align*}
 \sum_{i,k}\lambda_{ik}\ip{f_i}{v_k}
 &\le B\sum_i c_i+\sum_{i\in I,k}u_{ik}c_ib_k
          +\sum_{i\in I,k}\lambda_{ik}\ip{Y_i}{Z_k} \\
 &\le \sum_{i\in I,k}u_{ik}
              \ip{(c_i,Y_i)}{(b_k,Z_k)} .
\end{align*}
In the last step the removed term involving $P$ is at most
$|P|R_z(\lambda_0)=0$. This order of operations matters because
$u_{ik}$ can be negative. Orthogonality gives
\[
 \sum_k\left|\sum_{i\in I}u_{ik}(c_i,Y_i)\right|^2
                  =\sum_{i\in I}|u_i|^2 |f_i|^2 .
\]
Young's inequality followed by optimization over the $v_k$ proves
the required bound. For a singleton $J$, the length inequality
follows from the test $e_0$. To compare a mixed pair, use the
two-vector test $e_i+\epsilon e_0$ and let $\epsilon$ decrease to
zero after cancelling the equal constant terms and dividing by
$2\epsilon$.
\end{proof}

\subsection{Comparison on a common sector}

\begin{lemma}\label{l:sector}
Let $f_1,\ldots,f_N$ be balanced in a complete CAT(0) metric
cone. Let $C$ be a closed convex Euclidean cone embedded
isometrically with its vertex at the cone vertex, in finite
dimension. There are vectors $p_i$ in the Euclidean span of $C$
such that
\[
 |p_i|\le |f_i|,\qquad \sum_i p_i=0,\qquad
 p_i\cdot w\ge\ip{f_i}{w}\quad(w\in C).
\]
In particular each $f_i$ in $C$ is fixed.
\end{lemma}
\begin{proof}
On $C$ the function $g_i(w)=\ip{f_i}{w}$ is concave, since
the CAT(0) squared distance inequality cancels against the
Euclidean squared norm identity on every segment in $C$.
It is homogeneous and $|f_i|$-Lipschitz by the cone cosine
rule and the angular triangle inequality. On the Euclidean
span set
\[
 \bar g_i(u)=\sup_{w\in C}\{g_i(w)-|f_i|\,|u-w|\}.
\]
This is a concave homogeneous extension by joint concavity in
$(u,w)$ and the Lipschitz bound. If $z$ is the nearest point in
$C$ to $u$, then $|w-z|\le|w-u|$, so $\bar g_i(u)\le g_i(z)$.
Consequently $\sum_i\bar g_i\le0$. Each $\bar g_i$ is the minimum
of the linear functions in its compact convex set of upper
supports at zero. This follows by separation, or by taking a
supergradient at each $u$ and using homogeneity. The support
vectors have norm at most $|f_i|$. If the sum of these compact
convex sets missed zero, strict separation would give
$\sum_i\bar g_i(u)>0$ in some direction. Select support vectors
summing to zero. Taking $w=f_i$ proves the final assertion.
\end{proof}

\subsection{The two models used below}\label{s:models}

Apply Theorem~\ref{t:four} to $aE,k_0 e_0,k_1 e_1,k_2 e_2$
when there are three light sites. Dividing back by the weights,
we obtain Euclidean unit vectors $E',F_i$ with
$aE'+\sum k_i F_i=0$. Put
\[
 Y_i=1+\ip{E'}{F_i},\qquad C_{ij}=|F_i-F_j|^2,\qquad
 \ell_{ij}(r,s)=\sqrt{(r-s)^2+rs C_{ij}} .
\]
Then $Y_i\ge x_i$, $\sum k_i Y_i=d$, and $\ell_{ij}(r,s)$ is
a lower bound on the real distance at any nonnegative radii $r,s$.
For a pair of light sites and the heavy site, the price at
\emph{all} choices of the three radii is at least the semiperimeter
in this one Euclidean model. Indeed apply \eqref{eq:conevar}
at each choice of probabilities. Fix the Gram matrix first.
For probabilities $p_i$ and radii $\rho_i$ on any sublist,
test \eqref{e:common} with $t_i=p_i\rho_i/k_i$, with the
heavy weight interpreted as $a$ and zero coefficients off
the sublist. Then apply \eqref{eq:variance} and its Euclidean
evaluation. This order of choices will also apply to the
second model below.

With four light sites of weight one, apply Theorem~\ref{t:flex}
with the heavy site as the singleton. Now
\begin{equation}\label{eq:flex}
 aE'+\sum F_i=0,\qquad |F_i|=1,\qquad
 |E'|^2=1+u/a,\quad u=d-\sum Y_i\ge0 .
\end{equation}
The pairwise inner product inequalities still give $Y_i\ge x_i$
and the same light edge comparison. We will account for the
change in the heavy length directly in \eqref{eq:conevar}.

The models do not assert that the actual sites lie in a flat.
In particular the angle bound \eqref{eq:angular} is a lower
bound on the real distances. A model edge may be shorter.

\section{Exchanging two lengths}\label{s:exchange}

A comparison with one Euclidean triangle loses information
when several triangles meet at the heavy site. An inequality
relating the costs before and after a radial change will
recover part of that information. We give the argument for
any homogeneous spectral cone.

Fix a finite list $S$ containing the vertex and put
$D(A)=\delta(S,A)-\delta(S)$. For three points $X_0,X_1,X_2$
of positive radii define
\[
 C_i^*=D(X_i,X_j,X_k)-D(X_j,X_k),\qquad
 F_{i|j}(L)=D(X_i,LX_j)-D(LX_j),
 \qquad\{i,j,k\}=\{0,1,2\}.
\]
Here and below multiplication of a cone point by a scalar means
radial dilation. The price increment of one point is nonincreasing
in the radii of the other points. Indeed the vertex makes it free
to add the nearer point on a ray, and intersecting submodularity
then gives the assertion.

\begin{lemma}\label{l:exchange}
There exist $t_{ij}\ge0$, $t_{ij}+t_{ik}=1$, such that
simultaneously for all $L>1$,
\begin{equation}\label{eq:exchange}
 F_{i|j}(L)\le C_i^*+c_L(t_{ij})F_{k|j}(L),
 \qquad c_L(t)=\frac{Lt}{L-1+t}.
\end{equation}
More precisely the increment of $X_i$ in the presence of
$LX_j,c_L(t_{ij})X_k$ is at most $C_i^*$.
\end{lemma}
\begin{proof}
Let $I_i(y_j,y_k)$ be the increment of $X_i$ in the presence
of $S,X_j/y_j,X_k/y_k$. Theorem~\ref{th:increment} states that the reciprocal of a price
increment is jointly convex in all positive inverse radii,
with $1/0=+\infty$. Thus $\{I_i>C_i^*\}$ is convex even
if $C_i^*=0$, when it is precisely the effective domain
of the reciprocal. The set is open, upward closed in both coordinates,
and does not contain $(1,1)$. Separation gives a nonnegative
normal normalized so that every point in the set satisfies
\[
                  t_{ik}y_j+t_{ij}y_k>1 .
\]
If the set is empty any such normal works. Put $y_j=1/L$ and
$y_k=1/c_L(t_{ij})$ for $t_{ij}>0$. At $t_{ij}=0$ take
$y_k\to\infty$. This proves the increment bound. To remove the
shortened point, use monotonicity on the list containing $X_i$
and convexity on the other list, where the shortened point
costs at most $c_L(t_{ij})F_{k|j}(L)$.
\end{proof}

\begin{corollary}\label{c:threecolumns}
Suppose $C_i^*\le E_i$ and
$f_j\le\max(F_{i|j}(4/3),F_{k|j}(4/3))$.
Put $T_j=E_i+E_k$ and $N_j=(f_j-T_j)_+$. Then
\begin{equation}\label{eq:coupling}
                     \sum_j\frac{N_j}{N_j+4T_j}\le1 ,
\end{equation}
where $0/0$ contributes zero.
\end{corollary}
\begin{proof}
Fix $j$. Write $c_i=c_{4/3}(t_{ij})$ and use the analogous
notation for $k$. Substitution in the two inequalities
\eqref{eq:exchange} gives $(1-c_i c_k)f_j\le T_j$.
If $N_j>0$ then $c_i c_k>0$, and
\[
 \frac1{t_{ij}}+\frac1{t_{kj}}\le2+b_j,\qquad b_j=4T_j/N_j .
\]
Indeed $1/c_i=1+(1/t_{ij}-1)/4$. Multiply by $1/c_k$,
use $1/(c_i c_k)\le1+T_j/N_j$ and discard the nonnegative
cross term. Set $x_j=1/(1+b_j)$ for these columns, and zero
for the others. Cauchy--Schwarz in each row gives
\[
 \sum_{j:N_j>0}(2+b_j)x_j^2\ \ge\
 \sum_i(x_j+x_k)^2=(\textstyle\sum_jx_j)^2+\sum_j x_j^2 .
\]
Zero columns may be omitted in the row inequalities. Hence
$\sum x_j\ge(\sum x_j)^2$, as claimed.
\end{proof}

\subsection{A loss on one of two orientations}

We return to the extremal list of Section~\ref{s:basic}. Always
keep $S=(O,hE)$, even on deleting other points. It costs $h$.
The vertex is free on the full list since it is the median.
Let $D_*$ be the excess of the full price over $h$, so
$D_*<1+\eps$. Radially extending a light point $X_k$ by
$\Delta>0$ costs at least $k_k\Delta/M$ on the full list.
Indeed first variation at $O$ is unchanged, so $O$ remains
a median, and $M$ is maximal for these weights. The same lower
bound holds on any sublist containing $S,X_k$, by submodularity
and the free addition of interior points on the ray.

\begin{lemma}\label{l:orient}
For three specified light points $X_i,X_j,X_k$, there is a
choice of the order of $j,k$ for which, for every $L>1$,
\begin{equation}\label{eq:orient}
 D(X_i,LX_j)\le D_*+(L-1)r_j-\frac{Uw}{U+w},\qquad
 U=D(X_j,X_k)-D(X_j),\quad
 w=(1-1/L)k_kr_k/M .
\end{equation}
\end{lemma}
\begin{proof}
Choose the order with $t_{ij}\le1/2$ for this triple.
Write $d=1-1/L$. By the separating half-space in the
proof of Lemma~\ref{l:exchange}, the increment of $X_i$
at inverse multipliers $(1-d,1+d)$ is at most $C_i^*$.
Consider the increment
\[
 I(t)=D\bigl(X_j/(1-t),X_k/(1+t)\bigr)-D\bigl(X_j/(1-t)\bigr),
                         \qquad -1<t<1 .
\]
It has $I(0)=U$ and convex reciprocal. Shortening $X_j$ and
then extending $X_k$ yields
$I(-s)\ge U+\frac{s}{1-s}k_kr_k/M$ for $0<s<1$.
If $U>0$ and $I(d)>0$, comparison of the two secant slopes
of $1/I$ at zero and passage to $s\downarrow0$ give
$1/I(d)\ge1/U+w/U^2$. Therefore $I(d)\le U-Uw/(U+w)$.
This also holds when $I(d)=0$ or $U=0$, since $I$ is
nonincreasing. Adding the bounds on the two increments to
$D(LX_j)\le D(X_j)+(L-1)r_j$ proves \eqref{eq:orient}.
Here $C_i^*+D(X_j,X_k)$ is the excess for the specified
triple and may be smaller than $D_*$.
\end{proof}

\section{Three light sites}\label{s:three}

We prove that an extremum as in Section~\ref{s:basic} cannot have
three light sites. This is where we use the coupling between all
three columns in \eqref{eq:coupling}. We use the same inequalities
for both orders of $a,b$ and all possible multiplicities of the
unit weight.

\subsection{A bound on each increment}
Use the first model of Section~\ref{s:models}, and write
\[
 D=1+\eps,\qquad
 J_i(c)=\sqrt{h^2+2hc(1-Y_i)+c^2}-h,\qquad
 V_i=D-J_i(r_i).
\]
Here $H_i\ge J_i(r_i)$, where $H_i$ is the real heavy distance
minus $h$. Write $m_{ij}=\ell_{ij}(r_i,r_j)$. For each pair
take $W_{ij}$ to be the maximum of $m_{ij}$ and the two right-hand
bounds in \eqref{eq:lightedge}. Thus $W_{ij}\le w_{ij}$.
Take $S=(O,hE)$ in the exchange lemma, writing $\mathcal D(A)$
for the price over $S$ to distinguish it from the number $D$.

\begin{lemma}\label{l:short}
For distinct $i,j,k$ define
\begin{align}
 E_k&=\tfrac12\bigl(V_i+V_j-\max\{m_{ij},W_{ij}/2\}\bigr),
                                                      \label{eq:shortdel}\\
 U_j&=\max_{i\ne j}
 \pos{r_j-D+\pos{\sqrt{W_{ij}}-\sqrt{V_i}}^2},       \label{eq:shortgain}\\
 f_j&=\tfrac12\pos{U_j+\max_{i\ne j}
   \{J_i(r_i)+J_j(b_j)+\ell_{ij}(r_i,b_j)-2b_j\}},
 \qquad b_j=4r_j/3 .                                \label{eq:shortf}
\end{align}
These $E_i,f_j$ satisfy the hypotheses of Corollary~\ref{c:threecolumns}.
\end{lemma}
\begin{proof}
The model semiperimeter gives
$2\mathcal D(X_i,X_j)\ge J_i(r_i)+J_j(r_j)+m_{ij}$.
This gives the first deletion bound in \eqref{eq:shortdel}
since $D_*\le D$. For the second it matters that $W_{ij}$
may exceed the real distance. Write $\lambda=M/P>1$, so
$\lambda\delta=h+D$. On the sublist $S,X_i,X_j$ use
masses $2,1,1$ at the heavy and two light sites. By
\eqref{eq:mass},
\[
 \lambda\delta(S,X_i,X_j)
 \ge h+(J_i(r_i)+J_j(r_j))/2+W_{ij}/4 .
\]
Subtract from $h+D$ and use $C_k^*\le\lambda C_k^*$.

By \eqref{eq:lightmass},
$W_{ij}\le(\sqrt{D-H_i}+\sqrt{D-H_j})^2$.
In particular $V_i\ge D-H_i\ge0$ and $U_j\le r_j-H_j$.
The triangle with the vertex and the heavy and $j$-th sites
lies in a flat sector. Consequently
$\mathcal D(X_j)=(r_j+H_j)/2\le r_j-U_j/2$.
Transport gives $\mathcal D((4/3)X_j)\le b_j-U_j/2$.
Use the model semiperimeter again at the new radius, subtract
this last upper bound, and use nonnegativity of increments.
This gives \eqref{eq:shortf}.
\end{proof}

\subsection{A compact calculation for all weights}

Order the sites so that $k_0\ge k_1\ge k_2=1$ and
$r_0\ge r_1\ge r_2$. These orders are compatible by \eqref{eq:ht}.
Write $p=1/b$, $u=k_1/b$, $\ell=1/k_1$,
$A=a/b$, $B=d(2-d)$ and $e=b/P$. Thus
\begin{align*}
 &0<u\le\tfrac12,\quad 0<\ell\le1,\quad p=u\ell,\qquad
 A=\sqrt{1+p^2q},\quad d=1-\frac{pq}{1+A},\quad
 t=\frac{p(1+q)}{2-p^2(1-q)},\\
 &e=\sqrt{1-\frac{p^2(1+q)^2}{4A^2}},\qquad
 D=(1+pt)e-\frac{p^2(1-q^2)}{4A(1+Ae)} .
\end{align*}
These expressions follow from \eqref{eq:ge}. Use variables
$r=1-r_1,\ w=1-r_0$, so $r_2=t+r+w$. Indeed each positive
radius deficit occurs at a unit weight. Thus
$0\le w\le r\le1/2$ and $w\le1/3$.
We use three boxes in $(u,\ell,r,w)$, imposing the following
additional equalities.
\[
\begin{array}{c|l}
 \#\{i:k_i>1\} & \text{additional conditions}\\\hline
 2 & w=r=0\\
 1 & w=0,\quad\ell=1\\
 0 & u=1/2,\quad\ell=1
\end{array}
\]

By balance, $|aE'+k_iF_i|\le b+1-k_i$. Since
$a^2+k_i^2-(b+1-k_i)^2=1+q+2(b+1)(k_i-1)>0$,
we have $0\le Y_i\le1$. Put $ux=k_0Y_0$, $y=k_1Y_1$.
The remaining coordinate is $Y_2=d-ux-y$, and
$Y_0=pux/(1-u),\ Y_1=\ell y$. Squaring the balance identity
with one light vector on the heavy side gives
\begin{align}
 C_{12}&=2d+\ell B-2Ax,\qquad
 C_{02}=2d+(pB-2Ay)/(1-u), \nonumber\\
 C_{01}&=\ell\bigl(2A(ux+y)-pB\bigr)/(1-u).      \label{eq:threechords}
\end{align}
In particular $C_{12}\ge0$ and $y\le d$ give $x\le3/2,y\le1$
for $q\ge0$. For $q\le0$ use $A\ge\sqrt3/2$, $d\le3-\sqrt3$
to get $x\le5/2,y\le3/2$.

\begin{lemma}\label{l:triplerun}
In the boxes just specified impose $r_0\ge r_1\ge r_2$,
$0\le Y_i\le1$, $C_{ij}\ge0$ and $ux+y\le d$.
There is no solution to \eqref{eq:coupling} with
\eqref{eq:shortdel}--\eqref{eq:shortf} and all $V_i,E_i$
nonnegative under these conditions.
\end{lemma}
\begin{proof}
The subdivision is given in \code{triple.cpp}.
We give the bounding rules here and the replay counts in
Section~\ref{s:replay}. The variables in order are
$(u,q,r,x,y,\ell,w)$, with the two signs of $q$ treated separately.
All formulas use outward integer rounding as detailed there.
In particular no division by $p$ or $u$ occurs. For the upper
bound on $e$, $s(1+q)^2/(1+sq)$ is nondecreasing in both
$s=p^2$ and $q$. To evaluate $J_i(c)$ use $v=1/h=A(1-q)/(1+q)$
and
\[
 c-J_i(c)=
 \frac{2cY_i}{1+cv+\sqrt{1+2cv(1-Y_i)+c^2v^2}} .
\]
Only a lower bound on $v$ is needed, so $1+q$ in its denominator
can be increased to $\max(1/4,1+q)$. The right-hand side
increases with $Y_i$, and $J_i(c)$ increases with $c$.
The model distance uses the gap between the two radius intervals
and the product of their lower endpoints in the chord term.
For the angular term in \eqref{eq:lightedge}, decrease the
larger radius to its lower endpoint or the smaller radius,
whichever is greater. On the portion below that endpoint the
function of the smaller radius is concave, and on the other
portion it is increasing. Thus one uses the two endpoints
of the first portion, allowing the equal-radius value at the
lower endpoint of the larger radius if the intervals overlap
or are out of order. In the latter case the additional
evaluation in \code{angle} may be outside the ordered region.
Taking the minimum with this extra value can only decrease
the lower bound.

These rules give upper bounds on $V_i,E_i$ and lower bounds on
$U_j$. A negative upper bound already excludes the box.
In \eqref{eq:shortf} take the upper endpoint for $b_j$,
since the two varying distances are 1-Lipschitz in $b_j$.
The positive part is taken after adding $U_j$.
Finally the summands of \eqref{eq:coupling} increase with $f_j$
and decrease with $T_j$. The calculation excludes every remaining
box by a strict violation of that inequality.
\end{proof}

\section{One light site at full radius}\label{s:fold}

There are now at least four light sites, so $b\ge3$. We record
bounds that will also be used when all radii are strictly below one.
We continue to use $a$ for the heavy weight, even if $a<b$.

\subsection{A simultaneous comparison with two fixed directions}

\begin{lemma}\label{l:fold}
Fix a light site $i$. There are Euclidean unit vectors $E',F_j$
such that, writing $y_j=1+\ip{E'}{F_j}$ and
$C_{ij}=|F_i-F_j|^2$, one has
\begin{equation}\label{eq:fold}
 y_i=x_i,\qquad y_j\ge x_j,\qquad
 \sum_j k_jy_j\le d,\qquad
 \sum_{j\ne i} k_j C_{ij}\ge2(d+ax_i).
\end{equation}
Their Gram matrix dominates the squared support of
$(E,e_j:j\text{ light})$ on all nonnegative tests. In particular
the model semiperimeter bound holds on each triple at arbitrary
radii. The vectors may depend on $i$.
\end{lemma}
\begin{proof}
For each $c\ge0$ form $v=cE+e_i$ in the sector of $E,e_i$.
When $v\ne0$, split radially in direction $v/|v|$ as in
Section~\ref{s:four}. In the transverse cone replace each vector
by a vector of the same length in a Euclidean half-plane, with
polar angle its angle to the transverse part of $E$. Send a
zero component to zero, including that of $e_i$ at $c=0$.
The angular triangle inequality makes this map nonexpanding.
The split is isometric on the sector of $E,e_i$, and their
transverse parts sum to zero with coefficients $c,1$. Thus
the second map preserves their angle as well. If the transverse
part of $E$ is zero both transverse parts vanish, and one can
retain just the transverse norms. For $v=0$ fold the original
cone using angles to $E$.

The resulting length-preserving contraction acts also on each
test direction, hence gives the stated support domination. Put
\[
 A=\sum_j k_j y_j-d,\qquad
 B=a\ip{E'}{F_i}+\sum_j k_j\ip{F_i}{F_j}.
\]
Then $cA+B\le0$. In fact $cE'+F_i$ is purely radial and its
pairing with every image equals the original pairing with $v$,
so the assertion is the balance test at $v$. The closed convex
hull of these pairs $(A,B)$ meets the nonpositive quadrant.
Otherwise strict separation gives a nonnegative combination
positive uniformly on the hull, contrary to the tests just made
(use $c\to\infty$ for the first coordinate alone). Take the
corresponding convex combination or limit of Gram matrices.
The support inequalities, fixed lengths and fixed angle survive.
The two nonpositive coordinates yield \eqref{eq:fold}.
\end{proof}

\subsection{Uniform bounds on the heavy distances}
Write $q_+=\max(q,0)$ and put
\[
 g_0=1/\sqrt{b^2+1}\le 1/P,\qquad
 c_0=(1-q_+)/4,\qquad e_0=2t/b-(1+q)/(2b^2).
\]
The first bound follows by increasing $a$ to the right-triangle
endpoint. From \eqref{eq:ge}, with $g=1/P$,
\begin{align}
 2\eps&=2tg-\frac{1-q^2}{2ab(1+ag)}-
                  \frac{(1+q)^2}{2a^2(1+bg)} \nonumber\\
 &\le \frac{2t}{C}-\frac{1+q}{2C^2}\le e_0,\qquad
 C=\max(a,b).                                        \label{eq:allow}
\end{align}
The last expression before $e_0$ decreases with $C\ge b$
because $2tb\ge1+q$. Also $h\le(1+q_+)/(1-q_+)$, by
\eqref{eq:ht} for $q\ge0$ and by squaring for $q<0$.
For any real or model heavy distance at light radius $r\le1$
and angular variable $y=1+\cos\theta$, we have
\begin{equation}\label{eq:heavyfee}
 1+h-\sqrt{h^2+2hr(1-y)+r^2}
 \le G(r,y):=1-r+ry-c_0r^2y(2-y).
\end{equation}
Write $R$ for the square root and $u=h+r(1-y)$. Then
$R\ge|u|$ and $2(h+1)(R-u)\ge(R+u)(R-u)=r^2y(2-y)$.
This also covers $R+u=0$.
The actual angular variables satisfy $x_i\le1$ since testing
balance on the pair $aE,k_i e_i$ bounds the norm of its sector sum by
$n-k_i$, as in Section~\ref{s:three}. In a folded model other
$y_j$ may exceed one.

\subsection{The row at a full radius}\label{s:full}
Suppose $r_i=1$. Write $k=k_i$, $x=x_i$, $r=\min r_j$ and
\[
 f=G(1,x),\qquad u=e_0+f .
\]
We have $1\le k\le b-2$ and $r<1$. A site of minimum
radius therefore has weight one. Let $J$ contain every other
light site, optionally removing one site of minimum radius.
Use $c=0$ without this removal and $c=1$ with it. Set
\[
 m=n-k-c,\quad D=\sum_{j\in J} k_jD_j=1-t-c(1-r),
 \quad S=\sum_{j\in J} k_j D_j/r_j,\quad Z=\sum_{j\in J} k_jz_j .
\]
For $L=r$ if $c=0$ and $L=1-D$ if $c=1$, all retained radii
are at least $L$, so $S\le D/L$. For $c=0$ also
\[
 S\le(1-r)/r+(r-t)/(1-r+t)
\]
by separating a smallest radius.

\begin{lemma}\label{l:fullrow}
Both choices of $c$ must satisfy
\begin{align}
 (2-d+kx)Z\ \le\ &mu^2+(2u+u^2)S+2u(d-kx)-2(a+k)x
 \nonumber\\
 &+c\left(\sqrt{u^2+4(2+u)x}-u\right).                \label{eq:fullrow}
\end{align}
\end{lemma}
\begin{proof}
Use the simultaneous model of Lemma~\ref{l:fold}.
For $j\in J$ the semiperimeter bound and
\eqref{eq:heavyfee} give
\[
 C_{ij}\le\frac{(D_j+u+r_jy_j)^2-D_j^2}{r_j}
 =\frac{u^2+2D_j u}{r_j}+(2+2u)y_j-(2-y_j)r_jy_j .
\]
The discarded light site, if present, satisfies
\[
 C_{ij}\le 2x+2y_j-2xy_j+
 2\sqrt{x(2-x)y_j(2-y_j)}
 \le (2+u)y_j+\sqrt{u^2+4(2+u)x}-u .
\]
For the second bound maximize after subtracting $(2+u)y_j$,
using the two coordinates $1-y_j,\sqrt{y_j(2-y_j)}$ of a
unit vector. In the discarded term increase $(2+u)y_j$ to
$(2+2u)y_j$, using $u y_j\ge0$. Sum with weights $k_j$, using
$\sum_{j\ne i} k_jy_j\le d-kx$, $y_j\le d-kx$ for $j\ne i$
and $\sum_J k_jr_jy_j\ge Z$. The lower bound on the sum of
chords in \eqref{eq:fold} gives \eqref{eq:fullrow}.
\end{proof}

Let $Z_*$ be the right side of \eqref{eq:fullrow} divided by
$2-d+kx$. Define
\[
 J_L=\frac{(1-g_0^2)(1+L)}
              {\sqrt{1-(1-g_0^2)L^2}+g_0},\quad
 v=m(f+e_0/2),\quad V=D+\min(Z_*,d-kx)+me_0/2.
\]
Lower bounds on the edges $w$ in \eqref{eq:lightedge} give
\begin{align}
 \sum_{j\in J} k_jw_{ij}&\ge
 W_0:=\max\{g_0[m(k+1)-D],\,2mg_0+(J_L-g_0)D\},
                                                          \label{eq:pivotw}\\
 \frac1m\sum_{\{j,l\}\subset J} k_jk_lw_{jl}&\ge
 H_0:=g_0(m-1)(1-D/m)+(1-c)J_L(1-r-D/m).               \label{eq:pivoth}
\end{align}
For the second term of the maximum, interpolate the concave
function $g_0s+\sqrt{1-(1-g_0^2)s^2}$ between $L$ and 1.
For the internal sum use the linear bound. The coefficient of
$g_0 k_j r_j$ is $k_j(m-k_j)\ge m-1$.
When $c=0$, for the edges from a minimum site use instead
\[
 g_0 r+\sqrt{s^2-(1-g_0^2)r^2}
 \ge g_0(r+s)+J_r(s-r),\qquad r\le s\le1 ,
\]
again by concavity. On an edge to a site of weight $k_j$ this
reduces the linear coefficient by $k_j-1$. The available
difference $(k_j-1)(m-k_j-1)$ is at least $k_j-1$ since $J$
has at least three sites. This proves \eqref{eq:pivoth}.

Give the sites in $J$ their original masses, the pivot mass
$\lambda\ge0$, and the heavy site mass $m+\lambda$.
Equation~\eqref{eq:lightmass} gives
$mH_0+\lambda W_0\le(m+\lambda)(V+\lambda v/m)$.
Consequently
\begin{equation}\label{eq:pivotcheck}
 Z_*\ge0,\qquad V\ge H_0,\qquad
 W_0\le v+V+2\sqrt{v(V-H_0)} .
\end{equation}

\begin{lemma}\label{l:pivotrun}
At least one choice of $c$ violates \eqref{eq:pivotcheck}.
\end{lemma}
\begin{proof}
Set $p=1/b$, $K=p(k-1)$, $y=bx$, $A=a/b$.
Take $0<p\le1/3,\ 0\le K\le1-3p,\ t\le r\le1$ and
$(p+K)y\le d$. We may restrict to $y\le32$.
Indeed choose $c=0$ for $r\ge1/2$, and $c=1$ otherwise.
Then $S\le2$. With $E=e_0/p=2t-p(1+q)/2$, one has
$0\le E\le p$ by \eqref{eq:ht}. Thus $u\le10/9$,
$u/p\le y+1/3$, $d<6/5$ and $A\ge\sqrt{8/9}$. The right
side of \eqref{eq:fullrow} is at most
\[
 \tfrac{10}{9}(y+1/3)+2(2+\tfrac{10}{9})\tfrac{10}{9}
      +2\tfrac{10}{9}\tfrac65+4-2\sqrt{8/9}\,y .
\]
It is negative for $y\ge32$.

On the remaining box the integer calculation \code{pivot.py}
uses variables $(p,q,r,K,y)$. To avoid division by $p$ use
\begin{align*}
 mp&=1-K-cp, & mu^2&=(mp)(u/p)u,\\
 (a+k)x&=(A+p+K)y, & pm(k+1)&=2(1-cp)+(m-2)K .
\end{align*}
Here $m\ge3-c$. Both $t$ and $E$ are increasing in $p,q$
by differentiation. The discarded-site term in
\eqref{eq:fullrow} decreases in $u$ for $0\le x\le2$, so one
can use a lower bound on $f$ there. The program uses upper
bounds on $S,Z_*,v,V$ and lower bounds on $J_L,W_0,H_0$.
A choice with vanishing lower bound on $L$ is skipped.
The two sign boxes both close by strict violations.
\end{proof}

Every light weight must now be one by \eqref{eq:ht}, and $b$
is an integer. The remaining argument treats arbitrarily many
unit weights without any assumption on the value at equal widths.

\section{Estimates for unit light weights}\label{s:units}

We are left with $n=b+1$ unit light sites and $b\ge3$.
Number them from $0$ to $b$ in order of nondecreasing radius.
Use the notation $R=b+t$, $r=r_0$, $X=\sum_i z_i$ and for
a subset of light sites $S$ put
\[
 P_S=\sum_{\{i,j\}\subset S}w_{ij},\qquad
 Q_S=\sum_{\{i,j\}\subset S}w_{ij}^2 .
\]
Write $P_{\rm all},Q_{\rm all}$ for the full sums. The target
diameter is still denoted by $P$. A real unit chord has square
$\Gamma_{ij}=2-2\ip{e_i}{e_j}$. Its main constraints are
\begin{align}
 &\sum_{j\ne i}\Gamma_{ij}\ge2(d+ax_i),\qquad
 \sum_{i<j}\Gamma_{ij}\ge2b+1-q,                     \label{eq:truechord}\\
 &\Gamma_{ij}\le\min\left(4,\frac{w_{ij}^2-(r_i-r_j)^2}{r_ir_j}\right).
                                                           \label{eq:trueupper}
\end{align}
The first inequality is balance at $e_i$. For the second, the
support of the unweighted light directions is at most $a$, by
balance of the whole list. Thus the sum of chord squares is at
least $n^2-a^2$ by \eqref{eq:conevar} and the $\cat$ variance
inequality. The last inequality follows from $d_{ij}\le w_{ij}$.

\begin{lemma}\label{l:unitmass}
One has $r>1/(4b)$. Suppose $e\ge2\eps$ and
$0\le\lambda\le(1-q_+)/(2+e/2)$. For light masses $\mu_i$
of total $N$, let $V$ be any upper bound for
$\sum\mu_i(1+\eps-H_i)$ such that $2\lambda V\le N$.
Then
\begin{equation}\label{eq:unitmass}
            \sum_{i<j}\mu_i\mu_j w_{ij}\le NV-\lambda V^2.
\end{equation}
\end{lemma}
\begin{proof}
If $r\le1/(4b)$, then $t\le r$ gives $q<-1/2$, hence
$h\le b/(3\sqrt{b^2-1})\le1/\sqrt8$. On the other $b$ light
sites take unit masses and heavy mass $b$. Since
$d(hE,X_i)\ge r_i+h(1-x_i)$ and $b\eps\le t$, we get
\[
 (b-1)g_0(b+t-r)/b
 \le r-t+b\eps+hd
 \le 1/(4b)+(4-\sqrt8)/\sqrt8<1/2 .
\]
The left side exceeds $1/2$, by $b\ge3$ and $r\le1/(4b)$.
For the second assertion first take $\lambda>0$.
In \eqref{eq:lightmass} enlarge $h+1+\eps$ to $1/\lambda$
and set $m=N-2\lambda V\ge0$. This gives \eqref{eq:unitmass}.
Take $m=N$ for $\lambda=0$.
\end{proof}

\section{Seven or more unit light sites}\label{s:continuum}

The number of variables in the calculation will be independent
of the number of light sites. Instead of locating each site, we
bound two second moments of the light distances. The second is
taken after removing a shortest radius, which also controls the
variance of the distances from that site.

Assume $b\ge6$. Use the four variables
\[
 p=1/b,\qquad q=a^2-b^2,\qquad r=\min_i r_i,\qquad
 X=\sum_i r_i x_i .
\]
We use $A=pa$, $\rho=(1+p^2)^{-1/2}$, $g_0=p\rho$ and
\[
 E_0=\frac{2t}{\max(1,A)}-\frac{p(1+q)}{2\max(1,A)^2},
 \qquad e=pE_0\ge2\eps
\]
by \eqref{eq:allow}. Write $J=\{1,\ldots,b\}$ for the remaining
sites. From here through \eqref{eq:secondchecks}, we divide
both edge sums and sums of squares by $b$.

\subsection{Radii and one distinguished row}
Let $C=r-t$, $L=1-pC$, so $C$ is the total deficit in $J$
and $L$ its average radius. Suppose a common lower bound
$\ell\ge0$ is known on all deficits $D_i$. Put
\[
 k=\max\{r,1-C+(b-1)\ell\},\qquad H=1-\ell .
\]
All radii in $J$ belong to $[k,H]$. Consequently
\begin{equation}\label{eq:sumloss}
 S=\sum_{i=0}^b D_i/r_i\le \frac{1-r}{r}
       +\frac{b\ell+(C-b\ell)/k}{1-\ell}.
\end{equation}
This follows by subtracting $\ell/(1-\ell)$ from each
$D_i/(1-D_i)$ in $J$.

For a site of deficit $f$, radius $j=1-f$, and $z=r_ix_i$,
put $u=z+e$. We claim
\begin{equation}\label{eq:onefold}
 (2f+u)\bigl[u+p(2+u)(S-f/j)+2p(d-z/j)\bigr]
 \ge2(A+p)z+p(2-d+z/j)(X-z).
\end{equation}
Indeed use Lemma~\ref{l:fold} at this site $i$. For $l\ne i$
the model semiperimeter and the heavy projections give
\begin{align*}
 j C_{il}&\le
  \frac{(f+D_l+u+r_l y_l)^2-(f-D_l)^2}{r_l}\\
 &= (2f+u)\bigl[u+(2+u)D_l/r_l\bigr]
             +2(f+1+u)y_l-(2-y_l)r_ly_l .
\end{align*}
Use $\sum_{l\ne i} y_l\le d-z/j$,
$\sum_{l\ne i} r_l y_l\ge X-z$ and
$\sum_{l\ne i} C_{il}\ge2(d+az/j)$ and multiply by $p$.
The identity $f+1+u=j+2f+u$ cancels the $2pjd$ term
and contributes $-2pz$ on the upper side, giving
\eqref{eq:onefold}.

Here is a way to obtain $\ell$ from \eqref{eq:onefold}.
Start with zero and an upper bound $S_0$ from \eqref{eq:sumloss}.
Given $x\le X\le \bar X$, try the lower bound
\begin{equation}\label{eq:ell}
 \ell=\tfrac12\pos{\frac{(2-d)x}{E_0+(2+e)S_0+2d}-e}.
\end{equation}
Use it only if $\bar X>0$ and
\[
 (2\ell+\bar X+e)
 [\bar X+e+p((2+\bar X+e)S_0+2(d-\bar X))]
       <2(A+p)\bar X .
\]
To see this, suppose $f<\ell$. In the difference between the
two sides of \eqref{eq:onefold} increase $f$ in the first
factor to $\ell$, use $S_0$ for $S-f/j$, replace $z/j$ by $z$
and lower bound the last product by $p(2-d)x(1-z/\bar X)$.
The resulting upper bound is convex in $z$, with quadratic
coefficient $1+pS_0-2p$. At zero it is nonpositive by
\eqref{eq:ell} and at $\bar X$ it is negative by the test.
The first enlargement was strict, a contradiction.
In a box we round $\ell$ down and use upper bounds on $d,E_0,e,S_0$
in \eqref{eq:ell}. If it is positive we also check $b\ell\le C$
and $r\le1-\ell$ before using \eqref{eq:sumloss} again.

\subsection{First and second moments}
Define
\begin{align*}
 M_0&=(1-p)\rho L,\qquad
 J_*=\frac{(1-g_0^2)(H+r)}
               {\sqrt{H^2-(1-g_0^2)r^2}+g_0 H},\\
 W_0&=g_0(r+L)+J_*(L-r),\qquad y=(M_0-C-E_0/2)_+,\\
 B&=1-t+X+(1+p)E_0/2,\qquad
 V=(1+p)B-\frac{2pB^2(1-q_+)}{4+e}.
\end{align*}
Write $v=P_J/b$ and $w=(P_{\rm all}-P_J)/b$.
Then
\begin{equation}\label{eq:firstchecks}
 v\ge M_0,\quad w\ge W_0,\quad v+w\le V,\quad
 \sum_{i\in J}z_i\ge y .
\end{equation}
In fact \eqref{eq:lightedge} gives the first bound by summation,
and the second by the chord in $s\in[r,H]$ of
$\sqrt{s^2-(1-g_0^2)r^2}-g_0s$. For the third use
Lemma~\ref{l:unitmass} with unit light masses,
$\lambda=2(1-q_+)/(4+e)$, and
$1+\eps-H_i\le D_i+z_i+e/2$. Here $B<3$ since
$d<1.1$, $t\le p$ and $E_0\le2p$. Thus $2\lambda B\le n$.
On $J$ use $\lambda=0$ to obtain the last bound.

Set
\begin{align*}
 U(v)&=\frac{[v-(1-3p)\rho(L-2p)](v-M_0)}{1-p}+2g_0v,\\
 Z&=\max\{X,rd+(1-r/k)y\},\\
 F&=\frac{1+p-2pd}{1+p}[1+pt-(1+p)r]^2
                     +[2(1+pt)-pZ]Z .
\end{align*}
We will prove $Q_J/b\le U(v)$ and $Q_{\rm all}/b\ge F$.
For the first, let $D$ be a longest edge within $J$.
The edges incident to one or both ends have total length at
least $(b-1)D$, by the triangle inequality. The other edges
have total length at least $(b-3)g_0(bL-2)$. This gives
$D\le[v-(1-3p)\rho(L-2p)]/(1-p)$. Sum
$(D-w_{ij})(w_{ij}-g_0(r_i+r_j))\ge0$ within $J$ and use
$r_i+r_j\le2$ to get the claimed upper bound.

For the lower bound, let $R_*$ be the support of the light
vectors $r_i e_i$ with all coefficients one. The variance
inequality and \eqref{eq:conevar} give
$Q_{\rm all}\ge n\sum r_i^2-R_*^2$. Apply Lemma~\ref{l:sector}
to the balanced directions $aE,e_0,\ldots,e_b$ in the sector
of $E$ and a maximizing direction for $R_*$. Use just the ray
of $E$ if $R_*=0$. With the first axis along $E$, the light
images have coordinates $(-1+a_i,t_i)$ satisfying
\[
 a_i\ge x_i,\quad \sum a_i=d,\quad \sum t_i=0,\qquad
 t_i^2\le2a_i-a_i^2 .
\]
Thus $\sum r_i a_i\ge Z$, using
$(r_i-r)a_i\ge(1-r/k)z_i$ on $J$.
Put $V_r=\sum(r_i-R/n)^2$. By Cauchy--Schwarz,
$R_*^2\le(R-Z)^2+2dV_r$. This gives
\[
 Q_{\rm all}\ge(n-2d)V_r+(2R-Z)Z\ge bF ,
\]
since $V_r\ge(R-nr)^2/(nb)$.

Apply the same argument to $Q_J$ with a new sector
for the support of the remaining light vectors, still using
all directions in Lemma~\ref{l:sector}. Now
$\sum_J r_i a_i\ge y$ and $a_0\le d-y$, so
$|t_0|^2\le c:=1-(1-d+y)_+^2$.
With $V_J=\sum_J(r_i-L)^2$ this yields
\[
 Q_J\ge(2bL-y)y+bV_J-(\sqrt{2dV_J}+\sqrt c)^2
           \ge(2bL-y)y-bc/(b-2d).
\]

Finally the reverse triangle inequality gives
$b\sum_{i\in J} w_{0i}^2-(bw)^2\le Q_J$.
Hence $F\le(1+p)U(v)+(V-v)^2$.
The right side is convex on $[M_0,V-W_0]$ and $U$ is increasing
there. We obtain the following necessary conditions.
\begin{align}
 M_0+W_0&\le V,\nonumber\\
 F&\le\max\{(1+p)U(V-W_0)+W_0^2,\ (1+p)U(M_0)+(V-M_0)^2\},
 \nonumber\\
 U(V-W_0)&\ge (2L-py)y-\frac{p(1-(1-d+y)_+^2)}{1-2pd}.
                                                     \label{eq:secondchecks}
\end{align}

\subsection{The four-variable verification}

\begin{lemma}\label{l:continuum}
For $b\ge6$ the preceding necessary conditions are incompatible.
\end{lemma}
\begin{proof}
The integer verification is \code{continuum.py}. The initial box
is $[0,1/6]\times[-1,1]\times[0,1]\times[0,2]$ in $(p,q,r,X)$.
The program uses $t\le r\le1-p(1-t)/(1+p)$ and $X\le d$.
The number of sites enters the inequalities only through $p$.
Here are details of the interval bounds.

In \eqref{eq:sumloss} write the second term as
$(C-(1-k)\ell/p)/(k(1-\ell))$. It decreases with $k$ for
$C\ge\ell/p$ and increases with $p$ for fixed $k\le1$.
We use the lower bound on $k$ and the upper endpoint of $p$.
If $p$ or $r$ has lower endpoint zero, use $\ell=0$ and skip
the row tests requiring reciprocals. If the lower bound on $k$
is zero the box is subdivided. To take the chord giving $W_0$
first decrease $g_0$ in the whole angular bound to its rounded
lower bound. At this fixed value $J_*$ increases with $r/H$.
Its denominator is rounded up. At $p=0,r=1$ the coefficient
itself can diverge, but
\[
 0\le J_*(L-r)\le J_*(H-r)
       =\sqrt{H^2-(1-g_0^2)r^2}-g_0H
\]
has limiting value zero. No infinite value enters the computation.

In bounding $V$ first enlarge the linear coefficient and decrease
the subtracted coefficient. The resulting quadratic increases
up to the upper estimate on $B$, which is less than 3.
For $U$ use lower bounds on $M_0,\rho,L$ in the two subtractions,
an upper bound on $g_0$ in the last term and an upper bound on
$p$ in the denominator. This gives a convex upper bound on the
enlarged interval from the lower estimate on $M_0$ to the upper
estimate on $V-W_0$. Its first factor is nonnegative there, since
the two subtractions use the same lower estimates on $\rho,L$.
The endpoint tests in \eqref{eq:secondchecks} are made on this
enlarged interval. In $F$ a negative lower estimate of
$1+pt-(1+p)r$ is replaced by zero.

One final test uses \eqref{eq:onefold}. For each $m\in\{6,7\}$
there is a site satisfying
\begin{equation}\label{eq:pick}
 z\ge pX/(1+p)+mp\bigl(f-p(1-t)/(1+p)\bigr)
\end{equation}
by averaging $z_i-mpD_i$. The two choices may select different
sites. For each $m$ the verifier covers $[\ell,1-r]$ in the
variable $f$ by at most ten levels of bisection. Each interval
$[f_-,f_+]$ gives a lower bound on $z$ by \eqref{eq:pick}.
It suffices to exclude this lower bound through $\bar X$.

For clarity, write $p_-,p_+$ for the box endpoints and
$j_+=1-f_-$. With $s$ an upper bound on $S-f/j$ and
$u=z+\bar e$, the upper test for the difference in
\eqref{eq:onefold} is
\begin{align*}
 &(2f_++u)
   [u+p_+(2+u)s+2p_+\bar d-2p_-z/j_+]-2(\underline A+p_-)z\\
 &\hspace{24mm}-\lambda(2-d'+z/j_+)(x-z),
\end{align*}
where $(\lambda,d')=(p_-,\bar d)$ for $z\le x$ and
$(p_+,\underline d)$ otherwise. The coefficient of $z/j_+$
after collecting terms is nonpositive when $p_+\le2p_-$,
which also justifies rounding the quotient down. Indeed, for
$z>x$ the coefficient is $-2p_-(2f_++u)+p_+(z-x)\le0$
since $u\ge z$, and for $z\le x$ both terms are nonpositive.
The quadratic
coefficient is $1+p_+s-(2p_--\lambda)/j_+$, nonnegative if
$j_+\ge p_+$. The derivative jump at $x$ is
$p_+(2-\underline d+x/j_+)-p_-(2-\bar d+x/j_+)\ge0$.
The program requires both restrictions before using convexity
to test the two endpoints. Convexity is used for the continuous
upper bound before outward rounding at the endpoints.
A box is rejected by this test only
if some $m$ excludes every interval. The other rejections use
\eqref{eq:firstchecks}, \eqref{eq:secondchecks} and the radius
constraints. No unresolved boxes remain.
\end{proof}

\section{Five or six unit light sites}\label{s:middle}

Here $b=4,5$. We describe the calculation in \code{mid.cpp}.
It uses the actual angular variables $x_i$, with a separate
folded comparison for each row. The next section uses one
common model instead.

\subsection{Mass tests and the cost of increasing a chord}
For a subset of $N$ light sites, put
\[
 v_i=G(r_i,x_i)+e/2,\qquad V=\sum v_i,\qquad
 \lambda\le(1-q_+)/(2+e),\quad \lambda\ge0,
\]
where $e\ge2\eps$ and $G$ is as in \eqref{eq:heavyfee}.
Write $P_S$ for the internal edge sum and $W_i$ for its
$i$-th row sum. Since $0\le v_i\le1+e/2$, the hypothesis
$2\lambda V\le N$ of Lemma~\ref{l:unitmass} holds, also after
an arbitrary nonnegative addition $s$ to the mass at $i$.
Expansion gives
\begin{equation}\label{eq:quadratic}
 s(W_i-Nv_i-V+2\lambda v_iV)-s^2(v_i-\lambda v_i^2)
                       \le NV-\lambda V^2-P_S .
\end{equation}
We test this for every row on the full list and after deleting
any one site. Specifically the right side must be nonnegative
and the square of the positive part of the linear coefficient
cannot exceed four times the right side times $v_i-\lambda v_i^2$.
This includes zero quadratic coefficient. One may first replace
$V,v_i$ by upper bounds up to $N/(2\lambda),1/(2\lambda)$,
respectively, by applying Lemma~\ref{l:unitmass} before expanding.

For the full set we have the additional lower bound
\begin{equation}\label{eq:rotate}
             W_i^2\ge(R-ar_i)^2+2Rar_ix_i .
\end{equation}
Indeed apply Lemma~\ref{l:sector} on the sector of $E,e_i$.
The resulting light vectors $p_j$ satisfy
$|r_je_i-r_ip_j|\le d_{ij}\le w_{ij}$ by the inner product
inequality and $|p_j|\le1$. Sum and use $\sum p_j=-aE$.

Let $L_{ij},U_{ij}$ be lower and upper bounds for $w_{ij}$,
initially from \eqref{eq:lightedge} and the smaller of
$r_i+r_j,(\sqrt{v_i}+\sqrt{v_j})^2$. Let $B$ be the mass
upper bound for $P_{\rm all}$ and let $P_0,W_i^0$ be the
sum and rows of the lower bounds. We can decrease $U_{ij}$ to
\[
 \min\left\{U_{ij}, L_{ij}+B-P_0,\
       \frac{B-P_0+W_i^0+W_j^0-L_{ij}}{b}\right\}.
\]
The last bound uses the triangle inequality on the $b-1$
other sites. Its quotient must be rounded \emph{up}.

For each pair take lower bounds $D$ on $r_ir_j$ and $s$
on $|r_i-r_j|$, and write
\[
 C(w)=\min\{4,(w^2-s^2)_+/D\},\quad y=C(L_{ij}),\quad Y=C(U_{ij}).
\]
By \eqref{eq:trueupper},
\[
 0\le(\Gamma_{ij}-y)_+\le Y-y,\qquad
 w_{ij}-L_{ij}\ge \frac{D}{U_{ij}+L_{ij}}(\Gamma_{ij}-y)_+ .
\]
The same statements hold when $y,Y$ are rounded up consistently.
Subtract the sum of the $y$'s from the required chord sum in
\eqref{eq:truechord}. To cover a positive difference, allocate
it in increasing order of $D/(U_{ij}+L_{ij})$, up to capacity
$Y-y$ on each edge. This minimizes the linear cost, giving a
lower bound on the extra length. Apply the procedure globally
and separately to every row. A row lower bound also gives a
total lower bound on adding the lower estimates outside the row.
Use the maximum of these estimates, the global one, and half the
sum of the row estimates in \eqref{eq:quadratic}.

\subsection{Two bounds from the same folded comparison}
Fix $i$ and take $y_j,C_{ij}$ from Lemma~\ref{l:fold}.
Recall that $y_i=x_i$. With $\ell_j,u_j$ the lower and upper
radius endpoints, define
\[
 G_j(y)=G(\ell_j,y),\qquad
 \bar G_j(y)=G_j(y)+(y-1)_+(u_j-\ell_j).
\]
Here one may decrease $c_0$ in $G$ to any nonnegative lower
estimate. On $0\le y\le2$ the radial derivative of $G$ is at
most $(y-1)_+$. Thus $\bar G_j$ is a convex increasing
upper bound for $G(r_j,y)$, even at $y>1$.
The model semiperimeter then gives
\begin{equation}\label{eq:midfold}
 2\ell_i(d+ax_i)\le\ell_i\sum_{j\ne i} C_{ij}
 \le\sum_{j\ne i}
 \frac{[(G_i(x_i)+\bar G_j(y_j)+e)^2-s_{ij}^2]_+}{\ell_j},
\end{equation}
where $s_{ij}$ is the gap between the radius intervals.
This is an upper bound by the chord formula. If the actual
intervals of $x_j$ are $[l_j,h_j]$, then $y_j\ge l_j$ and
$\sum y_j\le d$. At fixed $x_i$ the maximum on the right
is attained by placing all the available excess on one other
coordinate. For each such choice the difference between right
and left is convex in $x_i$, so testing its two endpoints
suffices. First cap $h_i$ at $d-\sum_{j\ne i}l_j$.

The second test uses the upper bounds $U_{ij}$. Put
$B_{ij}=G_i(x_i)+G_j(x_j)+e$ and $\Delta_j=y_j-x_j$.
The model distance $d'$ on edge $ij$ satisfies $d'\le U_{ij}$
and
\[
 d'\le B_{ij}+r_j(1+c_0 r_jx_j)\Delta_j .
\]
For the latter inequality use
$G(r_j,x_j+\Delta_j)-G(r_j,x_j)
 \le r_j(1+c_0r_jx_j)\Delta_j$, since $x_j+\Delta_j\le2$.
Consequently $(d')^2\le B_{ij}^2+
 (U_{ij}+B_{ij})r_j(1+c_0r_jx_j)\Delta_j$.
For $K$ an upper bound on all $(U_{ij}+B_{ij})(1+c_0 r_jx_j)$
in the row, we obtain
\begin{equation}\label{eq:midfee}
 2\ell_i(d+ax_i)\le K(d-\textstyle\sum_j x_j)+
              \sum_{j\ne i}(B_{ij}^2-s_{ij}^2)_+/\ell_j .
\end{equation}
Here using a lower estimate on $c_0$ in $G_i,G_j$ and an
upper estimate in the slope is valid. Fix $K$ for the whole box.
The right side minus the left is convex in the angles, being
an affine function plus positive parts of squares of nonnegative
convex functions shifted by constants. For each endpoint of
$x_i$ maximize the summands including $-Kx_j$ independently
at the two endpoints of $x_j$.

\begin{lemma}\label{l:midrun}
No box with $b=4,5$ satisfies the necessary conditions above.
\end{lemma}
\begin{proof}
The verifier covers $-1\le q\le1$ and all $r_i,x_i\in[0,1]$,
using the radius and angle sums, sorting only the radii.
It bounds $e$ by rounding the identity in \eqref{eq:allow}
outwards, also using $e_0$ for $q\ge0$.
In \eqref{eq:quadratic} it rounds $e/2$ up, caps the single-site
budget at one plus this quantity, and decreases $\lambda$ accordingly.
To bound $V$ it can also add the known total deficit $1-t$ to
$ne/2$ and an upper bound on $\sum(G(r_i,x_i)-1+r_i)$.
These last summands increase with $r_i$ for $x_i\le1$,
and their derivatives in $x_i$ are at most $r_i$ on that range.
One may therefore evaluate them at the lower angular endpoints
and charge at most $\max u_i$ per unit of remaining angular
budget. When deleting a site the calculation subtracts a
\emph{lower} bound on its budget and caps the remainder as above.
For a box with lower $q$ endpoint $q_-$ put $c^+=(1-q_-)/4$.
The bound subtracted, rounded down, is
\[
         1-u_i+u_i l_i[1-c^+u_i(2-l_i)] .
\]
Indeed $c_0\le c^+\le1/2$, and with $c^+$ the function $G$
is nonincreasing in radius and nondecreasing in angle on the
unit square.
All tests use lower bounds on required sums and upper bounds
on what is available. See Section~\ref{s:replay} for the
strict exclusions on the four initial sign boxes.
\end{proof}

\section{Four unit light sites}\label{s:last}

For $b=3$ we keep the same comparison for all four rows,
including the changes of radius in Lemma~\ref{l:orient}.
The price is that the heavy vector in the comparison can be
longer. We first compute the resulting error in the variance.

\subsection{The extra length}
Use \eqref{eq:flex} and put $\eta=u/a$. Recall that
$Y_i=1+\ip{E'}{F_i}\ge x_i$ and $C_{ij}=|F_i-F_j|^2$.
Since $u\le d=4-a$ we have
$\eta\le4/a-1\le\sqrt2-1$. Since $|aE'+F_i|\le3$, we have
$2a(1-Y_i)\ge1+q+au$, so $0\le Y_i\le1$.
Squaring the balance identities gives, for each $i$,
\begin{align}
 \sum_{j\ne i} C_{ij}&=2(d+aY_i),\nonumber\\
 \sum_{\substack{j<k\\j,k\ne i}}C_{jk}
          &=2d+a\left(\sum_{j\ne i}Y_j-Y_i\right).           \label{eq:faces}
\end{align}
Call these the four stars and their complementary triangles.

\begin{lemma}\label{l:finiteheight}
Suppose the price of $TE,re_i,se_j$ is at most $S=T+D'$.
Write
\[
 d_i=\sqrt{T^2+2Tr(1-Y_i)+r^2},\quad
 d_j=\sqrt{T^2+2Ts(1-Y_j)+s^2},\quad B=2S-d_i-d_j .
\]
If $0<r,s\le1$, $D'\ge1$ and $T\ge3$, then
\begin{equation}\label{eq:height}
 (r-s)^2+rs C_{ij}\le\frac{B^2}{1-K\eta},\qquad
 K=(1-3/T^2-2/T^3)^{-1}.
\end{equation}
If the price bound holds for arbitrarily large $T$ with fixed
$D'$ and fixed $r,s>0$, then without the other restrictions
\begin{equation}\label{eq:infty}
 (r-s)^2+rs C_{ij}\le
   \frac{[2D'-r(1-Y_i)-s(1-Y_j)]^2}{1-\eta}.
\end{equation}
In both statements the numerator before squaring is nonnegative.
\end{lemma}
\begin{proof}
Put $L^2=(r-s)^2+rs C_{ij}$ and take minimizing probabilities
$x,y,z$ in \eqref{eq:variance}, with $x$ on the heavy point.
By \eqref{eq:conevar} and the support comparison,
\[
 4xyzS^2\ge xy d_i^2+xz d_j^2+yz L^2-\eta T^2x^2 .
\]
Only the squared norm of the resultant uses the longer vector.
The second moment uses the true lengths. The error is therefore
quadratic in $x$. By Cauchy--Schwarz,
\begin{equation}\label{eq:heightcost}
 L^2\le B^2-\frac{(2Sx-B)^2}{1-x}
                   +\eta(2Sx)^2\frac{T^2}{4yzS^2}.
\end{equation}
The quantity $\nu$ in \eqref{eq:variance} is at least each
pair distance. Indeed the two corresponding squared distances
alone give this bound by the triangle inequality and
$4x(1-x)\le1$, with $x$ the omitted probability.
In particular $\nu\ge T$, since the real heavy distances
dominate $d_i,d_j\ge T$. Also $S\ge d_i,d_j$, giving $B\ge0$.
The minimizing-mass bounds following \eqref{eq:variance} yield
$2Tx\le r+s$ and $4yz\ge1-2x$.
Thus in the first case $T^2/(4yzS^2)\le K\le27/16$,
and $K\eta\le(27/16)(\sqrt2-1)<1$.
Replacing $1-x$ in the negative term by one and completing
the square in $2Sx$ gives \eqref{eq:height}.
In the second case $x=O(1/T)$ and the last factor in
\eqref{eq:heightcost} tends to one, since $y,z\le1/2$.
Complete the square as before and pass to the limit.
\end{proof}

\subsection{The original and extended edges}

Let $e\ge2\eps$ and put
\[
 U_i(T,y)=1+T-\sqrt{T^2+2Tr_i(1-y)+r_i^2}.
\]
Transport allows the heavy radius to increase while retaining
the same bound on the excess price. Use $T=\max(3,h)$ and
$D'=1+e/2$ in Lemma~\ref{l:finiteheight}. This gives
\begin{equation}\label{eq:normaledge}
 C_{ij}\le\frac{1}{r_ir_j}
 \left(\frac{[U_i(T,Y_i)+U_j(T,Y_j)+e]^2}{1-Ku/a}
                         -(r_i-r_j)^2\right).
\end{equation}

For each pair among $1,2,3$, apply Lemma~\ref{l:orient} with
$i=0$ and $L=6/5$. For at least one order $j,k$ of that pair use
\[
 g_1=\frac2{4+a},\qquad
 A_{jk}=\pos{\frac{r_k(1-Y_k)-r_j}{2}
                 +\frac{(r_j+r_k)g_1}{4}},\qquad
 B_k=r_k g_1/6,\qquad
 \sigma=\frac{A_{jk} B_k}{A_{jk}+B_k}.
\]
Indeed $g_1\le1/M$. With masses $2,1,1$ on the heavy point and
$j,k$, \eqref{eq:mass} bounds the two-light excess from below by
$(H_j+H_k)/2+d_{jk}/4$. Subtract the single-light excess
$(r_j+H_j)/2$ and use $H_k\ge r_k(1-Y_k)$,
$d_{jk}\ge(r_j+r_k)/M$. Thus $U\ge A_{jk}$ in
\eqref{eq:orient} and the loss there is at least $\sigma$.
Increase the heavy radius after this exchange and apply
\eqref{eq:infty} with $D'=1+e/2+r_j/5-\sigma$. We obtain
\begin{align}
 B'&=2+e-r_0-r_j+r_0Y_0+r_jY_j+r_j(1+Y_j)/5-2\sigma,
                                                        \nonumber\\
 C_{0j}&\le
 \frac{(B')^2/(1-u/a)-(6r_j/5-r_0)^2}{(6/5)r_0r_j}.
                                                      \label{eq:strechedge}
\end{align}
The new bound and \eqref{eq:normaledge} concern the very same
$C_{0j}$. The extended list need not be an extremum.

For every light subset $S$ of size $m\ge2$, use
\[
 V_S=\sum_{i\in S}\bigl(e/2+U_i(h,Y_i)\bigr),\qquad
 \lambda=(1-q_+)/(2+e).
\]
Since $0\le U_i(h,Y_i)\le1$, Lemma~\ref{l:unitmass} yields
$P_S\le mV_S-\lambda V_S^2$.
For lower bounds sum the estimates $L_{ij}$ in
\eqref{eq:lightedge}. On the full list further use
\begin{equation}\label{eq:extra}
 P_{\rm all}\ge\sum_{i<j}L_{ij}
  +\pi\pos{7-q-\sum_{i<j}
        \frac{(L_{ij}^2-(r_i-r_j)^2)_+}{r_ir_j}},\qquad
 \pi=\min_{i<j}\frac{r_ir_j}{r_i+r_j+L_{ij}} .
\end{equation}
This is the cost estimate of Section~\ref{s:middle} with a
common lower price, by \eqref{eq:truechord}--\eqref{eq:trueupper}.
It uses real directions. The six $C_{ij}$ are used only in
the model constraints.

\subsection{A linear test on the angular variables}

\begin{lemma}\label{l:fourrun}
The conditions just obtained exclude $b=3$.
\end{lemma}
\begin{proof}
The program \code{four.cpp} subdivides the $q$ and $r_i$
intervals as in Section~\ref{s:middle}, but uses intervals
$[l_i,h_i]$ for $Y_i$. We detail the simultaneous test.
Put $\xi_i=Y_i-l_i$ and $\xi_4=u$. We have
$\sum_{i=0}^4 \xi_i=s:=d-\sum l_i$.
When replacing $d$ by an upper bound in this identity, add all
the extra slack to $\xi_4$. This only enlarges the edge bounds.
In \eqref{eq:faces} we use separate lower estimates of the
right sides. We seek necessary affine inequalities
$A+\sum p_i\xi_i\ge0$.

First, with $\rho=r_i/T$,
\[
 U_i(T,y)=1-r_i\frac{2(1-y)+\rho}
                       {1+\sqrt{1+2\rho(1-y)+\rho^2}} .
\]
It decreases separately with $r_i,\rho$ on $0\le y\le1$,
the latter by the secant slopes of the convex norm.
Insert lower bounds on both and take the chord of this convex
function of $y$ on $[l_i,h_i]$. Its slope is $2r_i$ divided
by the sum of the two endpoint square roots. Use the same
rule at $h$ for the mass estimates. Given a lower bound $P_0$
on $P_S$, use the upper tangent of $mV_S-\lambda V_S^2$ at
$v_0=P_0/m$ rounded down. Its slope is nonnegative since
$P_0\le m(m-1)$ in a feasible box. This gives eleven affine
tests, one per subset.

For the bounds on the six chords, the expression before
squaring is bounded above by $B_0+Z$ with $B_0\ge0$ and
$Z=\alpha_i\xi_i+\alpha_j\xi_j\ge0$. The denominator has
the form $\beta=1-c\xi_4$ with $c=K/a$ or $1/a$.
Both remain positive on the entire simplex, even at $q=-1$.
The following affine upper bound is useful.
\begin{align*}
 L&=\max\{B_0+s\max(\alpha_i,\alpha_j),B_0/(1-cs)\},\\
 (B_0+Z)^2/\beta&\le B_0^2+(B_0+L)Z+B_0Lc\,\xi_4 .
\end{align*}
Indeed $(B_0+Z)/\beta\le L$ by checking the vertices. Write
the square quotient as $B_0(B_0+Z)+(Z+B_0 c\xi_4)(B_0+Z)/\beta$.
Subtract the lower bound for the squared radius difference,
allow a negative constant term to increase to zero, and divide
by a lower bound for the radius product. Add the resulting
coefficients for each of the eight equations \eqref{eq:faces},
subtracting the required lower estimates.

For any common multiplier $p$ and bounds $a_i\le\xi_i\le b_i$,
each affine test requires
\[
 D=A+ps+\sum_i\max_{a_i\le v\le b_i}(p_i-p)v\ge0 .
\]
In fact, writing $v_i=p_i-p$, the gap between $D$ and the
affine test equals
\[
 \sum_{v_i>0}v_i(b_i-\xi_i)+\sum_{v_i<0}(-v_i)(\xi_i-a_i).
\]
Each loss is nonnegative and at most $D$ at a feasible point.
With $\lceil x\rceil_Q=\lceil Qx\rceil/Q$, the simultaneous
updates preserving every such point are
\[
 a_i\gets\max\{a_i,b_i-\lceil D/v_i\rceil_Q\}\quad(v_i>0),
 \qquad
 b_i\gets\min\{b_i,a_i+\lceil D/(-v_i)\rceil_Q\}\quad(v_i<0).
\]
The code chooses the
multiplier at the threshold obtained by filling the available
total in decreasing order of coefficients. It performs at most
four rounds of this contraction.

For boxes contained in $q\ge1/2$ the program also checks
\eqref{eq:strechedge}. For a proposed orientation replace
the single edge contribution in the two stars and the two
complementary triangles containing that edge. Maximize each
modified affine test over the contracted box with the fixed
sum, by filling in decreasing coefficient order. Reject a
pair only if neither orientation passes. These operations
leave no unresolved box on either sign interval.
\end{proof}

This completes the proof of Theorem~\ref{t:median}, subject to
the finite verifications specified in the next section.

\section{Finite verification}\label{s:replay}

Table~\ref{tab:replay} gives the entire list of programs used
in the proof. Appendix~\ref{s:programs} reproduces their
source in full. No preprocessing or input data are needed. All tests concern closed boxes of \emph{real}
parameters. The integer scale specifies an arithmetic precision,
not a discretization of the set to be proved empty.

\begin{table}[ht]
\centering
\begin{tabular}{llrr}
\hline
Source & Case & Scale & Counts\\\hline
\hyperref[prog:five]{\code{five.py}} & Section~\ref{s:five}, two ranges & $10^{10}$ & $3\,739,\ 233$\\
\hyperref[prog:fixed]{\code{fixed.py}} & Section~\ref{s:heavy} & $10^{10}$ & $1\,261$\\
\hyperref[prog:triple]{\code{triple.cpp}} & $q\le0$ & $2^{22}$ & $553,\ 20\,453,\ 413\,135$\\
 & $q\ge0$ & $2^{22}$ & $484\,743,\ 5\,679\,853,\ 521\,355\,305$\\
\hyperref[prog:pivot]{\code{pivot.py}} & Section~\ref{s:full} & $2^{32}$ & $4\,467,\ 118\,433$\\
\hyperref[prog:continuum]{\code{continuum.py}} & $b\ge6$ & $6\cdot2^{40}$ & $47\,863$\\
\hyperref[prog:mid]{\code{mid.cpp}} & $b=4$ & $2^{21}$ & $694\,289,\ 185\,201\,559$\\
 & $b=5$ & $2^{21}$ & $185\,665,\ 4\,317\,107$\\
\hyperref[prog:four]{\code{four.cpp}} & $b=3$ & $2^{21}$ & $31\,426\,609,\ 100\,801\,469$\\
\hline
\end{tabular}
\caption{Replay counts. For a sign split the negative interval
comes first. For three light sites each row lists two, one and
zero nonunit light weights, in that order. Counts are calls to
the outer box test. In \code{five.py} boxes outside the triangular
domain are skipped and the four additional polynomial tests have
degrees $12,12,12,14$ in the second variable.}
\label{tab:replay}
\end{table}

\paragraph{Arithmetic.}
At scale $Q$, an endpoint $k$ means $k/Q$. Multiplication and
division use integer floor or ceiling in the enclosing direction.
For example an upper bound on a product of two nonnegative
upper endpoints $k,l$ is represented by $\lceil kl/Q\rceil$.
A lower bound on the square root is the largest integer $m$
with $m^2\le kQ$ and $m+1$ supplies an upper bound.
The C++ programs use a floating-point square root only to
initialize an integer loop that checks both neighboring squares.
A possibly negative radicand in a lower bound is replaced by
zero only when the quantity under study is known to be nonnegative.
The Python programs use arbitrary precision integers. Assertions
must be enabled. The polynomial test uses exact rational
coefficients in SymPy.

The C++ calculations use 64-bit signed integers, with one
explicit unsigned numerator in the computation of $1/P$.
In the two programs at scale $2^{21}$ this numerator can equal
$2^{63}$ before the division. The denominator and the increment
for upward rounding are less than $2^{27}$. The most closely
bounded signed product for the finite height in \code{four.cpp}
is $u^2(3Q+2u)$ with $u\le\lceil Q/3\rceil$. Including the
rounding offset it is below $3.76\cdot10^{18}$.
The reported runs used GCC 15.1 with
\code{-std=c++17 -O3 -ftrapv} to trap signed overflow.
Run each program without arguments.
The Python replay used Python 3.14 and SymPy 1.14.

\paragraph{Coverage.}
A test either excludes the entire box, possibly after tightening
necessary conditions, or passes closed subboxes to the same test.
A split at an integer midpoint includes it in both children.
For example, in \code{four.cpp} and \code{mid.cpp} the ordered
radii with bounds $[l_i,u_i]$ satisfy
\[
 r_i\le\frac{b+\bar t-\sum_{j<i}l_j}{n-i},\qquad
 r_i\ge\frac{b+\underline t-\sum_{j>i}u_j}{i+1}.
\]
Upper endpoints are rounded up and lower endpoints down.
Both programs start with the two sign intervals and $[0,1]$
for every other variable. The endpoints $q=\pm1$ enter only
through enclosing inequalities. For example the reciprocal
of the heavy radius in the negative interval of \code{four.cpp}
is bounded below using the upper endpoint of $q$, capping
the lower bound at three. No evaluation at infinite radius is
required. Termination at a depth or precision limit can never
certify a box. If an inner test fails, the box remains under consideration.
All boxes were resolved.

\paragraph{Verification procedure.}
Language models were used to develop candidate inequalities,
design the subdivisions, implement the tests, and look for
errors in both proofs and code. Each positive computational
claim here requires a complete run of the corresponding
explicit program. No model predictions enter the tests.

\appendix
\tocgroup{Geometric inputs and verification programs}
\section{Integral spectral geometry}\label{sec:foundations}

We develop the integer version of \cite[Sections 2--5]{EG}.
We use the integral shifted crossing \cite[Theorem 4.1]{EG}
and, only for the lower bound, a spectral plane over a field.

\subsection{The spectrum and compatible placements}

Fix $k\ge2$. An integer tensor $T$ is positive if
$\mathbf1\preceq T$, equivalently if its entries have greatest
common divisor one. Necessity follows by contraction.
For sufficiency flatten the first slot against the rest.
The first Smith invariant is one. The first row in Smith form
therefore stays primitive on undoing the column operations.
Thus a contraction of the first slot leaves a primitive array.
Induct on the number of slots, starting with B\'ezout's identity.
Consequently positivity is unchanged by grouping or splitting
slots. The covectors giving a unit are primitive and extend
to unimodular changes of basis on the original slots, so a
unit entry can be arranged before moving any indices.

Take positive tensors up to integral changes of basis on each
leg, with a formal zero below all tensors. Direct sum and
tensor product give a commutative semiring, and restriction
respects both operations by taking direct sums and products
of the local maps. On diagonal tensors the order is the
ordinary order of their sizes, by projection and matrix rank
across a nontrivial cut over $\mathbb Q$. For positive $X,Y$
we have $X\preceq\mathrm R_\Z(X)\mathbf1\preceq\mathrm R_\Z(X)Y$.
Thus restriction is a Strassen preorder.

The spectrum of monotone unital semiring homomorphisms
$F$ to the nonnegative reals is compact in the product topology.
Each coordinate is bounded by rank and the conditions are closed.
Matrix rank on a cut after reduction to a field gives an example.
For positive tensors we have the duality of
\cite[Theorem 2.6]{Sheshadri},
\begin{equation}\label{e:duality}
 \begin{gathered}
 \tR_\Z(T)=\sup_F F(T),\\
 [F(X)\le F(Y)\ \text{for all }F]\quad\Longrightarrow\quad
 X^{\otimes n}\preceq u_nY^{\otimes n},\qquad u_n^{1/n}\to1 .
 \end{gathered}
\end{equation}
Indeed the second line is Strassen's theorem in its semiring
form \cite[Definition 2.1 and Corollary 2.4]{ZuiGraph},
with positive integer direct-sum multiplicities $u_n$.
For $s=\sup_F F(T)$, apply it to $T^{\otimes m}$ and the
diagonal of size $\lceil s^m\rceil$. First letting $n\to\infty$
gives $\tR_\Z(T)\le\lceil s^m\rceil^{1/m}$, then let
$m\to\infty$. The reverse inequality follows by evaluating
a rank decomposition of each power. We take logarithms
only for positive tensors in this construction.

We can evaluate arbitrary arrays by
\[
                        f(T)=F(1\oplus T)-1.
\]
This is the unique additive extension and is nonnegative by
restriction. Comparing the two groupings of
$1\oplus T\oplus1\oplus S$ gives additivity. Expanding
$(1\oplus T)(1\oplus S)$ gives multiplicativity. Adjoining the
unit preserves restrictions, so $f$ preserves the order.
By additivity and restriction, arrays with zero entries
everywhere have value zero. A nonzero array may also have
value zero. We continue to write $F$ for the extension. The
value of a sum of local images is bounded by the sum of the
source values, by restriction from a direct sum.

Proceed as in \cite[Section 2]{EG}. Give a finite set of
parties prices $\mathcal H=\log_2 F$ on positive tensors.
Evaluate tensors on a subset $S$ with trivial legs elsewhere,
writing $G$ for the evaluation. For a diagonal on $S$ of size $q$
the value is $q^e$ for some $e\ge0$, by monotonicity and
multiplicativity (compare powers with consecutive powers of two).
If $e=0$ the rank bound gives value one on all positive tensors
there. Otherwise $G^{1/e}$ is a spectral point on $S$. Indeed, in
the $n$th power of a direct sum on $S$, the terms with $j$ copies
of the first summand $U$ form a block of value
$\binom nj^eG(U)^jG(V)^{n-j}$. Each block is a restriction,
and ordinary addition costs at most the sum of the values, since
it is a restriction of the direct sum on all parties. Taking
$n$th roots and comparing the largest term with the binomial
sum after taking $1/e$ powers gives additivity. This also handles
several indices at one site, since grouping leaves the mixed
direct-sum blocks zero.

Supplying a wire moves an index by contraction, so the price
change is bounded by the wire length times the log dimension.
This gives the triangle inequality, allows identification at
distance zero, and bounds any common-label price between diameter
and spanning-tree length. Moving all legs of a positive array in each zero-distance
class to one representative preserves its price in both
directions. A positive tensor supported on one class has price
zero. The transport bound also gives prices on completions
and rescaled pointed ultralimits by taking limits for each
fixed positive array on convergent or representing lists. Prices stay
bounded by moving all indices to one site and are independent of
representatives. Move slots that coalesce in the limit to
one representative in each class before grouping them.
The transport error tends to zero. If all slots coalesce,
the price tends to zero. Otherwise the shared price is
eventually bounded away from zero by the diameter bound.
Exponentiating the prices divided by the shared price thus
gives coordinatewise convergence of normalized evaluations
on positive arrays. Their spectral identities and inequalities
pass to the limit, as does compatibility of prices on subsets.
The extension by adjoining the unit is then available again.
This requires no logarithm at a coordinate of value zero.

A \emph{spectral space} in this paper is a metric space with
these compatible prices. On each finite set of distinct
sites of positive diameter the prices of positive tensors are
$\delta(S)\log_2 F_S$, with $F_S$ a normalized integer
spectral point. Prices on one site are zero. Inserting trivial
legs and grouping slots placed at one site are understood.
The binary wire $\wire_{ij}(2)$ between sites $i,j$ has price
$d(i,j)$. These rules imply all the transport and limit
properties just described. A finite list may have repetitions.
For instance the binary label shared by a list with repeated
sites is equivalent under local maps to the binary label on
the underlying set. A field spectral space in the sense of
\cite{EG} gives such a system by base change.

\subsection{Adding midpoints}

We adapt the midpoint argument of \cite[Theorem 3.1]{EG}.
Given a normalized point $F$ on the old parties, introduce a
new party $p$ and prescribe the old values on all positive
arrays with trivial new leg. Prescribe the values of the two
new binary wires to $a,b$ to be $F(\wire_{ab}(2))^{1/2}$.
Let $f$ denote the resulting multiplicative targets on formal
products of these arrays and wires.

If a product has old factor $T$ and the new wires occur $u,v$
times, any contraction at $p$ is a local image of
$T\wire_{ab}(2^{\min(u,v)})$. Indeed every rectangular
integer matrix factors through the identity of the smaller
size. The source is positive and has old value at most the
target. When $u=v$ the identity pairing realizes equality.

Suppose no extension achieves all the prescriptions. By
compactness there is a finite obstructing list $G_i$ with
targets $t_i$, in which we include both new wires once each.
As in \eqref{eq:penalty}, minimizing the sum of
$v_i/t_i+t_i/v_i$ and using rational approximation gives
positive integers $a_i,b_i,c$ with
\[
 \sum_i(a_i t_i+b_i/t_i)<c<
 \min_{F'}\sum_i(a_i F'(G_i)+b_i/F'(G_i)).
\]
Put $M=\prod_iG_i$, $M_i=\prod_{j\ne i}G_j$ and let
$Y$ be the direct sum of $a_i MG_i$ and $b_i M_i$ over $i$.
By \eqref{e:duality}, $(cM)^n\preceq u_nY^n$.
On the target contract the copy register at $p$ by all ones
and use the identity pairing on the two equally frequent
wires. Pull the contraction back and bound each source branch
before the remaining local maps. The old value then satisfies
\[
       (cf(M))^n\le u_n f(M)^n
                         \left(\sum_i(a_i t_i+b_i/t_i)\right)^n ,
\]
a contradiction upon taking roots. The old diagonal retains
value two at size two, so the old normalization is unchanged.
All old positive values are preserved simultaneously.

For an arbitrary old space direct the finite subsets containing
two distinct endpoints by inclusion. Normalize by their
shared price for the finite construction, then restore this
factor. Take a pointed ultralimit along an ultrafilter containing
all tails, using one endpoint as basepoint. Represent an old
site by itself when present and by the basepoint otherwise.
The new point is at the prescribed half distance and each
finite old placement retains its prices.

Well-order the pairs present at the start of a round and perform
the midpoint extensions successively. Take compatible unions at
limit stages, since each finite placement occurs at an earlier
stage. After countably many rounds every pair has a midpoint.

\subsection{Synchronizing interpolation}

We prove joint convexity at a common fraction $t$ of the moves,
the case of \cite[Proposition 3.3]{EG} used here. Work in the
normalization of the finite set of sites. Mark a leg of dimension
$q>1$ going from $A$ to $B$ at distance $d>0$, with interval point
$C$ at fraction $t$. In the $n$th power the leg has dimension
$Q=q^n$. On exterior degree $\ell$ of the $Q$-dimensional space
use left wedge $L_i$ and dual contraction $D_j$, so
$D_jL_i+L_iD_j=\mathbf 1_{i=j}I$ over $\Z$.
Let $R=\binom Q\ell$ and $R_\pm=\binom Q{\ell\pm1}$.
Adjoin an $AB$ wire of size $R$ and replace the old index $j$
by $i$ using this identity between the two ends. In the first
term one can put $L_i$ at $C$ and $D_j$ at $B$, using wire sizes
$R,R_+$ on $AC,CB$. In the second put $D_j$ at $A$ and $L_i$
at $C$ with sizes $R_-,R$. Thus
\[
 F(T_C)^n\le F(T_B)^n(R_+/R)^{(1-t)d}
             + F(T_A)^n(R_-/R)^{td}.
\]
For any $|c|\le d\log_2 q$ choose $\ell$ with
$d\log_2(R_\pm/R)/n=\pm c+o(1)$. For $c>0$ take
$\lfloor Q^{1-c/(d\log_2 q)}\rfloor$, for $c<0$ the complementary
degree for $-c$, and otherwise a middle degree. The binomial ratios
verify the claim. Taking $c=\log_2(F(T_A)/F(T_B))$, allowed by
transport, proves single-leg convexity.

Induct on the number of moving legs. Treat the first and the
remaining legs as two groups, each having endpoint choices $0,1$.
By induction the estimate with independent choices for the groups
holds. To synchronize them, maintain a table $N_{ij}$ of upper
bounds on prices at the four endpoint placements after subtracting
adjoined wire costs and dividing by $n$, up to $o(1)$. Initially
these are the four original prices. Set $D_j=N_{0j}-N_{1j}$ and
$c=(D_0+D_1)/2$. Apply the exterior split above to the first mark
only, leaving its replacement free to move. The two terms have
tables
\[
 \begin{array}{ll}
 N^+_{0j}=\min(N_{0j},N_{1j}+c),&N^+_{1j}=N_{1j},\\
 N^-_{0j}=N_{0j},&N^-_{1j}=\min(N_{1j},N_{0j}-c).
 \end{array}
\]
Indeed write the current tensor as $\sum_j U_j\otimes e_j$,
including all earlier auxiliary indices in $U_j$. The split is
\[
 \sum_i U_i\otimes e_i\otimes I_R
 =\sum_{i,j}U_j\otimes e_i\otimes D_jL_i
  +\sum_{i,j}U_j\otimes e_i\otimes L_iD_j.
\]
In the first term placing $i$ at $A$ allows both operators at
$A$ with the original wire, or $L_i$ at $A$ and $D_j$ at $B$
with an $R_+$-wire. At $B$ both can act at $B$. The other
term gives the opposite choices with an $R_-$-wire. Subtract
the exact cost of the $R$-wire. In either term $i$ is again
a free index of dimension $Q$, so we may iterate.
The new differences are $\min(D_j,c)$ and $\max(D_j,c)$.
Thus the transport range for $c$ persists and the oscillation
halves. By the greatest common divisor criterion we may arrange
a unit entry before the first split. Let $j_*$ be the
moving index of a unit entry. On the exterior basis of
subsets $S$ of size $1\le\ell<Q$,
\[
 (D_jL_i)_{S,S}=\one_{i=j}\one_{i\notin S},\qquad
 (L_iD_j)_{S,S}=\one_{i=j}\one_{i\in S}.
\]
Choose $i=j_*$ and respectively exclude or include it in $S$.
Both children retain a unit entry, even with all auxiliary
indices retained recursively.

At each leaf apply single-leg convexity to the
first mark and the induction hypothesis to the others, keeping
the auxiliary indices fixed. This bounds the normalized price
after wire subtraction by the independent average of the leaf
table up to $o(1)$. After fixed depth the difference between the independent
and synchronized averages on each leaf is
$t(1-t)(D_1-D_0)$ there, arbitrarily small in absolute value.
Every entry only decreased. Auxiliary costs cancel and each split
costs at most $1/n$ in the normalized log sum estimate. Let $n$
tend to infinity before increasing the depth. This proves joint
convexity, omitting constant or one-dimensional moves.

For a binary wire this proves convexity of distance and uniqueness
of interval points. In particular midpoints depend continuously
on the pair, extend to the completion of the union constructed
above, and give geodesics by dyadic interpolation.

\subsection{From the integral crossing to curvature}

We use the following integral identity from
\cite[Theorem 4.1]{EG}. For $t,u>0$, $S=t^2+u^2$ and
$|\lambda|<S$ there are two independent wires
$X_+X_-,Y_+Y_-$ of log dimensions $nt+o(n),nu+o(n)$
whose product is an ordinary sum of two tensors. Each has
an integer matrix factorization of inner dimension at most
$2^{n\sqrt{S\pm\lambda}+o(n)}$ across
$X_+Y_\pm\mid X_-Y_\mp$, respectively. It is essential that
these are integral factorizations. The output tensors need
not be positive. We bound the value of their sum by the values
of two positive wire networks supplying the factorizations.

For clarity we give the ensuing metric argument of
\cite[Lemma 4.2 and Theorem 4.3]{EG}.
Now suppose each finite subset of a normed plane is spectrally
realizable up to scale. At smooth unit vectors $x,y$ let $f,g$
be the norm derivatives. Put $A_\pm=\|tf\pm ug\|_*$.
If $A_+^2+A_-^2>2S$, choose
$S-A_-^2<\lambda<A_+^2-S$ with $|\lambda|<S$,
possible since $A_\pm^2\le2S$. Place the wires at $\pm x,\pm y$.
For each cut factorization use centers $\pm\eps z_\pm$, with
$z_\pm$ a unit vector maximizing $tf\pm ug$. Transport the
terminal indices from the centers and use one wire for the
internal rank. The respective prices divided by $2n$ in the
given metric are bounded by
\[
 t\|x-\eps z_\pm\|+u\|y\mp\eps z_\pm\|
       +\eps\sqrt{S\pm\lambda}+o_n(1).
\]
Both are strictly below the original $t+u$ for small fixed
$\eps$ and large $n$. Use a single realization of all four
terminals and both pairs of centers, rescaled to the given
metric, before varying $n$. Ordinary addition costs only $O(1)$
before division, a contradiction. The closed convex hull of
the derivatives is the dual unit ball since differentiability
points are dense and approaching any unit vector gives the
correct support value. Joint convexity therefore extends the
squared inequality to the dual ball. Scaling and substituting
the sum and difference give the parallelogram law on the dual,
so the plane is Euclidean.

To derive the CAT(0) midpoint inequality take the midpoint $o$
of $x,y$ and a third point $z$. Take a pointed ultralimit after
multiplying distances by $n$ and using the three segments out
of $o$ at parameters $r/n$ on the original unit time interval.
Each pair of resulting rays $a,b$ has $d(a(r),b(r))=cr$,
since the original distance divided by the parameter is
nondecreasing. Their interpolations form a Euclidean sector,
possibly degenerate, as follows. Send $(u,v)\ge0$ to the point
at fraction $v/(u+v)$ from $a(u+v)$ to $b(u+v)$, with the
origin sent to $o$. To see that the map preserves affine
interpolation, consider an interpolated pair $(u,v)$. Convexity
bounds the distances of the interpolated image from these two
boundary points by $cv,cu$. Their sum is the full distance,
forcing the claimed image by uniqueness. The pullback is a
seminorm distance. Indeed the speed on any interior line is
constant. If $q=(1-s)p+sr$ with $0<s<1$ and $p,q,r$ interior,
compare the interpolations from $p+hv/(1-s)$ and $p$ to $r$.
The speed at $q$ along $v$ is at most the speed at $p$.
For arbitrary interior $p,q$ one can extend the segment slightly
beyond $q$ to find $r$, and likewise with $p,q$ interchanged.
This gives independence of basepoint.
The triangle inequality now gives the seminorm, extending to
the boundary by continuity. In rank two every finite subset of
its plane can be translated into the quadrant, so the rigidity
just proved applies. Lower ranks are Euclidean as well.

Write $a_0=d(o,x)=d(o,y)$ and $b_0=d(o,z)$. For $a_0b_0>0$
let $c_1,c_2$ be the cosines with the third ray in these two
sectors. Comparing the opposite rays at time $T$ via the third
one at time one gives
\[
 2Ta_0\le\sum_{i=1}^2
      \sqrt{T^2a_0^2+b_0^2-2Ta_0b_0c_i}.
\]
Letting $T\to\infty$ gives $c_1+c_2\le0$. Original distances
dominate the limiting ones at time one, hence
$d(x,z)^2+d(y,z)^2\ge2(a_0^2+b_0^2)$, also immediate when
$a_0b_0=0$. This is the CAT(0) midpoint criterion.

\subsection{Coefficients, interpolation and copying}\label{app:copy}

We include the coefficient argument underlying the remaining
price rules. Suppose for $s$ parties that over $\Z((t))$
\[
                   \left(\bigotimes_{i=1}^s L_i(t)\right)Y=X+O(t).
\]
Choose $c_i\ge0$ so $t^{c_i}L_i$ have power series entries.
In the $n$th power extract the coefficient of degree
$n\sum c_i$ after this clearing. The output is $X^{\otimes n}$
and it is a sum of at most $\binom{n\sum c_i+s-1}{s-1}$
local images of $Y^{\otimes n}$. Thus $F(X)\le F(Y)$.
This argument allows integral weight degenerations. To
interpolate on any finite set of monomials, choose
positive integer weights giving them distinct weighted degrees
$e_\alpha$, then use successive powers of the nodes
$t^{e_\alpha}$. The Vandermonde matrix is invertible in $\Z((t))$
since each node difference is a signed power of $t$ times a
series with constant term one.
Concretely, for $h$ output monomials and separating weights
$w_i$, evaluate at the $h$ tuples $(t^{jw_i})_i$,
$0\le j<h$. The matrix has entries $t^{j e_\alpha}$.
Evaluation of all inputs, pointwise multiplication, and
interpolation of the output give a local image of a diagonal
of size $h$ over the Laurent series ring. Coefficient
extraction gives $F(M)\le h$ for the multiplication table
$M$ at any positive-rate placement, after normalization.
It gives a price bound, with no assertion about a length-$h$
finite rank decomposition over $\Z$. Integral weight selections
below multiply basis vectors by powers of $t$. Negative local
weights are allowed when all total weights on the support are
nonnegative.

We recall the copying construction of \cite[Proposition 5.2]{EG}
to specify the use of interpolation.
Suppose $r$ readers carry a common basis label $h$ of size $q$.
For one reader use a wire. For $r\ge2$ retain all old indices,
introduce labels $v_j$ at the readers and $g$ at the destination,
all in $\{0,\ldots,q-1\}$, and impose
\[
 A=g-h-\sum_{j=2}^r v_j+(r-1)v_1=0.
\]
The coefficient of $z^{r(q-1)}$ in $z^{r(q-1)+A}$ selects
this equation, using a separate polynomial variable $z$. The exponent splits into
nonnegative local summands $g,q-1-h+(r-1)v_1,q-1-v_j$.
Interpolation thus uses a common diagonal of size $2r(q-1)+1$
on the readers and destination, with the interpolation index
choosing the local maps. On the resulting support,
\[
 (g-h)^2=g^2-h^2-2h\sum_{j=2}^r v_j+2(r-1)hv_1
\]
is a sum of local integer weights. Degenerate to weight zero
by multiplying by powers of a parameter and taking its limit,
valid even for negative local weights since total weights are
nonnegative. Now $\sum_{j=2}^r v_j=(r-1)v_1$, so the local sum
$\sum_{j=2}^r v_j^2-(r-1)v_1^2=\sum_{j=2}^r(v_j-v_1)^2$
selects a free common label on the readers. We have obtained the
desired copy and a diagonal of size $q$ on the readers.
For input with a unit entry these selections retain a unit entry,
by taking equal auxiliary labels. Thus for readers $I$, destination $z$
and the enlarged tensor $T'$ we have
\[
 \mathcal H(T')+\delta(I)\log_2 q
 \le \mathcal H(T)+\delta(I\cup\{z\})\log_2(2r(q-1)+1).
\]
Applying this to powers with $q$ replaced
by $q^n$ proves the incremental copying bound after division by
$n$. Start with the diagonal on $A$. When copying its
label to $B\setminus A$ use only the readers in the nonempty
intersection $A\cap B$ and those added in previous steps.
The incremental bounds telescope to
\[
 \delta(A\cup B)-\delta(A)\le\delta(B)-\delta(A\cap B).
\]

For three sites place wires with labels $0\le i,j,k<N$ on
the edges. The weight $(i+j+k-N+1)^2$ splits over the three
incident pairs. The zero-weight terms form a diagonal of size
$\binom{N+1}2$, since any incident pair determines the third
label. Dividing the price bound by $\log N$ and letting $N$
tend to infinity shows that the three-site price is at most
the semiperimeter.

\subsection{The price on a Euclidean flat}

By monotonicity under restriction, the price of a shared
label cannot decrease when sites are added. Adjoining a point
of the closed convex hull costs nothing. Indeed adjoining
a duplicate is free and one can interpolate between duplicates,
iterate and pass to limits. On a Euclidean flat we now follow
\cite[Theorem 5.3]{EG} to obtain, in the affine span of
any finite set $S$ and with $G$ standard Gaussian,
\begin{equation}\label{eq:meanwidth}
          \delta(S)=\sqrt{2\pi}\,\E\max_{v\in S}\ip{G}{v}.
\end{equation}
On a whole Euclidean flat let $D(K)$ be the price of the
vertices of a polytope. Hull points are free by interpolation,
so $D$ is monotone for inclusion. Common translation leaves
$D$ unchanged by convexity and the uniform spanning-tree bound.
Write $W$ for normalized Gaussian width. For a segment or
triangle $P$, $D(P)\le W(P)$ by the wire formula and the
preceding bound, since the sum of the absolute projections of
the three edges is twice the projected range. Interpolating all
pairs of vertices gives
\[
 D(K+P)\le (1-\eps)D(K/(1-\eps))+\eps D(P/\eps)
 \le (1-\eps)D(K/(1-\eps))+W(P).
\]
Let $\eps\downarrow0$ to get $D(K+P)\le D(K)+W(P)$.

For $I=[0,v]$, the polytopes $K+(j-1)I$ and $K+(j-1)v+I$
share the translate $K+(j-1)v$. Include its vertices in both
lists and use intersecting submodularity to obtain
\[
 D(K+jI)-D(K+(j-1)I)\le D(K+I)-D(K).
\]
Summing gives $m|v|\le D(K+mI)\le D(K)+m(D(K+I)-D(K))$.
Thus segments add exactly. For a triangle $T$, $T-T$ is the
sum of its three oriented edge segments, by their subset sums.
Consequently
\[
 D(K)+2W(T)=D(K+T-T)\le D(K+T)+W(T)\le D(K)+2W(T),
\]
so triangles also add exactly.

For clarity we give the density argument of
\cite[Lemma 5.4]{EG}. If a finite signed measure on the unit
sphere annihilates triangle support functions, differentiate
the support of $\conv(0,v,tw)$ from the right at zero.
Bounded convergence shows that on each closed hemisphere
$v\cdot x\le0$ the restricted measure annihilates $(w\cdot x)_+$
for all $w$, hence also $|w\cdot x|$. Average at $w=G+tz$
with $G$ standard normal. Since $b(s)=\E|G_1+s|$ has
$b''(s)=\sqrt{2/\pi}\exp(-s^2/2)$, its even derivatives at
zero, including order zero, are nonzero. Differentiating shows
all even moments in every direction vanish. By polarization
and polynomial approximation this restricted measure is odd.
It vanishes on the open hemisphere by its support. Such open
hemispheres cover the sphere, so the original measure vanishes.
By duality the linear span is dense.

Approximate the support of $K$ uniformly by a difference of
supports of sums $P,Q$ of scaled triangles. With uniform error $\eta$, each of $K+Q,P$ lies in the
other enlarged by the cube $[-\eta,\eta]^d$ in ambient
dimension $d$. Segment additivity gives
$|D(K+Q)-D(P)|\le2d\eta$ and likewise for $W$.
Triangle additivity gives $D(P)=W(P)$ and
$D(K+Q)=D(K)+W(Q)$. Thus $|D(K)-W(K)|\le4d\eta$,
proving equality. The patch argument
in Appendix~\ref{sec:reduction} now applies.

\section{Reduction to the spectral geometry inputs}\label{sec:reduction}

We derive the patch and entropy rules of \cite{ATG} and
the multiplication comparisons of \cite{MM} from the spectral
facts proved in Appendix~\ref{sec:foundations} and the tangent
construction of Lemma~\ref{lem:tangent-price}. All logarithms
in this appendix are natural.

\subsection{A convex patch and a readable label}\label{sec:patch}

For the patch formula we follow \cite[Theorem 4.2]{ATG}. Let $S$ be a
finite Euclidean set in the patch, put the origin in the relative
interior of its hull and work in its affine span. Write
$W(S)=\sqrt{2\pi}\,\E\max_{v\in S}G\cdot v$.
At each relative interior point $y$ and for each fixed finite set
$A$ in this span,
\[
             \lim_{h\downarrow0}\frac{\delta(y+hA)}h=W(A).
\]
Indeed the tangent of the hull there is the full Euclidean space,
so apply Lemma~\ref{lem:tangent-price} and
the full-flat formula in Appendix~\ref{sec:foundations}. This gives the right derivative at zero
of $D(t)=\delta(tS)$.

For $0<t<1$ and each $v\in S$, take $y=tv$ and
$A=L(S-v)$ with fixed $L>0$. The points $y+hA$ lie in the old hull
for $0<h<t/L$ since
$tv+hL(x-v)=t[(1-hL/t)v+(hL/t)x]$ for $x\in S$.
Adjoin these sets for all vertices at no cost. Insert $(t+h)v$
one vertex at a time. Since $0\in A$, the current set contains
$y+hA$ including $y$. Intersecting submodularity bounds the
increment by $\delta(y+h(A\cup\{v\}))-\delta(y+hA)$.
Sum over $v$ and discard the auxiliary sets and
the old sites. On dividing by $h$ and taking the limit we get
\[
 D'_+(t)\le\sqrt{2\pi}\sum_{v\in S}
 \E\big(G\cdot v-L(\max_{x\in S}G\cdot x-G\cdot v)\big)_+ .
\]
As $L\to\infty$ only the unique maximizing vertex contributes almost
surely. The maximum is nonnegative, and the summands are dominated by
$|G\cdot v|$. Hence $D'_+(t)\le W(S)$. Convexity gives the reverse
inequality from the derivative at zero, proving the patch formula.

For \eqref{eq:label}, we recall the type argument of
\cite[Corollary 4.1]{ATG}. Let $V$ be the readers and $S$ all sites.
For a rational probability vector $\pi$ take $n$ such that $n\pi$ is
integral. Each block has a unit entry.
Restrict $T^{\otimes n}$ to the words of this type at one
reader, which forces the identical word at every reader. The word has
$L=n!/\prod_l(n\pi_l)!$ possibilities. The type restriction retains a product of unit entries.
Expose the word as an extra basis
index at the readers and copy it successively to the other sites.
By the copying bound in Appendix~\ref{sec:foundations} this costs at most
$(\delta(S)-\delta(V))\log L$ in total, by telescoping.
Every site can now reorder the $n$ factors according to the word.
Keeping the word gives a shared label of size $L$ together with the
fixed product of the block powers $T_l^{\otimes n\pi_l}$.
Subtract the copying cost and divide by $n$. Stirling's formula along
multiples of the denominator gives \eqref{eq:label}, first for rational
$\pi$ and then by continuity.

\subsection{The multiplication profile}

We give a proof of the profile formula of
\cite[Lemma 9.1]{MM}, using ordered partial sums for the
total-degree bound.

We work over $\Z$. Fix the occupied sites, including the output,
and let $D>0$ be their shared price. On precisely this set of
sites we write
$F(T)=\exp(\mathcal H(T)/D)$.
Thus $F$ is additive on direct sums and multiplicative on
tensor products. Let $C(L)$ be the value of $F$ on univariate
multiplication with input lengths $L_i\ge1$ (degrees less
than $L_i$).

\begin{lemma}\label{lem:multprofile}
There is a finite continuous coordinatewise nondecreasing
function $P$ on the positive orthant such that
$P(cu)=P(u)+D\log c$ for $c>0$.
For fixed $m\ge1$, let $T_m(n)$ multiply polynomials in
$m$ variables of total degrees at most $n_i$, retaining
all output coefficients. If $N\to\infty$ and
$n_i/N\to u_i>0$, then
\[
 \mathcal H(T_m(n))
 =mD\log N+mP(u)-D\log(m!)+o(1).
\]
In particular $T_1(n)$ gives the profile of $M(n)$.
\end{lemma}

\begin{proof}
We use the following elementary splitting rule.
Suppose a coefficient indexed by input exponents $\alpha_i$
has output exponent $\alpha=\sum_i\alpha_i$.
Choose integer affine functions
$h_i(\alpha_i)=a\cdot\alpha_i+b_i$ with a common linear
part, and put $h(\alpha)=a\cdot\alpha+\sum_i b_i$.
Discard input indices with $h_i=0$. Give the inputs weights
$(h_i)_+$ and the output weight $-h_+$.
The total weight is nonnegative and vanishes exactly when
all signs agree. The output sign distinguishes the two
surviving blocks. Keeping weight zero is a degeneration
by the integral coefficient argument of
Appendix~\ref{app:copy}. Hence $F$ dominates the sum
of the values of these blocks.
The rule may be iterated, or several weights added to
impose simultaneous sign agreements.

This argument applies to slots before grouping them at
their sites. The surviving blocks are direct summands at
every occupied site, even when slots coincide, since each
slot distinguishes the blocks. Unused coordinates can be
removed by local projections and reinserted by embeddings.

Cutting univariate multiplication of lengths $L_i+L'_i$
with $h_i(j)=2(j-L_i)+1$ gives
\[
 C(L+L')\ge C(L)+C(L').
\]
Here translating exponents identifies the second block
with multiplication of lengths $L'_i$.
Also $C$ is nondecreasing by restriction and
$1\le C(L)\le\sum_i L_i$ by the evaluation and interpolation
bound in Appendix~\ref{app:copy}.

For $u>0$ put
\[
 C_*(u)=\sup\{C(L)/s:s>0,\ L_i\in\mathbb Z_{\ge1},
                         \ L_i\le su_i\}.
\]
This is positive, finite, nondecreasing and homogeneous
of degree one, hence continuous by comparison with
$(1\pm\epsilon)u$.
If $L(N)/N\to u$, then
$C(L(N))/N\le C_*(L(N)/N)$.
Conversely, for each admissible $(L,s)$ and
$0<\epsilon<1$, eventually
$L(N)\ge\lfloor(1-\epsilon)N/s\rfloor L$.
Superadditivity gives
\[
 \liminf_{N\to\infty} C(L(N))/N
 \ge (1-\epsilon)C(L)/s.
\]
Thus the limit is $C_*(u)$. Set $P=D\log C_*$. Passing
superadditivity to the limit makes the positively homogeneous
$C_*$ concave. In particular $P$ is jointly concave.

For the multivariate assertion, replace every exponent
vector by its successive partial sums. This additive
change of coordinates identifies the input sets with
\[
 0\le x_1\le\cdots\le x_m\le n_i .
\]
Multiplication on a rectangular box of input side lengths
$L_i$ in every coordinate has value $C(L)^m$ by
factorization.

For an upper bound start with the boxes
$\{0,\ldots,n_i+m-1\}^m$.
Apply the splitting rule to all coordinate differences,
discarding ties. Common strict coordinate orders give
$m!$ direct summands. In the increasing order, subtracting
$(0,1,\ldots,m-1)$ at each input, and the sum of these
translations at the output, recovers exactly the
partial-sum sets above. Permuting coordinates gives the
same identification in every other order. Consequently
\[
 m!\,F(T_m(n))\le C((n_i+m)_i)^m .
\]

For a lower bound fix an integer $r\ge m$ and put
$L_i=\lfloor(n_i+1)/r\rfloor$, eventually positive.
Restrict each coordinate to $\{0,\ldots,rL_i-1\}$ and
split it into $r$ consecutive intervals of length $L_i$
using the cuts $2(x_j-pL_i)+1$, $1\le p<r$.
Keep the cells whose interval numbers are strictly
increasing across coordinates. Each is a full box
inside the partial-sum region, and the sign agreements
separate their outputs. Thus
\[
 F(T_m(n))\ge \binom{r}{m}C(L)^m .
\]
Divide both bounds by $N^m$ and use the univariate
limit. The upper bound tends to $C_*(u)^m/m!$ and the
lower bound to $\binom{r}{m}C_*(u)^m/r^m$.
Letting $r\to\infty$ and taking logarithms proves
the formula.
\end{proof}

\subsection{Homogeneous degree energies and radial contraction}
\label{sec:degree-energy}

We give the degree comparison underlying
\cite[Lemmas 10.1 and 10.3]{MM}, allowing all omitted inputs
to be handled in the same change of variables. We use natural
logarithms throughout this subsection.

Fix an output $O$ and a finite nonempty set $A$ of input slots
with placements $X_i$. For $m\ge1$ write $S_m(r)$ for the space
of homogeneous polynomials of degree $r$ in $m$ variables.
Let $M_m^A(r)$ be the tensor of multiplication
\[
 \prod_{i\in A}S_m(r_i)\longrightarrow S_m\Bigl(\sum_{i\in A}r_i\Bigr).
\]
Each slot has its own degree and fee, even when several slots
occupy the same site. For $f\in\R_{>0}^A$ put
\[
 B_A(f)=
 \sup_{\substack{m\ge1\\r\in\mathbb Z_{\ge0}^A}}
 \frac{\mathcal H(M_m^A(r))-f\cdot r}{m}.
\]
The placement is understood in the notation. A slot of degree zero
can be omitted.

This energy is nonnegative by taking all degrees zero. If the
common-label rate $D$ of the placement is zero, all sites coincide
and $B_A=0$. Otherwise put $R=\sum_i r_i$ and
$\theta=\exp(-\min_i f_i/D)$. The interpolation bound of Appendix~\ref{app:copy}
gives $F(M_m^A(r))\le\dim S_m(R)$. Consequently
\[
 \exp\left(\frac{\mathcal H(M_m^A(r))-f\cdot r}{D}\right)
 \le \binom{m+R-1}{R}\theta^R
 \le (1-\theta)^{-m}.
\]
In particular $B_A(f)$ is finite.

The supremum is unchanged if $m$ is restricted to multiples of
any prescribed positive integer. Indeed, for every $n\ge1$,
$M_m^A(r)^{\otimes n}$ is a restriction of $M_{nm}^A(nr)$.
Use $n$ disjoint groups of variables and keep the specified
multidegrees in those groups. Both the fees and the price of the
tensor power are multiplied by $n$.

\begin{lemma}[Deletion of input slots]\label{lem:degree-delete}
For $\varnothing\ne I\subseteq A$ and $s>0$,
\[
 B_A(f)-B_A(f+s\one)
 \ge B_I(f_I)-B_I(f_I+s\one).
\]
Here $I$ retains its original placements and the same output.
\end{lemma}

\begin{proof}
We prove the equivalent inequality
\[
 B_I(f_I)+B_A(f+s\one)
 \le B_A(f)+B_I(f_I+s\one).
\]
Choose multiplications approximating the two suprema on the left.
By passing to a common multiple we may give them the same number
$m$ of variables. Write their degrees as $r$ on $I$ and $t$ on
$A$, extending $r$ by zero outside $I$. Put
$U=\sum_i r_i$ and $V=\sum_i t_i$.

In the tensor product of these multiplications a common slot
accepts a bihomogeneous form $F_i(u,v)$ of bidegree $(r_i,t_i)$,
and each slot outside $I$ accepts a form $G_i(v)$ of degree $t_i$.
Here $u,v$ are two lists of $m$ variables. At the common slots use
the linear substitutions
\[
              F_i(u,v)\longmapsto F_i(u-v,v),
\]
and at all other slots replace $G_i(v)$ by $G_i(u)$.
Multiply the resulting forms, substitute $u+v$ for $u$ at the
output, and retain bidegree $(U,V)$. The result is exactly
\[
             \prod_{i\in I}F_i(u,v)
             \prod_{i\in A\setminus I}G_i(v).
\]
Indeed the two substitutions cancel on every common slot.
Their product already has $u$-degree $U$, so the projection
takes the term of $u$-degree zero from every $G_i(u+v)$.

Expand the intermediate forms into bihomogeneous components.
For each choice of components let $p_i,q_i$ be their respective
$u$- and $v$-degrees. We have
\[
 p_i+q_i=r_i+t_i,\qquad q_i=0\quad(i\notin I).
\]
The output substitution cannot decrease the $v$-degree, so only
choices with $\sum_i q_i\le V$ can contribute.
Each such summand is a local image of the admissible source
$M_m^A(p)\otimes M_m^I(q_I)$. We estimate the price of this
source, since the image might have zero value. The bound is
\[
 \begin{aligned}
 &m\bigl(B_A(f)+B_I(f_I+s\one)\bigr)
             +f\cdot p+(f_I+s\one)\cdot q_I\\
 &\qquad\le
 m\bigl(B_A(f)+B_I(f_I+s\one)\bigr)
             +f_I\cdot r_I+(f+s\one)\cdot t.
 \end{aligned}
\]

To remove the cost of summation, apply the construction in $nm$
variables per group with degrees $nr,nt$. The resulting map
restricts to the $n$th power of the original tensor product.
There are at most $K_n=\prod_{i\in I}(nr_i+1)$ components.
Price every source $S_\alpha$ on the full placement, inserting
trivial legs. Subset compatibility leaves its price unchanged.
The sum of local images restricts from the direct sum of
their sources, so its price is at most
$\max_\alpha\mathcal H(S_\alpha)+D\log K_n$ for the full
label rate $D$. This costs only $O(\log(n+1))$ extra.
Divide by $nm$ and let $n\to\infty$. The displayed fee comparison
gives the asserted inequality upon taking the two approximations
arbitrarily close to their suprema.
\end{proof}

\begin{lemma}[Radial contraction of the degree energy]
\label{lem:degree-contract}
Choose $0<\rho_i\le1$ and let $X'_i$ be the point at fraction
$\rho_i$ along the segment from $O$ to $X_i$.
Write $B'$ for the energy at the new placement and set
$f'_i=\rho_i f_i$. For every $s>0$,
\[
             B'(f')-B'(f'+s\one)
             \le B_A(f)-B_A(f+s\one).
\]
\end{lemma}

\begin{proof}
First consider adjoining one extra slot at $X'_i$ with fee
$g\ge\rho_i f_i$. Fix $m$, original degrees $r$, and extra
degree $b$. If the extra slot is placed at $X_i$, its form
can be multiplied locally with the original form at slot $i$.
The price is at most
\[
                    m B_A(f)+f\cdot r+b f_i .
\]
If placed at $O$, its form can be multiplied into the output
locally, giving the bound $m B_A(f)+f\cdot r$.
Convexity in the placement of this one slot
(Appendix~\ref{sec:foundations}) gives at $X'_i$ the upper bound
\[
                    m B_A(f)+f\cdot r+\rho_i b f_i .
\]
Subtracting the fees and taking the supremum shows that the
enlarged energy is at most $B_A(f)$. Equality follows by choosing
$b=0$.

Adjoin all the moved slots successively, keeping their originals.
At fees $(f,f')$ the enlarged energy equals $B_A(f)$.
At fees $(f+s\one,f'+s\one)$ it equals $B_A(f+s\one)$, since
\[
                  f'_i+s\ge\rho_i(f_i+s).
\]
Apply Lemma~\ref{lem:degree-delete} to the enlarged list,
retaining only the moved slots. Its common-fee drop dominates
that of the retained list, as required.
\end{proof}

\subsection{From degrees to the continuous energy}

We finish the derivation of \eqref{eq:contract} by proving the limit of
\cite[Lemma 10.2]{MM}. Keep the placement fixed with $D>0$.
For each positive vector $f$ and integer $N\to\infty$,
\begin{equation}\label{eq:bin-limit}
              B_A(f/N)-D\log N\longrightarrow Q(f).
\end{equation}
For a lower bound, take $l$ copies of $T_m(r)$ in disjoint variables
and use a single additional variable to homogenize the product of the
$l$ input polynomials at each slot to degree $lr_i$. Setting the extra
variable to one on output recovers all groups separately. Thus
\[
 B_A(f/N)\ge
 \frac{l}{lm+1}\left(\mathcal H(T_m(r))-f\cdot r/N\right).
\]
Let $l\to\infty$, take $r_i=\lfloor Nmu_i\rfloor$ and use
Lemma~\ref{lem:multprofile} as $N\to\infty$. The lower limit after
subtracting $D\log N$ is at least
\[
      P(u)-f\cdot u+D\left(\log m-\frac{\log(m!)}m\right).
\]
Let $m\to\infty$ and optimize $u$ to obtain $Q(f)$.

For the converse take $lm$ variables in $l$ groups of size $m$.
At each slot put the degree in each group into a bin
$[N(b_i-1),Nb_i)$ with $b_i\ge1$ integral. Expand the tensor as a
sum over all bin patterns. For a specified pattern the multiplication
is a restriction of a product of $l$ maps $T_m(Nb)$, one per group
with its own vector $b$. Indeed the inputs can first be projected
onto their bins and the prescribed total degrees. The total degree
constraint involves only groups within the same input slot, so this
projection is a local map even after grouping coincident slots.
The group outputs
can be multiplied in disjoint variables and projected onto the given
total output degree. Each group accounts for at least $f\cdot(b-\one)$
in fees. Since the spectral value of an ordinary sum is at most the
sum of the values, extending the sum to independent bins in all groups
gives an $l$th power. Taking logarithms, dividing by $lm$ and using
the freedom to require multiples of $m$ gives
\[
 B_A(f/N)\le
 \frac{D}{m}\log\sum_{b\in\mathbb Z_{>0}^A}
      \exp\left(\frac{\mathcal H(T_m(Nb))-f\cdot(b-\one)}D\right).
\]
After division of this sum by $N^m$, the interpolation bound
$F(T_m(Nb))\le\binom{m+N\sum b_i}{m}$ bounds each term by $C_{m,f}(1+\sum b_i)^m\exp(-f\cdot b/D)$.
This is summable for fixed $m$. Use Lemma~\ref{lem:multprofile}
and homogeneity of $P$ to bound the upper limit in
\eqref{eq:bin-limit} by
\[
 D\left(\log m-\frac{\log(m!)}m\right)
 +\frac{f\cdot\one}{m}
 +\frac Dm\log\sum_{b\in\mathbb Z_{>0}^A}
             \exp\left(\frac{mP(b/m)-f\cdot b}D\right).
\]
For $0<\zeta<1$ the last term is at most
\[
 Q((1-\zeta)f)-D+
 \frac Dm\log\sum_{b\in\mathbb Z_{>0}^A}\exp(-\zeta f\cdot b/D).
\]
Let $m\to\infty$ and then $\zeta\downarrow0$ to get the matching
upper bound. Apply Lemma~\ref{lem:degree-contract} with fees $f/N$
and surcharge $a/N$. The leading logarithms cancel separately at
each placement, giving \eqref{eq:contract}.

\section{The quadratic mass inequality from multiplication}
\label{sec:mass}

We give an integral profile proof of Zhou's bound
\cite[Lemma 5.1]{ZMass}, namely
\eqref{eq:mass}, following the three-block degeneration of
\cite[Appendix C, Lemma C.28]{Tomar}.
We use natural logarithms and integer multiplication tables. Let $x_1,\ldots,x_n$, $n\ge2$, be a list, with repetitions
allowed, of shared price $D>0$. Put $d_{ij}=d(x_i,x_j)$.
Let $P_i$ be the profile for output at $x_i$ and one input at
each of the other slots. Write $p_i=P_i(\one)$, and use $\one$ for the all-ones vector. Then
\begin{equation}\label{eq:mass-refined}
 \sum_{\substack{i<j\\ d_{ij}>0}}
 d_{ij}\left(1+\cosh\frac{p_i-p_j}{d_{ij}}\right)
 \le \frac{n^2D}{2}.
\end{equation}
Indeed the profile exists by Lemma~\ref{lem:multprofile} and
its joint concavity follows from the superadditivity of $C_*$
proved there.

Fix $i,j$ with $d=d_{ij}>0$. In $P_i$ vary just the width
of slot $j$, setting all other widths to one. Then
$Z(t)=\exp(P_i(\ldots,t,\ldots)/d)$ is concave.
The proof of Lemma~\ref{lem:positive} for a singleton uses
only the profile and the label inequality, with no homogeneity
assumption on the sites. The slots may be grouped after applying
the basis changes.

To bound $Z(n+1)$ from below, take $n-2$ input lengths $N$,
put $S=(n-2)(N-1)$ and take length $3N+S$ at slot $j$.
For $n=2$ the ordinary list is empty and $S=0$.
The output index is $z=y+u$, where $y$ is the index at $j$
and $u\in[0,S]$ is the sum of the ordinary indices.
Split the input at $j$ into consecutive intervals of lengths
$N,N+S,N$, and the output into lengths $N+S,N,N+S$.
Give the middle input interval weight $1$ and the middle
output interval weight $-1$, all other weights zero.
Only a middle input can hit the middle output.
The zero-weight terms therefore match the three pairs of
intervals. The outer blocks are ordinary multiplications with
all input lengths $N$. In the middle block, with indices
$y=N+y'$ and $z=N+S+z'$, we have $y'=z'+S-u$.
Reversing each ordinary index turns this into multiplication
with slots $i,j$ exchanged. This reversal identifies the price
of that individual block and need not act on the other blocks.

Both distinguished sites read the block. Maximizing the entropy
bound \eqref{eq:label} over its probabilities gives the sum
of the three exponentiated prices at scale $d$. Cancel the
common leading term $D\log N$ and let $N\to\infty$ to obtain
\[
 Z(n+1)\ge 2\exp(p_i/d)+\exp(p_j/d).
\]
The chord bound for $Z$, for $0<h<n$, yields
\[
 P_i(\one+h e_j)-p_i\ge
 d_{ij}\log\left(1+\frac h n(1+\exp((p_j-p_i)/d_{ij}))\right).
\]
Here $e_j$ is the input coordinate vector. For coincident sites
the left side is nonnegative by monotonicity. On the other hand,
joint concavity and scaling imply
\[
 \sum_{j\ne i}\big(P_i(\one+h e_j)-p_i\big)
 \le(n-1)D\log(1+h/(n-1)).
\]
Divide by $h$ and let $h\downarrow0$. Summing over $i$ and
combining both orientations proves \eqref{eq:mass-refined}.
In particular
$\sum_{i<j} d_{ij}\le n^2D/4$. For positive rational probabilities repeat sites according to
integer multiplicities, divide by the square of the list length
and use continuity on the closed simplex to obtain \eqref{eq:mass} for all probability vectors.
Zero shared price is immediate.

\clearpage
\section{Verification programs}\label{s:programs}

The following are the complete sources for Table~\ref{tab:replay}.
Only the Python program \code{five.py} needs a package beyond
the standard library. The C++ programs print progress to
standard error and final counts to standard output. A hooked
arrow in the margin continues a long source line. Each \texttt{Program}
environment in the TeX source contains one plain text file.
\subsection{five.py}\label{prog:five}
The two calls to \code{run} check the two ranges in
Section~\ref{s:five}. The second part proves the four
polynomial sign conditions from Section~\ref{s:noheavy}.
The exponent in \code{\_\_pow\_\_} is always two. A product of
two copies of the same interval is a valid enclosure even
when that interval straddles zero.
\begin{Program}
from math import isqrt

Z = 10**10

class I:
    def __init__(s, l, h):
        s.l, s.h = l, h

    def __add__(s, b):
        b = i(b)
        return I(s.l+b.l, s.h+b.h)

    __radd__ = __add__

    def __neg__(s):
        return I(-s.h, -s.l)

    def __sub__(s, b):
        return s + -i(b)

    def __rsub__(s, b):
        return b + -s

    def __mul__(s, b):
        b = i(b)
        p = [x*y for x in (s.l, s.h)
                 for y in (b.l, b.h)]
        return I(min(p)//Z, -(-max(p)//Z))

    __rmul__ = __mul__

    def __pow__(s, n):
        assert n == 2
        return s*s

    def __rtruediv__(s, b):
        assert s.l > 0
        return b*I(Z*Z//s.h, -(-Z*Z//s.l))

    def __truediv__(s, b):
        return i(b).__rtruediv__(s)

def i(x):
    return x if isinstance(x, I) else I(x*Z, x*Z)

def sq(x):
    return I(isqrt(x.l*Z), isqrt(x.h*Z)+1)

def low(x, y):
    return I(min(x.l,y.l), min(x.h,y.h))

def f(x):
    return x/(1+x)

c, Y = i(41)/100, i(64)/100

def ok(b, t, m):
    a = b+t
    s = b+t/2
    H = s+i(1)/2
    K = b/2+t
    z = 1/(2*s)
    q = sq(1-z*z)
    h = sq(1-t*t)
    P = s/q*(1-z*z*t*t)/h
    D = ((1+z)/2*(q-z/(1+q))
         - H*H/P*t*t*(1/(1+h)-z*z)/h)

    if (P.h >= 24*Z//10 or D.h >= 54*Z//100
            or (2*f(1/P)-D/(H-t)-c).l <= 0):
        return False

    ends = [(H-k, (k+1)/(2*P)) for k in (i(1), K)]

    if m:
        return all((u*f(x)-D).l > 0 for u,x in ends)

    if any((u*f(Y)-K*(1-x)*(Y-x)/(1+Y)-D).l <= 0
           for u,x in ends):
        return False

    A = (4*s*s-1)*(1-t*t)
    g = (1-4*s*s*t*t)/A
    e = 1/b-2*b*(1+2*s*t)/A

    if min(g.l, e.l) <= 0:
        return False

    r = (g+e)/2
    C = 2*(1-c)*a
    L = low(low(C*r/(1-r),
                C*g/(1-g)*(1+(1-g/e)*P*P/2)),
            1/(Y+ends[1][1])-1+c)

    if L.l <= 0 or L.h > 4*Z//10:
        return False

    d = low(c-L, f(1/P))
    half = i(1)/2

    return all(
        (L*(1/(a*P*P)) + d*(u-2+2*x*x)
         - D + half - 2*(x-half)**2).l > 0
        for u,x in ends
    )

def run(b, t, m):
    if b.l+t.l > 2244*Z//1000:
        return 0
    if ok(b, t, m):
        return 1

    B, T = b.h-b.l, t.h-t.l
    assert max(B,T) >= 100
    u = b if B > T else t
    v = (u.l+u.h)//2

    return 1+sum(
        run(w,t,m) if B > T else run(b,w,m)
        for w in (I(u.l,v), I(v,u.h))
    )

for m,(u,v) in enumerate([(0,210),(210,240)]):
    print(run(I(2*Z,2244*Z//1000),
              I(u*Z//1000,v*Z//1000),m))

from sympy import symbols, Poly, QQ

a,t,x,y = symbols('a t x y')
h = 2*a-t+1
N = 4*a*a*(a-t)**2
B = ((2*a-t)**2-1)*(1-t*t)

for A,k,n in [
    (2267, 1, 8),
    (2267, a-1, 8),
    (2244, 1, 4),
    (2244, (a+t)/2, 4),
]:
    U = 2*h*N-k*h*h*B
    assert U.subs({a:QQ(A,1000), t:0}) > 0

    F = Poly(
        (U**2-(h-2*k)**4*N*B).subs(a,x+QQ(A,1000)),
        x,t
    )
    d = F.degree(t)

    for p in range(n):
        L = Poly(p+(p+1)*y,y)
        R = Poly(4*n*(1+y),y)
        V = [(L**j*R**(d-j)).as_dict()
             for j in range(d+1)]
        C = {}

        for (m,j),v in F.terms():
            for (r,),w in V[j].items():
                C[m,r] = C.get((m,r),0)+v*w

        assert min(C.values()) >= 0
        assert C[0,0] > 0

    print(A,k,n,d)
\end{Program}

\clearpage
\subsection{fixed.py}\label{prog:fixed}
For \eqref{eq:threebound} the successive pairs \code{a,b}
and \code{c,d} enclose $z,D$. The pairs \code{p,P}, \code{q,Q}
and \code{w,W} enclose $p,q,R/z$. The inner loop tries both
values of $L$ at each lower vertex. Reaching \code{break}
causes subdivision.
\begin{Program}
from math import isqrt

U = 10**10


def mul(a, b):
    return a*b//U


def up(a, b):
    return mul(a, b)+1


def div(a, b):
    assert b > 0
    return a*U//b


def dup(a, b):
    return div(a, b)+1


def root(a):
    return isqrt(a*U)


def rup(a):
    return root(a)+1


def sq(a):
    return mul(a, a)


def su(a):
    return up(a, a)


nodes = depth = 0


def visit(a, b, c, d, t=0):
    global nodes, depth
    nodes += 1
    depth = max(depth, t)

    # z in [a,b], D in [c,d].
    # All endpoints are scaled by U.

    # Necessary condition n >= 2.
    if mul(sq(a), 4*U-d) > U:
        return

    # Enclose sqrt(1 + D*z^2).
    u = root(U+mul(c, sq(a)))
    v = rup(U+up(d, su(b)))

    # K = 4 - z^2*(1-D)^2.
    kl = 4*U-up(su(b), su(U-c))
    kh = 4*U-mul(sq(a), sq(U-d))

    # F = (2-z^2*(1-D))/K.
    fl = div(2*U-up(su(b), U-c), kh)
    fh = dup(2*U-mul(sq(a), U-d), kl)

    # p,P enclose h*A/T.
    # q,Q enclose h*B/T.
    p = div(mul(U+c, fl), v)
    P = dup(up(U+d, fh), u)
    q = mul(U-d, fl)
    Q = up(U-c, fh)

    # w,W enclose R/z, including its continuous value at z=0.
    w = div(mul(a, max(0, U-su(d))), kh)
    W = dup(up(b, U-sq(c)), kl)

    # Upper bound for R.
    R = up(b, W)

    # Check both endpoints of Y = Y0(X).
    for right, l, r in (
        (i, l, r)
        for i in (False, True)
        for l, r in ((U, U), ((u+U+a)//2, (v+U+b+1)//2))
    ):
        if right:
            # X = min(P, Q + R/(1-z^2)).
            x = min(p, q+div(mul(a, w), U-sq(a)))
            X = min(P, Q+dup(R, U-su(b)))

            # Upper bound for 1-min(1,a0(X)).
            loss = max(0, U-2*p)
        else:
            # X = Q.
            x, X, loss = q, Q, R

        # Enclose Y0 = (2*(P+Q-X)+R/z)/3.
        y = (2*(p+q-X)+w)//3
        Y = min(P, (2*(P+Q-x)+W+2)//3)

        if y < 0:
            break

        # B lower-bounds the radicand of b.
        #
        # X^2 + L^2*(Y^2-X^2) decreases in X for L >= 1.
        # The sign of j determines the endpoint used for L.
        #
        # Python // rounds toward negative infinity, including
        # when j is negative.
        j = sq(y)-su(X)
        B = sq(X)+mul(sq(l) if j >= 0 else su(r), j)

        # E lower-bounds the radicand of e.
        #
        # L^2*(P^2-Y^2) + z^2*Y^2.
        E = (
            mul(sq(l), max(0, sq(p)-su(Y)))
            + mul(sq(a), sq(y))
        )

        # Strict positivity also certifies the Lorentz domain.
        if B <= 0:
            break

        # The fixed masses 3, 2, 1 require 2C <= 6(1-A) + 3(1-B).
        if 2*(mul(a, y)+root(E)) <= 6*loss+3*(U-x-root(B)):
            break
    else:
        # Both lower vertices have been excluded.
        return

    # Bisect the longest side of the clipped box.
    box = [a, b, c, d]
    i = max((0, 2), key=lambda k: box[k+1]-box[k])
    mid = (box[i]+box[i+1])//2

    # Never silently accept an unresolved box.
    if t >= 45 or mid == box[i]:
        raise RuntimeError(("unresolved", box, t))

    left = box.copy()
    left[i+1] = box[i] = mid
    visit(*left, t+1)
    visit(*box, t+1)


visit(0, 578*U//1000, 0, U)
print("PASS", nodes, depth)
\end{Program}

\clearpage
\subsection{triple.cpp}\label{prog:triple}
In Lemma~\ref{l:triplerun}, \code{c,W,del} index edges by
opposite vertex, \code{p,P} bound $u\ell$, and \code{fee}
bounds $c-J_i(c)$ from above. Both factors of a square may
be negative.
\begin{Program}
// Three light sites, both signs of q. All bounds have denominator Q.
// dn and up require a nonnegative product.
// dv and uv require a nonnegative numerator and a positive divisor.
// L and S enclose the square root of the positive part.
#include <algorithm>
#include <cmath>
#include <cstdio>
#include <cstdlib>
#include <initializer_list>
using namespace std;
using Z=long long;
constexpr Z Q=1LL<<22;
Z sq(Z x){return x*x;}
Z pos(Z x){return max(0LL,x);}
Z ceildiv(Z x,Z y){return (x+y-1)/y;}
Z dn(Z x,Z y){return x*y/Q;}
Z up(Z x,Z y){return ceildiv(x*y,Q);}
Z dv(Z x,Z y){return x*Q/y;}
Z uv(Z x,Z y){return ceildiv(x*Q,y);}
Z L(Z x){
    Z a=pos(x)*Q,k=(Z)sqrt(double(a));
    while(sq(k+1)<=a)++k;
    while(sq(k)>a)--k;
    return k;
}
Z S(Z x){return L(x)+1;}
Z fee(Z c,Z z,Z v){
    Z w=dn(c,v);
    return uv(2*up(c,z),Q+w+L(Q+2*dn(w,Q-z)+dn(w,w)));
}
Z edge(Z r,Z R,Z t,Z T,Z c){
    Z a=max({0LL,r-T,t-R});
    return L(dn(a,a)+dn(dn(r,t),c));
}
Z angle(Z r,Z t,Z g){
    Z a=dn(t,g);
    return a+L(dn(r,r)-up(t,t)+dn(a,a));
}
struct Box { Z a[14]; };
bool exclude(const Box &box){
    // Consecutive entries bound u, q, r, x, y, ell, w of the paper.
    auto [u,U,q,z,r,R,x,X,y,Y,l,m,w,W0]=box.a;
    Z p=dn(u,l),P=up(U,m),pp=dn(p,p),PP=up(P,P);
    Z a=L(Q+(q<0?-up(PP,-q):dn(pp,q)));
    Z A=S(Q+(z<0?-dn(pp,-z):up(PP,z)));
    Z d=Q+(z<0?dv(dn(p,-z),Q+A):-uv(up(P,z),Q+a));
    Z D=Q+(q<0?uv(up(P,-q),Q+a):-dv(dn(p,q),Q+A));
    Z t=dv(dn(p,Q+q),2*Q-dn(pp,Q-z));
    Z T=uv(up(P,Q+z),2*Q-up(PP,Q-q));
    Z lo[]={Q-W0,Q-R,t+r+w},hi[]={Q-w,Q-r,min(Q-r,T+R+W0)};
    Z x0=dn(u,x),X0=min(D,up(U,X));
    if(w>R || lo[2]>hi[1] || x0+y>D)return true;
    Z zl[]={dv(dn(p,x0),Q-u),dn(l,y),pos(d-X0-Y)};
    Z zh[]={min(Q,uv(up(P,X0),Q-U)),min(Q,up(m,Y)),min(Q,D-x0-y)};
    Z B=min(dn(d,2*Q-d),dn(D,2*Q-D));
    Z Bmax=D<=Q?up(D,2*Q-D):d>=Q?up(d,2*Q-d):Q;
    // Squared model chord opposite k. Indices on W and del follow the same convention.
    Z c[]={2*d+dn(l,B)-2*up(A,X),
           2*d+dv(dn(p,B),Q-u)-uv(2*up(A,Y),Q-U),
           dv(dn(l,pos(2*dn(a,x0+y)-up(P,Bmax))),Q-u)};
    // Lower bound on 1/h. Capping the denominator away from zero only weakens it.
    Z v=dv(dn(a,Q-z),max(Q/4,Q+z));
    Z e=L(Q-uv(up(PP,up(Q+z,Q+z)),4*dn(a,a)));
    // p^2 (1+q)^2 / (1+p^2 q) is nondecreasing in both variables.
    Z emax=S(Q-dv(dn(pp,dn(Q+q,Q+q)),4*(Q+(q<0?-dn(pp,-q):up(pp,q)))));
    Z E=up(Q+up(P,T),emax)-dv(dn(pp,Q-max(up(z,z),up(q,q))),4*up(A,Q+up(A,emax)));
    Z H[3],V[3],W[3],del[3],gain[3]={};
    for(int j=0;j<3;j++){
        if(zl[j]>zh[j])return true;
        H[j]=lo[j]-fee(lo[j],zh[j],v);
        V[j]=E-H[j];
        if(V[j]<0)return true;
    }
    Z radial=dn(e,p);
    Z cut[]={dn(e,dn(u,lo[1]+dn(l,lo[2]))),
             dn(e,Q-up(U,Q-dn(l,lo[2]))-up(Q-u,W0)),
             dn(e,Q-up(U,R)-up(Q-u,W0))};
    for(int k=0;k<3;k++){
        int j=k==2?1:2,i=3-j-k;
        c[k]=pos(c[k]);
        Z model=edge(lo[i],hi[i],lo[j],hi[j],c[k]);
        Z h=k==2 ? dn(e,u) : radial;
        Z ang=min(angle(lo[i],lo[j],h),angle(lo[i],min(lo[i],hi[j]),h));
        W[k]=max({model,cut[k],ang});
        if(max(model,W[k]/2)>V[i]+V[j])return true;
        for(int a:{i,j}){
            Z g=pos(L(W[k])-S(V[i+j-a]));
            gain[a]=max(gain[a],lo[a]-E+dn(g,g));
        }
        del[k]=ceildiv(V[i]+V[j]-max(model,W[k]/2),2);
    }
    // The increment uses the same model at 4/3 times the radius.
    Z sum=0;
    for(int j=0;j<3;j++){
        Z t=ceildiv(4*hi[j],3),f=-8*Q;
        for(int i=0;i<3;i++)if(i!=j){
            int k=3-i-j;
            f=max(f,H[i]-t-fee(t,zh[j],v)+edge(lo[i],hi[i],t,t,c[k]));
        }
        Z b=del[(j+1)%3]+del[(j+2)%3],n=pos(f+gain[j])/2-b;
        if(n>0)sum+=dv(n,n+4*b);
    }
    return sum>Q;
}
Z nodes,depth;
void visit(Box box,Z d=0){
    ++nodes;depth=max(depth,d);
    if(nodes%10000000==0)fprintf(stderr,"%lld nodes\n",nodes);
    if(exclude(box))return;
    auto &a=box.a;
    int j=0;
    Z span=0,weight[]={5,1,4,2,3,2,4};
    for(int i=0;i<7;i++){
        Z w=weight[i]*(a[2*i+1]-a[2*i]);
        if(span<w){span=w;j=2*i;}
    }
    if(span<6 || d>180 || nodes>1000000000){
        fprintf(stderr,"unresolved depth=%lld nodes=%lld\n",d,nodes);
        for(Z x:a)fprintf(stderr,"%lld ",x);
        exit(2);
    }
    Box other=box;
    a[j+1]=other.a[j]=(a[j]+a[j+1])/2;
    visit(box,d+1);visit(other,d+1);
}
int main(){
    for(int sign:{-1,1})for(int i:{2,1,0}){
        nodes=depth=0;
        Z low=sign<0?-Q:0;
        Z xmax=sign<0?5*Q/2:3*Q/2, ymax=sign<0?3*Q/2:Q;
        visit({{i?0:Q/2,Q/2, low,low+Q, 0,i==2?0:Q/2,
                0,xmax, 0,ymax, i==2?0:Q,Q, 0,i?0:Q/3+1}});
        printf("PASS sign=%d case=%d nodes=%lld depth=%lld\n",sign,i,nodes,depth);
        fflush(stdout);
    }
}
\end{Program}

\clearpage
\subsection{pivot.py}\label{prog:pivot}
See Lemma~\ref{l:pivotrun}. The fourth pair of endpoints
bounds $K=p(k-1)$. The two values of \code{c} retain all
other sites and discard one shortest site, respectively.
A successful exclusion for either valid choice suffices.
\begin{Program}
# At least four light sites, with a light radius equal to one.
from math import isqrt

N = 1 << 32

def ceil(x, y):
    return -(-x // y)

def mul(x, y):
    return x*y//N

def up(x, y):
    return ceil(x*y, N)

def root(x):
    return isqrt(x*N)

def check(lo, hi):
    p, q, r, k, y = lo
    P, Q, R, K, Y = hi
    K = min(K, N-3*p)
    if k > K:
        return True

    a = root(N+min(q*p*p, q*P*P)//(N*N))
    A = root(N+ceil(max(Q*p*p, Q*P*P), N*N))+1
    d = N-min(q*p//(N+A), q*P//(N+a))
    t0 = p*(N+q)*N**2//(2*N**3-p*p*(N-q))
    T = ceil(P*(N+Q)*N**2, 2*N**3-P*P*(N-Q))
    r = max(r, t0)
    ky = mul(p+k, y)
    if r > R or ky > d:
        return True

    # G bounds b/sqrt(b^2+1) below, g bounds 1/sqrt(b^2+1) above.
    G = N*N//(root(N+up(P,P))+1)
    g = ceil(P*N,root(N+mul(P,P)))
    # Both t and e/p increase with p and q on the initial domain.
    E = 2*T-mul(P,N+Q)//2
    x = min(N,up(P,Y))
    x0 = mul(p,y)
    f = N-mul(2*N-x,N-max(Q,0))//4
    U = up(Y,f)+E
    u = up(x,f)+up(P,E)
    l = mul(x0,N-ceil((2*N-x0)*(N-max(q,0)),4*N))
    h = d-ky

    # Either keep every other site or remove one of minimum radius.
    for c in (0,1):
        delta = (R if c else N)-t0
        delta0 = max(0,(r if c else N)-T)
        L = N-delta if c else r
        if L == 0:
            continue
        s = ceil(N*delta,L)
        if not c and R-t0 < N:
            s = min(s, ceil(N*(N-r),r)+ceil(N*(R-t0),N-R+t0))

        # [b,B] encloses p times the remaining mass, m is its unscaled lower bound.
        B = N-k-c*p
        b = max(0,N-K-c*P)
        m = max((3-c)*N, b*N//P)
        v = N-up(g,g)
        J = v*(N+L)//(root(N-mul(v,mul(L,L)))+1+g)
        if J < g:
            raise ArithmeticError('chord slope')
        W = max(mul(G,2*(N-c*P)+mul(m-2*N,k))-up(g,delta),
                2*mul(b,G)+mul(J-g,delta0))
        H = mul(mul(max(0,b-P),G),N-ceil(N*delta,m))
        if not c:
            H += mul(J,max(0,N-R-ceil(N*delta,m)))
        z = (up(up(B,U),u)+up(up(2*N+u,u),s)
             +2*up(u,h)-2*mul(a+p+k,y))
        if c:
            z += root(up(l,l)+4*up(2*N+l,x))+1-l
        if z < 0:
            return True
        Z = ceil(z*N,2*N-d+ky)
        v = up(B,U-E//2)
        V = delta+min(Z,h)+up(B,ceil(E,2))
        if V < H or W > v+V+2*(root(up(v,V-H))+1):
            return True
    return False

def solve(q):
    count = depth = 0
    stack = [([0,q,0,0,0],[ceil(N,3),q+N,N,N,32*N],0)]
    while stack:
        lo,hi,k = stack.pop()
        count += 1
        depth = max(k,depth)
        if check(lo,hi):
            continue
        if k >= 100 or count > 4000000:
            raise ValueError(count,k,lo,hi)
        widths = [w*(y-x) for x,y,w in zip(lo,hi,(80,9,30,20,24))]
        i = widths.index(max(widths))
        mid = (lo[i]+hi[i])//2
        if not lo[i] < mid < hi[i]:
            raise ValueError(lo,hi)
        stack.append((lo[:i]+[mid]+lo[i+1:],hi,k+1))
        stack.append((lo,hi[:i]+[mid]+hi[i+1:],k+1))
    print(q//N, count, depth, flush=True)

solve(-N)
solve(0)
\end{Program}

\clearpage
\subsection{continuum.py}\label{prog:continuum}
See Lemma~\ref{l:continuum}. The pairs \code{p,P}, \code{q,Q},
\code{r,R}, \code{x,X} are the four intervals. The pair
\code{c,d} bounds $d$ and \code{E} bounds $E_0$ above.
The inner recursion uses the two possible coefficients $m$
in \eqref{eq:pick}.
\begin{Program}
from math import isqrt

N = 6 << 40

def up(a, b):
    return -(-a // b)

def test(p, P, q, Q, r, R, x, X):
    a = isqrt(N*N + q*(p if q >= 0 else P)**2//N)
    A = isqrt(N*N + Q*(P if Q >= 0 else p)**2//N) + 1
    d = N - q*(p if q >= 0 else P)//(N+(A if q >= 0 else a))
    c = N - up(Q*(P if Q >= 0 else p), N+(a if Q >= 0 else A))
    t = p*(N+q)*N*N//(2*N**3-(N-q)*p*p)
    T = up(P*(N+Q)*N*N, 2*N**3-(N-Q)*P*P)
    E = up(2*T*N, max(N,a)) - p*(N+q)*N//(2*max(N,A)**2)
    e = up(P*E, N)

    r = max(r, t)
    R = min(R, N-p*(N-T)//(N+p))
    X = min(X, d)
    if r > R or x > X:
        return True

    C = R-t
    L = N-P*C//N-1
    G = isqrt(N**4//(N*N+P*P))
    g = p*G//N
    h = isqrt(P*P*N*N//(N*N+P*P))+1
    M = (N-P)*G*L//N**2
    y = max(0, M-C-up(E,2))
    if y > X:
        return True

    B = N-t+X+up((N+P)*E,2*N)
    V = up((N+P)*B,N)-2*p*B*B*(N-max(0,Q))//(N*N*(4*N+e))

    k = max(r,N-C)
    l = 0
    if r and p:
        S = up((N-r)*N,r)+up(C*N,k)
        l = max(0, ((2*N-d)*x//(E+up((2*N+e)*S,N)+2*d)-e)//2)
        if ((2*l+X+e) *
            (N*(X+e)+P*(up((2*N+X+e)*S,N)+2*(d-X)))
                >= 2*N*(a+p)*X):
            l = 0
        if N*l > P*C or r > N-l:
            return True
        k = max(r,N-C+(N-P)*l//P)
        S = up((N-r)*N,r)+up(
            C*N*N-(N-k)*l*N*N//P, k*(N-l))

    if not k:
        return False

    Z = max(x,r*c//N+max(0,k-R)*y//k)
    F = ((N*N-P*(2*d-N))*max(0,N*N+p*t-(N+P)*R)**2
         //(N**3*(N+P))+(2*(N*N+p*t)-P*Z)*Z//N)

    H = N-l
    J = (N*N-g*g)*(H+r)//(
        isqrt((H*N)**2-(N*N-g*g)*r*r)+1+g*H)
    W = (g*(r+L)+J*max(0,L-R))//N
    if M+W > V:
        return True

    def U(v):
        return (up((v-(N-3*P)*G*(L-2*P)//N**2)*(v-M)*N,N-P)
                + 2*h*v)

    if F > max(up((N+P)*U(V-W),N)+W*W,
               up((N+P)*U(M),N)+(V-M)**2):
        return True

    if U(V-W) < ((2*L-up(P*y,N))*y
        - up(P*N*(N*N-max(0,N-d+y)**2),N*N-2*P*d)):
        return True

    if not r or P > 2*p:
        return False

    def row(f,H,i,m):
        j = N-f
        w0 = f-up(P*(N-t),N+P)
        z = max(0,p*x//(N+p)+m*(p if w0 >= 0 else P)*w0//N)
        o = X
        if z > o:
            return True
        s = max(0,S-f*N//j)

        def v(w):
            u = w+e
            l = w*N//j
            return ((2*H+u)*(N*u+P*up((2*N+u)*s,N)+2*P*d-2*p*l)
                    - 2*N*(a+p)*w
                    - (p if x >= w else P)*(2*N-(d if x >= w else c)+l)*(x-w))

        if j >= P and max(v(z),v(o)) < 0:
            return True
        mid = (f+H)//2
        return i and row(f,mid,i-1,m) and row(mid,H,i-1,m)

    return any(row(l,N-r,10,m) for m in (6,7))

stack = [(0,N//6,-N,N,0,N,0,2*N)]
count = 0

while stack:
    box = stack.pop()
    count += 1
    if test(*box):
        continue
    widths = [w*(v-u) for w,u,v in
              zip((16,1,6,4),box[::2],box[1::2])]
    if max(widths) < 10000:
        raise ValueError(count,box)
    i = 2*widths.index(max(widths))
    mid = (box[i]+box[i+1])//2
    stack.extend([
        box[:i]+(mid,)+box[i+1:],
        box[:i+1]+(mid,)+box[i+2:]
    ])
else:
    print('pass',count)
\end{Program}

\clearpage
\subsection{mid.cpp}\label{prog:mid}
See Lemma~\ref{l:midrun}. Here \code{x,X} bound the actual
angles $x_i$. The function \code{spend} charges a required
amount at the cheapest available marginal rates. Each of the
two row tests takes both endpoints of the distinguished angle.
\begin{Program}
// Dyadic verification for the unit light sites.
#include <algorithm>
#include <cmath>
#include <cstdint>
#include <cstdio>
#include <cstdlib>
using namespace std;
using Z=long long;
constexpr int N=7;
constexpr Z Q=1LL<<21;
Z sq(Z x){ return x*x; }
Z pos(Z x){ return max(x,0LL); }
Z up(Z x,Z d=Q){ return (x+d-1)/d; }
Z root(Z x){
    Z t=(Z)sqrt((double)x);
    while (sq(t+1)<=x) ++t;
    while (sq(t)>x) --t;
    return t;
}
struct Box{ Z q,z,r[N],R[N],x[N],X[N]; };
struct Piece{ Z step,price; };
Z spend(Piece *p,int n,Z need){
    if (need<=0) return 0;
    for (int i=1;i<n;++i) {
        int j=i;
        while (j && p[j].price<p[j-1].price){
            swap(p[j],p[j-1]); --j;
        }
    }
    Z total=0;
    for (int i=0;i<n && need>0;++i) {
        Z u=min(need,p[i].step);
        total+=u*p[i].price; need-=u;
    }
    return need ? 256*Q : total/Q;
}
struct Proof{
    int b,n;
    Z nodes=0;
    int depth=0;
    Z peak=0;
    explicit Proof(int m):b(m),n(m+1){}
    Z small(Z q,bool top){
        Z num=b*(Q+q)*Q,den=(2*b*b-1)*Q+q;
        return top ? up(num,den) : num/den;
    }
    Z corner(Z x,Z y,Z g){
        Z t=x*g/Q;
        return t+root(sq(y)-sq(x)+sq(t));
    }
    bool possible(Box &a) {
        Z q=a.q,z=a.z;
        Z *r=a.r,*R=a.R,*x=a.x,*X=a.X;
        Z h=root(sq(b*Q)+q*Q),d=n*Q-h;
        Z t=small(q,false),T=small(z,true);
        auto ratio=[&](Z u,bool top){
            using U=uint64_t;
            U den=U(b*b)*Q+u;
            U num=U(Q+u)*U(Q+u)*U(Q/4);
            return Z((num+(top?den-1:0))/den);
        };
        Z g=root(sq(Q)-ratio(z,true))/b;
        Z A=root(sq(b*Q)+z*Q)+1;
        Z G=root(sq(Q)-ratio(q,false))/b+1;
        Z e=2*up(T*G)-(sq(Q)-max(sq(q),sq(z)))/(2*b*A)*(Q/2)/(Q+up(G*A))*2
                         -sq(Q+q)/(2*(b*b*Q+z))*Q/(Q+b*G);
        if(q>=0)e=min(e,up((Q+z)*((2*b*b+1)*Q-z),2*b*b*((2*b*b-1)*Q+z)));
        Z c=(Q-pos(z))/4;
        Z cap=Q+up(e,2),lambda=(Q-pos(z))*Q/(2*cap);
        Z s=d,lo=b*Q+t,hi=b*Q+T;
        for (int i=0;i<n;++i) {
            r[i]=max(r[i],i?r[i-1]:max(t,Q/(4*b)));
            s-=x[i];
        }
        if (s<0) return false;
        for (int i=n-1;i>=0;--i){
            R[i]=min(R[i],i==b?Q:R[i+1]);
            if (r[i]>R[i]) return false;
            lo-=R[i]; hi-=r[i];
        }
        if (hi<0 || lo>0) return false;
        for (int i=0;i<n;++i){
            Z l=max(r[i],R[i]+lo);
            R[i]=min(R[i],r[i]+hi); r[i]=l;
            X[i]=min(X[i],x[i]+s);
            if (l>R[i]) return false;
        }
        // Sorted radii imply a stronger bound from the exact total.
        Z before=0,after=0;
        for (int i=0;i<n;++i){
            R[i]=min(R[i],up(b*Q+T-before,n-i));
            before+=r[i];
        }
        for (int i=n-1;i>=0;--i){
            r[i]=max(r[i],(b*Q+t-after)/(i+1));
            after+=R[i];
            if (r[i]>R[i]) return false;
        }
        auto f=[&](Z r,Z y){
            return up(up(r*y)*(Q-((c*r/Q)*(2*Q-y)/Q)));
        };
        Z v[N],v0[N],P=0,V=0,loss=0,inc=0;
        Z L[N][N],U[N][N],W[N]={},rot[N],energy[N];
        Z lb[2][N];
        for(int i=0;i<n;++i){
            lb[0][i]=Q-r[i]+f(r[i],x[i]);
            lb[1][i]=Q-r[i]+f(r[i],X[i]);
            v[i]=min(Q,lb[1][i])+up(e,2);
            v0[i]=Q-R[i]+R[i]*x[i]/Q*(Q-up(up((Q-q)*R[i],4*Q)*(2*Q-x[i])))/Q;
            loss+=f(R[i],x[i]);
            inc+=f(R[i],X[i]);
            V+=v[i];
            energy[i]=2*(n*Q-root(sq(b*Q)+z*Q)-1+h*x[i]/Q);
            Z Rad=b*Q+t;
            // A lower bound on the minimum of the quadratic over the interval.
            Z H=root(sq(b*Q)+z*Q)+1;
            Z diff=pos(Rad-up(H*R[i]));
            rot[i]=root(sq(diff)+2*(Rad*h/Q)*(r[i]*x[i]/Q));
        }
        V=min(V,Q-t+up(n*e,2)+min(inc,loss+up(R[b]*s)));
        Z budget=n*V-lambda*V/Q*V/Q;
        // Keep E and site i fixed. Choose the split so that all projected
        // angles fit their shared budget. Bound the convex sum at vertices.
        for(int i=0;i<n;++i){
            bool ok=false;
            Z base[2]={},best[2]={};
            for(int l=0;l<2;++l) {
                Z xi=l?X[i]:x[i],slack=s-xi+x[i];
                for(int j=0;j<n;++j) if(j!=i){
                    Z sep=pos(r[max(i,j)]-R[min(i,j)]);
                    auto term=[&](Z y){
                        Z B=lb[l][i]+Q-r[j]+f(r[j],y)+e+up(pos(y-Q)*(R[j]-r[j]));
                        return up(pos(sq(B)-sq(sep)),r[j]);
                    };
                    Z t=term(x[j]);
                    base[l]+=t;
                    best[l]=max(best[l],term(x[j]+slack)-t);
                }
                if((base[l]+best[l])*Q>=2*r[i]*(n*Q-A+h*xi/Q)){
                    ok=true;break;
                }
            }
            if(!ok) return false;
        }
        auto pairCost=[&](Z i,Z j){
            Z a=r[i],b=r[j];
            Z l=min(corner(a,b,g),corner(min(R[i],b),b,g));
            return max(l,(a+b)*g/Q);
        };
        for(int i=0;i<n;++i)for(int j=i+1;j<n;++j) {
            Z l=pairCost(i,j);
            Z u=min(R[i]+R[j],v[i]+v[j]+2*(root(v[i]*v[j])+1));
            if (l>u) return false;
            P+=l; W[i]+=l; W[j]+=l;
            L[i][j]=L[j][i]=l; U[i][j]=U[j][i]=u;
        }
        if (P>budget) return false;
        auto rowFails=[&](Z w,Z size,Z val,Z mass,Z paid){
            Z slack=size*mass-lambda*mass/Q*mass/Q-paid;
            if(slack<0) return true;
            Z diff=pos(w-size*val-mass+2*(lambda*val/Q)*mass/Q);
            return sq(diff)>4*(val-lambda*val/Q*val/Q)*slack;
        };
        for(int i=0;i<n;++i) {
            if (rowFails(max(rot[i],W[i]),n,v[i],V,P)) return false;
            Z v1=min(b*cap,V-v0[i]),p1=P-W[i];
            if (v1<0) return false;
            for (int j=0;j<n;++j) if (j!=i)
                if(rowFails(W[j]-L[i][j],b,v[j],v1,p1)) return false;
        }
        Piece list[N*N],row[N][N];int count=0,counts[N]={};
        Z need=(2*b+1)*Q-z;
        Z slope[N]={};
        for (int i=0;i<n;++i)for (int j=i+1;j<n;++j){
            Z l=L[i][j],u=min({U[i][j],l+budget-P,up(budget-P+W[i]+W[j]-l,b)});
            if (l>u) return false;
            U[i][j]=U[j][i]=u;
            Z sep=pos(r[j]-R[i]),den=r[i]*r[j]/Q;
            auto chord=[&](Z w){ return min(4*Q,up(pos(sq(w)-sq(sep)),den)); };
            Z y=chord(l),Y=chord(u);
            Z price=den*Q/(u+l);
            need-=y; energy[i]-=y; energy[j]-=y;
            list[count++]={Y-y,price};
            row[i][counts[i]++]={Y-y,price};
            row[j][counts[j]++]={Y-y,price};
            Z B=lb[1][i]+lb[1][j]+e;
            auto K=[&](int j){return up((B+u)*(Q+up(up((Q-q)*R[j],4*Q)*X[j])));};
            slope[i]=max(slope[i],K(j)); slope[j]=max(slope[j],K(i));
        }
        for (int i=0;i<n;++i){
            Z k=slope[i];
            bool ok=false;
            for (int l=0;l<2 && !ok;++l) {
                Z xi=l?X[i]:x[i], upper=k*(s-xi+x[i]);
                for(int j=0;j<n;++j) if(j!=i){
                    Z sep=pos(r[max(i,j)]-R[min(i,j)]);
                    auto val=[&](int u){
                        Z B=lb[l][i]+lb[u][j]+e;
                        return up(pos(sq(B)-sq(sep)),r[j])*Q;
                    };
                    upper+=max(val(0),val(1)-k*(X[j]-x[j]));
                }
                ok=upper>=2*r[i]*(n*Q-root(sq(b*Q)+z*Q)-1+h*xi/Q);
            }
            if (!ok) return false;
        }
        Z pay=P+spend(list,count,need),sum=0,rowlb[N];
        for (int i=0;i<n;++i){
            rowlb[i]=max(rot[i],W[i]+spend(row[i],counts[i],energy[i]));
            pay=max(pay,P-W[i]+rowlb[i]);
            sum+=rowlb[i];
        }
        pay=max(pay,sum/2);
        if (pay>budget) return false;
        for (int i=0;i<n;++i) if (rowFails(rowlb[i],n,v[i],V,pay)) return false;
        return true;
    }
    void visit(Box a,int level) {
        ++nodes; depth=max(depth,level);
        if(nodes%20000000==0) fprintf(stderr,"b=%d nodes=%lld depth=%d q=%lld r0=%lld rn=%lld\n",b,nodes,level,a.q,a.r[0],a.r[b]);
        if(!possible(a)) return;
        int h=-1; bool angle=false;
        Z width=(a.z-a.q)/2;
        for(int i=0;i<n;++i){
            Z w=2*(a.R[i]-a.r[i]);
            if(w>width){width=w; h=i; angle=false;}
            w=a.X[i]-a.x[i];
            if(w>width){width=w; h=i; angle=true;}
        }
        if(level>=256 || width<4 || nodes>500000000LL) {
            fprintf(stderr,"unresolved b=%d nodes=%lld depth=%d q=[%lld,%lld]\n",b,nodes,level,a.q,a.z);
            for(int i=0;i<n;++i)
                fprintf(stderr,"[%lld,%lld] [%lld,%lld]\n",a.r[i],a.R[i],a.x[i],a.X[i]);
            exit(2);
        }
        Box other=a;
        if (h<0) a.z=other.q=(a.z+a.q)/2;
        else if(angle) a.X[h]=other.x[h]=(a.X[h]+a.x[h])/2;
        else a.R[h]=other.r[h]=(a.R[h]+a.r[h])/2;
        visit(a,level+1); visit(other,level+1);
    }
    void prove(Z low,Z high){
        Box a{}; a.q=low; a.z=high;
        for(int i=0;i<n;++i) a.R[i]=a.X[i]=Q;
        visit(a,0);
        printf("PASS b=%d q=[%lld,%lld] nodes=%lld max_depth=%d\n",b,low,high,nodes,depth);
        fflush(stdout);
    }
};
int main(){
    for (int b : {4,5}) {
        Proof(b).prove(-Q,0);
        Proof(b).prove(0,Q);
    }
}
\end{Program}

\clearpage
\subsection{four.cpp}\label{prog:four}
See Lemma~\ref{l:fourrun}. Here \code{x,X} bound the model
variables $Y_i$. Each \code{Plane} stores an affine upper test
in four angle increments and one residual coordinate. The
last eight planes are the stars and complementary triangles
of \eqref{eq:faces}, interleaved by vertex.
\begin{Program}
// Four light sites. The variables x..X now enclose the common model angles.
#include <algorithm>
#include <cmath>
#include <cstdint>
#include <cstdio>
#include <cstdlib>
using namespace std;
using Z=long long;
constexpr int N=5;
constexpr Z Q=1LL<<21;
Z sq(Z x){ return x*x; }
Z pos(Z x){ return max(x,0LL); }
Z up(Z x,Z d=Q){ return (x+d-1)/d; }
Z root(Z x){
    Z t=(Z)sqrt((double)x);
    while (sq(t+1)<=x) ++t;
    while (sq(t)>x) --t;
    return t;
}
struct Box{ Z q,z,r[N],R[N],x[N],X[N]; };
struct Proof{
    int b,n;
    Z nodes=0;
    int depth=0;

    explicit Proof(int m):b(m),n(m+1){}
    Z small(Z q,bool top){
        Z num=b*(Q+q)*Q,den=(2*b*b-1)*Q+q;
        return top ? up(num,den) : num/den;
    }
    Z corner(Z x,Z y,Z g){
        Z t=x*g/Q;
        return t+root(sq(y)-sq(x)+sq(t));
    }
    bool possible(Box &a) {
        Z q=a.q,z=a.z;
        Z *r=a.r,*R=a.R,*x=a.x,*X=a.X;
        Z h=root(sq(b*Q)+q*Q),d=n*Q-h;
        Z t=small(q,false),T=small(z,true);
        auto ratio=[&](Z u,bool top){
            using U=uint64_t;
            U den=U(b*b)*Q+u;
            U num=U(Q+u)*U(Q+u)*U(Q/4);
            return Z((num+(top?den-1:0))/den);
        };
        Z g=root(sq(Q)-ratio(z,true))/b;
        Z A=root(sq(b*Q)+z*Q)+1;
        Z G=root(sq(Q)-ratio(q,false))/b+1;
        Z e=2*up(T*G)-(sq(Q)-max(sq(q),sq(z)))/(2*b*A)*(Q/2)/(Q+up(G*A))*2
                         -sq(Q+q)/(2*(b*b*Q+z))*Q/(Q+b*G);
        if(q>=0)e=min(e,up((Q+z)*((2*b*b+1)*Q-z),2*b*b*((2*b*b-1)*Q+z)));
        Z lambda=(Q-pos(z))*Q/(2*Q+e);
        Z s=d,lo=b*Q+t,hi=b*Q+T;
        for (int i=0;i<n;++i) {
            r[i]=max(r[i],i?r[i-1]:max(t,Q/(4*b)));
            s-=x[i];
        }
        if (s<0) return false;
        for (int i=n-1;i>=0;--i){
            R[i]=min(R[i],i==b?Q:R[i+1]);
            if (r[i]>R[i]) return false;
            lo-=R[i]; hi-=r[i];
        }
        if (hi<0 || lo>0) return false;
        for (int i=0;i<n;++i){
            Z l=max(r[i],R[i]+lo);
            R[i]=min(R[i],r[i]+hi); r[i]=l;
            X[i]=min(X[i],x[i]+s);
            if (l>R[i]) return false;
        }
        // Sorted radii imply a stronger bound from the exact total.
        Z before=0,after=0;
        for (int i=0;i<n;++i){
            R[i]=min(R[i],up(b*Q+T-before,n-i));
            before+=r[i];
        }
        for (int i=n-1;i>=0;--i){
            r[i]=max(r[i],(b*Q+t-after)/(i+1));
            after+=R[i];
            if (r[i]>R[i]) return false;
        }
        constexpr Z m=5;
        // Bound K from above by rounding the reciprocal height upwards.
        Z u=q<=0?up(Q,3):min(up(Q,3),up((Q-q)*A,3*(Q+q)));
        Z k=up(sq(Q),Q-up(sq(u)*(3*Q+2*u),sq(Q)));
        Z L[4][4]={};
        for(int i=0;i<4;++i)for(int j=i+1;j<4;++j){
            Z l=min(corner(r[i],r[j],g),corner(min(R[i],r[j]),r[j],g));
            L[i][j]=max(l,(r[i]+r[j])*g/Q);
        }
        Z base[5]={},low[5]={},high[5]={};
        for(int i=0;i<4;++i){
            base[i]=x[i];
            high[i]=X[i]-x[i];
        }
        high[4]=s;
        struct Plane{ Z y=0,p[5]={}; };
        Plane test[32];
        int total=0;
        Z p=(Q-pos(z))*Q/(Q+pos(z));
        if(z<0)p=max(Q,min(3*Q,(Q-z)*h/(3*(Q+z))));
        // Secant of 1 + H - d(H E, r e_i), with a lower bound on r/H.
        auto line=[&](Z p,int i,Z &b,Z &l){
            Z y=x[i],a=p*r[i]/Q;
            auto norm=[&](Z c){return root(sq(Q)+2*a*(Q-c)+sq(a));};
            Z u=norm(y),v=norm(X[i]);
            b=Q-r[i]*(2*(Q-y)+a)/(Q+u+1);
            l=up(2*Q*r[i],u+v);
        };
        Z V[4],F[4],B[4],J[4];
        for(int i=0;i<4;++i){
            line(p,i,V[i],F[i]);V[i]+=up(e,2);
            line(min(p,Q/3),i,B[i],J[i]);
        }
        for(int mask : {14,15,12,10,6,13,11,7,9,5,3}){
            Z P=0,bv=0,nt=0;
            for(int i=0;i<4;++i)if(mask>>i&1){
                ++nt;bv+=V[i]; for(int j=i+1;j<4;++j)if(mask>>j&1)P+=L[i][j];
            }
            if(mask==15){
                // Unweighted sum of squared unit chords is at least 7-q.
                Z need=7*Q-z,price=4*Q;
                for(int i=0;i<4;++i)for(int j=i+1;j<4;++j){
                    Z den=r[i]*r[j]/Q;
                    need-=up(pos(sq(L[i][j])-sq(pos(r[j]-R[i]))),den);
                    price=min(price,den*Q/(R[i]+R[j]+L[i][j]));
                }
                P+=pos(need)*price/Q;
            }
            Z v0=P/nt, u=nt*Q-2*(lambda*v0/Q);
            auto &t=test[total++];
            t.y=u*bv+up(lambda*v0)*v0-P*Q;
            for(int i=0;i<4;++i)if(mask>>i&1)t.p[i]=up(u*F[i]);
        }
        // Upper affine planes for the six squared model chords.
        Plane edge[4][4];
        for(int i=0;i<4;++i)for(int j=i+1;j<4;++j){
            auto &v=edge[i][j];
            Z den=r[i]*r[j]/Q;
            Z B0=B[i]+B[j]+e;
            Z Zmax=s*max(J[i],J[j]);
            Z Umax=Q-up(k*s,h);
            Z ratio=max(B0+up(Zmax),up(Q*B0,Umax));
            v.y=up(pos(sq(B0)-sq(pos(r[j]-R[i]))),den)*Q;
            v.p[i]=up((B0+ratio)*J[i],den);
            v.p[j]=up((B0+ratio)*J[j],den);
            v.p[4]=up(up(B0*ratio,den)*k,h);
        }
        for(int i=0;i<4;++i)for(int tri=0;tri<2;++tri){
            Plane &t=test[total++];
            t.y=-2*(4*Q-A)*Q;
            for(int j=0;j<4;++j){
                Z w=tri?(j==i?A:-h):(j==i?-2*h:0LL);
                t.p[j]+=w; t.y+=w*x[j];
                for(int f=j+1;f<4;++f)if((j==i || f==i)!=bool(tri)){
                    auto &e=edge[j][f];
                    t.y+=e.y;for(int t1=0;t1<m;++t1)t.p[t1]+=e.p[t1];
                }
            }
        }
        // A common multiplier for the known sum yields coordinate bounds.
        int order[32][5]={};
        for(int rep=0;rep<4;++rep){
            bool moved=false;
            for(int it=0;it<total;++it){
                Plane &t=test[it];
                int *a=order[it];
                if(!rep)for(int i=0;i<m;++i){
                    int j=i;while(j && t.p[a[j-1]]<t.p[i]){a[j]=a[j-1];--j;}
                    a[j]=i;
                }
                Z rem=s;
                for(int i=0;i<m;++i)rem-=low[i];
                if(rem<0)return false;
                int j=0;
                for(;j<m;++j){
                    int i=a[j];
                    if(rem<=high[i]-low[i])break;
                    rem-=high[i]-low[i];
                }
                if(j==m)return false;
                Z p=t.p[a[j]],slack=t.y+s*p;
                for(int i=0;i<m;++i)slack+=(t.p[i]-p)*(t.p[i]>p?high[i]:low[i]);
                if(slack<0)return false;
                for(int i=0;i<m;++i){
                    Z v=t.p[i]-p;
                    if(v>0 && v*(high[i]-low[i])>slack){low[i]=high[i]-up(slack,v);moved=true;}
                    if(v<0 && (-v)*(high[i]-low[i])>slack){high[i]=low[i]+up(slack,-v);moved=true;}
                }
            }
            if(!moved)break;
        }
        for(int i=0;i<4;++i){x[i]=base[i]+low[i];X[i]=base[i]+high[i];}
        if(q>=Q/2) {
            Z g0=2*sq(Q)/(A+n*Q);
            // A single new edge occurs in two stars and two triangles.
            auto works=[&](int j,int k){
                Z uk=pos(2*(r[k]*(Q-X[k])/Q-R[j])+(r[k]+r[j])*g0/Q)/4;
                Z wk=r[k]*g0/(6*Q);
                Z sig=uk*wk/max(1LL,uk+wk);
                Plane v;
                Z den=6*r[0]*r[j]/(5*Q);
                Z B0=pos(2*Q+e-r[0]-r[j]+up(r[0]*base[0])+up(r[j]*base[j])+up(R[j]*(Q+base[j]),5*Q)-2*sig);
                Z u=r[0],w=r[j]+up(R[j],5);
                Z Zmax=s*max(u,w);
                Z Umax=Q-up(Q*s,h);
                Z ratio=max(B0+up(Zmax),up(Q*B0,Umax));
                v.y=up(pos(sq(B0)-sq(pos(6*r[j]/5-R[0]))),den)*Q;
                v.p[0]=up((B0+ratio)*u,den);
                v.p[j]=up((B0+ratio)*w,den);
                v.p[4]=up(up(B0*ratio,den)*Q,h);
                for(int item=0;item<4;++item){
                    int ix=2*item+(item!=0 && item!=j);
                    Plane t=test[total-8+ix];
                    t.y+=v.y-edge[0][j].y;
                    for(int i=0;i<m;++i)t.p[i]+=v.p[i]-edge[0][j].p[i];
                    Z upper=t.y,rem=s;
                    int order[5];
                    for(int i=0;i<m;++i){
                        upper+=t.p[i]*low[i];rem-=low[i];
                        int j=i;while(j && t.p[order[j-1]]<t.p[i]){order[j]=order[j-1];--j;}
                        order[j]=i;
                    }
                    if(rem<0)return false;
                    for(int v=0;v<m && rem;++v){
                        int i=order[v];
                        Z w=min(rem,high[i]-low[i]);upper+=t.p[i]*w;rem-=w;
                    }
                    if(rem || upper<0)return false;
                }
                return true;
            };
            for(int i=3;i>=2;--i)for(int j=i-1;j>0;--j)
                if(!works(i,j) && !works(j,i))return false;
        }
        return true;
    }
    void visit(Box a,int level) {
        ++nodes; depth=max(depth,level);
        if(nodes%3000000==0) fprintf(stderr,"b=%d nodes=%lld depth=%d q=%lld r0=%lld rn=%lld\n",b,nodes,level,a.q,a.r[0],a.r[b]);
        if(!possible(a)) return;
        int h=-1; bool angle=false;
        Z width=(a.z-a.q)/2;
        for(int i=0;i<n;++i){
            Z w=2*(a.R[i]-a.r[i]);
            if(w>width){width=w; h=i; angle=false;}
            w=a.X[i]-a.x[i];
            if(w>width){width=w; h=i; angle=true;}
        }
        if(level>=256 || width<4 || nodes>1000000000LL) {
            fprintf(stderr,"unresolved b=%d nodes=%lld depth=%d q=[%lld,%lld]\n",b,nodes,level,a.q,a.z);
            for(int i=0;i<n;++i)
                fprintf(stderr,"[%lld,%lld] [%lld,%lld]\n",a.r[i],a.R[i],a.x[i],a.X[i]);
            exit(2);
        }
        Box other=a;
        if (h<0) a.z=other.q=(a.z+a.q)/2;
        else if(angle) a.X[h]=other.x[h]=(a.X[h]+a.x[h])/2;
        else a.R[h]=other.r[h]=(a.R[h]+a.r[h])/2;
        visit(a,level+1); visit(other,level+1);
    }
    void prove(Z low,Z high){
        Box a{}; a.q=low; a.z=high;
        for(int i=0;i<n;++i) a.R[i]=a.X[i]=Q;
        visit(a,0);
        printf("PASS b=%d q=[%lld,%lld] nodes=%lld max_depth=%d\n",b,low,high,nodes,depth);
        fflush(stdout);
    }
};
int main(){
    Proof(3).prove(-Q,0);
    Proof(3).prove(0,Q);
}
\end{Program}

\clearpage
\phantomsection

\phantomsection
\pdfbookmark[1]{AI Disclosure}{aidisclosure}
\normalsize\paragraph*{AI Disclosure.}
The authors used ChatGPT, Kimi, and Step as auxiliary tools
for exploratory discussions, mathematical reasoning, literature
review, computational checks, and manuscript preparation.


\addcontentsline{toc}{section}{References}
\small
\begin{thebibliography}{ACMV26}
\setlength{\itemsep}{0pt}
\setlength{\parsep}{0pt}
\bibitem[ACMV26]{ACMV}
Josh Alman, Austin Conner, Mateusz Micha{\l}ek and
Virginia Vassilevska Williams.
\emph{The sharp universal exponent for asymptotic tensor rank}.
\href{https://hexagonmath.org/2612.05793v1}{Hexagon 2612.05793v1}, 2026.

\bibitem[AMV26]{AMVW}
Josh Alman, Mateusz Micha{\l}ek and Virginia Vassilevska Williams.
\emph{Upper and lower bounds for the universal asymptotic rank exponent}.
\href{https://hexagonmath.org/pdf/2611.01211v1}{Hexagon 2611.01211v1}, 2026.

\bibitem[BH99]{BH}
Martin R. Bridson and Andr\'e Haefliger.
\emph{Metric Spaces of Non-Positive Curvature}.
Grundlehren der mathematischen Wissenschaften 319, Springer, 1999.

\bibitem[Gre26a]{Grenfell}
Mack Grenfell.
\emph{Shared-label prices in the asymptotic spectrum of tensors:
Tree minima, point gluing and the four-site boundary}.
\href{https://hexagonmath.org/pdf/2612.03435v1}{Hexagon 2612.03435v1}, 2026.

\bibitem[Gre26b]{GreBlocks}
Mack Grenfell.
\emph{When three blocks determine the asymptotic rank of a graph tensor}.
\href{https://hexagonmath.org/2612.03430v1}{Hexagon 2612.03430v1}, 2026.

\bibitem[KM25]{KM}
Petteri Kaski and Mateusz Micha{\l}ek.
\emph{A universal sequence of tensors for the asymptotic rank conjecture}.
ITCS 2025, LIPIcs 325, Article 64.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2025.64}{doi:10.4230/LIPIcs.ITCS.2025.64}.

\bibitem[Liu26]{Liu}
Yilin Liu.
\emph{A uniform exponent bound for asymptotic tensor rank}.
\href{https://hexagonmath.org/pdf/2611.00972v1}{Hexagon 2611.00972v1}, 2026.

\bibitem[Ope26a]{EG}
OpenAI.
\emph{Euclidean geometry in the asymptotic spectrum of tensors}.
Preprint, 24 November 2026.

\bibitem[Ope26b]{MM}
OpenAI.
\emph{The matrix multiplication exponent is nine fourths}.
Preprint, 24 November 2026.

\bibitem[Ope26c]{ATG}
OpenAI.
\emph{Arithmetic tensor geometry}.
Preprint, 11 December 2026.
For all three manuscripts we use the
\href{https://github.com/openai/math/tree/d8a83e95f2784780115951f4e26343f0de305676/preprints}{repository snapshot at revision \texttt{d8a83e9}}.

\bibitem[She26]{Sheshadri}
Karthik Sheshadri.
\emph{Coefficient-space computation and arithmetic tensor complexity:
Deterministic algorithms, integral descent, and smoothability}.
\href{https://arxiv.org/abs/2612.00999v1}{arXiv:2612.00999v1}, 2026.

\bibitem[Str88]{Strassen}
Volker Strassen.
\emph{The asymptotic spectrum of tensors}.
Journal f\"ur die reine und angewandte Mathematik 384 (1988), 102--152.

\bibitem[Tom26]{Tomar}
Tejasvi Singh Tomar.
\emph{Euclidean prices for tensors and graphs}.
\href{https://hexagonmath.org/pdf/2612.00226v8}{Hexagon 2612.00226v8}, 2026.

\bibitem[WCLG26]{Wang}
Zhengyang Wang, Yichuan Cao, Hongbo Li and Xiao-Shan Gao.
\emph{Three-block bounds for the asymptotic rank of weighted graph tensors}.
\href{https://arxiv.org/abs/2611.37796v1}{arXiv:2611.37796v1}, 2026.

\bibitem[Win26a]{Winters}
Josh Winters.
\emph{Merging spectral sites at a tight equilateral triangle}.
\href{https://hexagonmath.org/2612.03068v1}{Hexagon 2612.03068v1}, 2026.

\bibitem[Win26b]{Mixing}
Josh Winters.
\emph{A linear mixing bound for the asymptotic rank of graph tensors}.
\href{https://hexagonmath.org/2612.04669v1}{Hexagon 2612.04669v1}, 2026.

\bibitem[Zho26a]{ZMass}
Huanyi Zhou.
\emph{Asymptotic rank of weighted graph tensors via completely
positive bounds}.
\href{https://arxiv.org/abs/2610.34273v3}{arXiv:2610.34273v3}, 2026.

\bibitem[Zho26b]{Zhou}
Huanyi Zhou.
\emph{Asymptotic Spectral Geometry and the Complexity of Tensors}.
Preprint, 7 December 2026.
\href{https://arxiv.org/abs/2611.38525v3}{arXiv:2611.38525v3}, 2026.

\bibitem[Zui19]{ZuiGraph}
Jeroen Zuiddam.
\emph{The asymptotic spectrum of graphs and the Shannon capacity}.
\href{https://doi.org/10.1007/s00493-019-3992-5}{Combinatorica 39 (2019), 1173--1184}.

\bibitem[Zui26]{Zuiddam}
Jeroen Zuiddam.
\emph{Asymptotic rank via matrix multiplication and sums of squares}.
\href{https://github.com/spectra-research/asymptotic-rank-omega-sqrt3/tree/5e759064d5d4119f64b7aff0d316fea07ea053a2}{Preprint and formalization}, 2026.
\end{thebibliography}
\end{document}